\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm, fullpage}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={The Loop--Floer conjecture}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\LH}{\mathrm{LH}}
\newcommand{\SH}{\mathrm{SH}}
\newcommand{\Hlog}{H_{\mathrm{log}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathbb A}

\newcommand{\GG}{\Gamma}
\newcommand{\id}{\operatorname{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\lab}[1]{\overline{#1}}

\title{The Loop--Floer conjecture}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{December 18, 2026}
\begin{document}

\begin{abstract}
We prove the Loop--Floer conjecture formulated in
\emph{Loops and mirrors} \cite{LM}. For every smooth complex affine
variety of positive dimension, we identify loop cohomology
and symplectic cohomology as filtered BV
algebras over the rationals. This gives an algebraic
description of symplectic cohomology in terms of formal
loops, with fusion corresponding to the pair-of-pants
product and source rotation to the Floer BV operator.
As a consequence, for positive log Calabi–Yau pairs with maximal boundary, we prove the Gross–Siebert conjecture identifying degree-zero symplectic cohomology with their theta algebra after setting all curve monomials equal to one. We also realize the Frobenius structure prediction of Gross, Hacking and Keel in symplectic cohomology. In the resulting theta basis, logarithmic Gromov–Witten descendants compute the coefficient of the unit in pair-of-pants products. When the compactification is Fano, we recover its regularized quantum period.

\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

\subsection{Loop cohomology and contact with the boundary}

Let \(X\) be a smooth connected affine complex variety of positive dimension. Fix a smooth
projective compactification \(M\) with simple normal crossings boundary
\(D=M\setminus X\). Write \(D_1,\ldots,D_r\) for its components and
choose an ample divisor \(A=\sum_i k_iD_i\) with \(k_i\in\Z_{>0}\).
A formal loop extends uniquely to an arc in \(M\). Its orders along
the \(D_i\) form its contact vector \(v=(v_i)\), of weight
\(w(v)=\sum_i k_i v_i\). On the Floer side the same formula uses
normal winding numbers, with weight zero in the interior. Contact and, respectively, winding define filtrations of the formal-loop cohomology $\LH^*(X;\Q)$ introduced in \emph{Loops and mirrors} \cite{LM} and, respectively, the symplectic cohomology $\SH^*(X;\Q)$. Both the algebraic and the symplectic sides are further endowed with natural BV operators. The Loop--Floer conjecture of \cite{LM} asked for an identification of the two types of cohomologies. We prove this conjecture here.

The algebraic side is recalled in Section~\ref{sec:log}; see also
\cite[Theorems~1.1--1.2 and Sections~4, 10--12]{LM}.
If \(\Omega\) is a nowhere-vanishing algebraic volume form on
\(X\), the dimension shifts defined using \(\Omega\) give an
integer grading; without it we use the parity grading.

The weight can drop under specialization, but the contact vector
is conserved modulo the intersection vectors of spheres. Put
\begin{equation}\label{eq:spherical}
 \GG=\bigl\{(D_i\cdot\beta)_{i=1}^r:\beta\in\pi_2(M)\bigr\},
 \qquad G_D=\Z^r/\GG,\qquad \lab v=v+\GG .
\end{equation}
Here \(D_i\cdot\beta\) is the degree of \(\OO_M(D_i)\) on the
sphere. We keep the torsion in \(G_D\). For a smooth plane cubic,
for instance, the order is conserved modulo three.

\subsection{The comparison theorem}

\begin{theorem}[The Loop--Floer comparison]\label{thm:all-affine}
For every such \((M,D,A)\) there is an isomorphism of filtered
unital \(\Z/2\)-graded BV algebras over \(\Q\)
\[
             \bigl(\LH^*(X;\Q),F\bigr)
              \ \xrightarrow{\ \sim\ }\
             \bigl(\SH^*(X;\Q),F\bigr).
\]
It preserves the \(G_D\)-grading and takes fusion to the pair-of-pants
product and positive source rotation to Floer marker rotation.
A nowhere vanishing algebraic volume form \(\Omega\) on \(X\)
allows the comparison in the integer gradings it determines.
\end{theorem}

This proves the  Loop--Floer conjecture
\cite[Conjecture~1.3]{LM}. For each fixed polarization we use the
Ganatra--Pomerleano weight filtration \cite{GP}, realized with
the compatible regularization and cofinal data of
Section~\ref{sec:cap-compact}. We do not assert canonical independence
under arbitrary changes of these choices. 

\emph{Earlier comparisons.}
Theorem~1.10 of  \cite{LM} proves the
integer-graded ring comparison over \(\C\) for positive log
Calabi--Yau surfaces with maximal boundary and smooth affine
loop mirror, by identifying both rings with the mirror's
polyvector algebra. The surface argument in \cite[Theorem~C]{ILM}
allows singular affine mirrors: it compares the degree-zero rings
over \(\C\) and the reflexive hulls of the graded algebras, not
the full graded algebras in the singular case.
In degree zero, Pascaleff
\cite[Theorem~1.2]{Pascaleff} constructed a Floer basis for
maximal-boundary log Calabi--Yau surfaces. Ganatra--Pomerleano
constructed the multiplicative weight spectral sequence and the
low-energy logarithmic PSS comparison \cite[Theorem~1.1]{GP},
and Pomerleano identified the degree-zero associated graded
with the face algebra for positive log Calabi--Yau pairs, with
characteristic-zero basis lifts \cite[Theorem~1.2]{Pomerleano}.
The corresponding loop result
\cite[Theorems~1.5--1.6]{LM} identifies the two degree-zero
associated graded rings in that range, but not the lower-weight
terms of their products. Theorem~\ref{thm:all-affine} compares
the filtered products themselves, in all degrees, over \(\Q\),
without a log Calabi--Yau or smooth-mirror assumption. It also
compares the ordinary BV operators.

\subsection{Spectral sequences and finite generation}
Each weight filtration gives a spectral sequence. Its first page
records the contributions of the individual weights. At a given
contact vector the two pages have the same coefficient space.
For positive contact this is the cohomology of the bundle of
normal directions over the corresponding open boundary stratum.
At contact zero it is the cohomology of \(X\). These identifications
give the logarithmic algebra of \cite{LM,GP}.

\begin{theorem}[Contact spectral sequences]\label{thm:pages}
The logarithmic identification of the first pages extends uniquely
to an isomorphism of multiplicative spectral sequences
intertwining the BV operators on every page and preserving
\(G_D\) and the cohomological grading. Its limit is the associated
graded of the comparison in Theorem~\ref{thm:all-affine}.
\end{theorem}

\begin{corollary}[Finiteness]\label{cor:finite}
The two spectral sequences stabilize at a common finite page,
simultaneously in all weights and degrees. For \(H=\LH^*(X;\Q)\)
or \(\SH^*(X;\Q)\), the algebras
\[
       H,\qquad \gr_F H,\qquad
       \operatorname{Rees}_F H=\bigoplus_{p\geq0} F_pH\,s^p
\]
are finitely generated over \(\Q\). In either cohomological grading
\(H^0\) is finitely generated and each \(H^j\) is finite over \(H^0\).
\end{corollary}

For symplectic cohomology, Ganatra--Pomerleano
\cite[Theorem~5.30]{GP} prove finite generation with unit polarization
coefficients and connected strata. Our rational statement allows
arbitrary positive coefficients giving an ample divisor and
disconnected strata. For affine log Calabi--Yau varieties,
Pomerleano \cite[Theorem~1.1]{Pomerleano} proves finiteness of the
whole ring as a module over its degree-zero part over any field.
For loop cohomology the proof in \cite[Section~7.1]{DR} uses
mixed Hodge theory. Here we give a direct argument using
fundamental classes.

\subsection{Consequences for symplectic cohomology}\;

\smallskip
\emph{Theta classes and the affine mirror.} 
For the first applications, assume that \((M,D)\) is a positive
log Calabi--Yau pair. Thus, in addition to the ample divisor \(A\)
supported on \(D\), we have a rational volume form \(\Omega\) on
\(M\) with \(\Div_M(\Omega)=-D\).
By \cite[Theorems~1.5--1.7]{LM}, the normalized fundamental
classes of contact closures form a basis of \(\LH^0_\Omega(X;\Q)\).
These \emph{loop theta classes} are labeled by a contact vector
and a connected component of the corresponding open stratum.
Their leading symbols are the constant contact classes. The zero
label gives the unit. The spectrum of this degree-zero algebra
over \(\C\) is the \emph{affine loop mirror}. We say that the pair
has \emph{maximal boundary} if \(D\) has a zero-dimensional stratum.

Transport the loop theta classes by Theorem~\ref{thm:all-affine}.
They form a contact-filtered basis of \(\SH^0_\Omega(X;\Q)\)
with the prescribed constant symbols, and
\(\SH^{<0}_\Omega(X;\Q)=0\). The degree-zero contact Rees family
degenerates flatly to the boundary face algebra, with separate
faces for distinct connected components of intersections.
These assertions follow from \cite[Theorems~1.5--1.6 and
Sections~15--16]{LM}; they do not require maximal boundary.

With maximal boundary, the spectrum of the complexified
degree-zero symplectic cohomology is an integral normal
Gorenstein \(n\)-fold with canonical singularities and trivial
dualizing sheaf, by \cite[Theorems~A and~E]{ILM}.
On its smooth locus the sheaf associated to symplectic
cohomology is the sheaf of polyvector fields, with divergence as
BV operator; in each degree the double dual over the complex
degree-zero ring gives the global polyvectors on that locus.
This follows from \cite[Theorem~B(i)--(ii)]{ILM}, since the
comparison intertwines the BV bracket as well as multiplication.
In particular, if the mirror is smooth, the whole
complexified symplectic BV algebra is its algebra of global
polyvectors, as in \cite[Theorem~1.8]{LM}. No smoothness
assumption is made on the mirror in the next two assertions.

\smallskip
\emph{Two conjectures in mirror symmetry.}
Gross, Hacking and Keel \cite[Section~0.4, Conjecture~0.8]{GHK}
predicted that logarithmic point descendants compute the coefficient
of the unit in products of theta functions and that the resulting
algebra is the degree-zero symplectic cohomology of the complement.
The formula for the unit coefficient is part of Hacking's
Frobenius structure conjecture \cite[Acknowledgments]{KY}.
Gross and Siebert formulated this identity for their intrinsic
mirror algebra and proved it for two and three inputs
\cite[Conjecture~9.2 and Theorem~9.4]{GS}.

Mandel proved the formula for cluster pairs
\cite[Theorem~1.5]{MandelTheta}. Keel and Yu proved a version
using naive counts of rational curves for affine log Calabi--Yau
varieties containing an open torus \cite[Theorem~1.2]{KY}.
Johnston related these counts to logarithmic descendants
\cite[Theorem~1.1]{JohnstonComparison} and proved the formula
for products of arbitrary length in the Gross--Siebert algebra
\cite[Theorem~1.3]{JohnstonRoot}.

The next corollary realizes the descendant formula for the
ordinary pair-of-pants product in the theta basis transported
from loop cohomology. Setting the curve monomials \(q^\beta\)
equal to one amounts to summing the descendants over curve classes.

For Fano \(M\) we also obtain a symplectic interpretation of
the mirror period formula. Mandel \cite[Theorem~1.12]{MandelPeriod}
proved this formula for cluster Fano pairs and for Fano pairs
whose smooth interior contains an open torus. Johnston
\cite[Theorem~1.1]{JohnstonPeriod} proved it for the intrinsic
mirror in the generality needed here. Tonkonog
\cite[Theorem~1.1]{Tonkonog} proved a related period formula
for the disk potential of a monotone Lagrangian torus.

\begin{corollary}[The symplectic Frobenius structure formula and the quantum period]
\label{cor:floer-descendants}
Let \((M,D)\) be positive log Calabi--Yau with maximal boundary.
Write \(b_p\) for the Floer image of the loop theta class of
label \(p\), and let \(\epsilon\) extract the coefficient of
\(b_0=1\). For nonzero labels \(p_1,\ldots,p_d\), \(d\ge2\),
\[
 \epsilon(b_{p_1}\star\cdots\star b_{p_d})
     =\sum_\beta L_\beta(p_1,\ldots,p_d),
\]
where \(L_\beta\) is the genus-zero logarithmic descendant in
class \(\beta\), with the indicated labeled input contacts,
a zero-contact output through a general point of \(X\), and
insertion \(\psi_{\mathrm{out}}^{d-2}\). The sum is finite.
If \(M\) is Fano, the moments
\(\epsilon((\sum_i b_{e_i})^d)\) are the coefficients of its
regularized quantum period. Here \(e_i\) is the primitive
contact along \(D_i\).
\end{corollary}

For the descendant identity, specialize the higher trace of
\cite[Theorem~E(iii)--(iv)]{ILM} at \(q^\beta=1\) and apply
Theorem~\ref{thm:all-affine} to the resulting loop classes.
The period assertion is the corresponding specialization of
Johnston's period theorem; see
Section~\ref{sec:floer-applications}. It recovers the period,
not the compact quantum product.

Gross and Siebert \cite[Conjecture~1.28]{GS} conjectured that
their theta algebra, whose multiplication is defined by punctured
logarithmic Gromov--Witten invariants, becomes isomorphic after a
suitable base change to degree-zero symplectic cohomology.
The mirror ring prediction goes back to Gross, Hacking and Keel
\cite[Conjectures~0.8 and~0.12]{GHK}. Pascaleff verified it for
the complement of a line and a transverse conic in \(\PP^2\)
\cite[Section~7.2]{Pascaleff}. Hacking and Keel
\cite[Section~4.3]{HK} predicted a correspondence of theta bases,
and Pomerleano \cite[p.~1666]{PomerleanoOWR} conjectured
multiplicativity of his additive identification.

We establish the Gross--Siebert conjecture for positive log
Calabi--Yau pairs with maximal boundary. We identify the images
of the theta functions and recover the contact Rees family by
a one-parameter specialization.

\begin{corollary}[The Gross--Siebert conjecture and the contact Rees family]
\label{cor:floer-enumerative}
Under the same maximal-boundary hypotheses, the polynomial
Gross--Siebert theta algebra identifies, after setting
\(q^\beta=1\), with \(\SH^0_\Omega(X;\Q)\), taking its theta
functions to the classes \(b_p\). Its base change
\(q^\beta\mapsto s^{A\cdot\beta}\) identifies with the
degree-zero contact Rees algebra.
\end{corollary}

Equality of the two- and three-input traces by itself compares
only the quotients by the trace radicals
\cite[Theorem~D]{ILM}. Theorem~E of \cite{ILM} supplies the
vanishing of the radical at the augmentation, so the full
based algebra comparison applies even for singular mirrors.
Section~\ref{sec:floer-applications} gives the Rees identification,
which retains the polarized degree, not independent curve-class
variables on the Floer side.

\smallskip
\emph{De Rham and Hodge consequences.}
Theorem~\ref{thm:all-affine} and
\cite[Theorems~1.1--1.2 and~4.1]{DR} give a filtered de Rham
realization of complex symplectic cohomology. In the volume
grading they transport rational mixed Hodge structures to the
finite contact pieces and, by Theorem~\ref{thm:pages}, to the
contact spectral sequence. The de Rham compact-support boundary
computes the pair-of-pants product; on an affine collision
factor it is computed by a residue. These are fixed-fibre
statements for the chosen comparison.

For a positive log Calabi--Yau pair with maximal boundary,
torsion over degree zero in degree \(j\) is the Hodge weight piece \(W_{2j-1}=W_{2j-2}\); the quotient
has type \((j,j)\) on each finite contact piece. The complex
Hodge filtration splits off the torsion as a BV ideal, by
\cite[Theorem~1.5]{DR}; this is not a rational splitting.
A different application of \cite[Theorem~8.1]{DR} applies if
\(K_M+D\sim_{\Q}cA\) for \(c>0\) and every normal torus bundle
over a contact stratum, including \(X\) at contact zero,
has \(H^j\) pure of weight \(2j\).
The logarithmic first-page algebra then lifts by a filtered
unital BV isomorphism to symplectic cohomology, by composing
the inverse of the logarithmic splitting with
Theorem~\ref{thm:all-affine}. This construction does not
identify the lift with a particular Floer logarithmic PSS map.

If \(D\) is smooth ample anticanonical and \(n\ge2\), the
spectral sequence degenerates at \(E_1\). Floer BV vanishes
except possibly out of degrees \(n\) and \(n+1\); the image
from degree \(n+1\) lies in the contact-zero image of
\(H^n(M;\Q)\). On the positive-contact symbols in degree
\(n\) it is \(m\,p^*p_!\) at order \(m\), where \(p\) is
the oriented normal circle bundle. These follow by transport
from \cite[Theorem~8.2]{DR}.
For example, for a smooth plane cubic the product and BV
operator of \cite[Theorem~9.1]{DR} give the full filtered
symplectic BV algebra, with the same normalizations
(Example~\ref{ex:floer-cubic}).

\subsection{Sketch of the proof}

Two questions remain after identifying the first pages. Do the
same lower-weight classes die on subsequent pages? Do products
have the same lower-weight terms? Even if all differentials vanish,
the second question persists. For example, on \(\C^\times\) the
standard classes of windings \(1\) and \(-1\) multiply to zero on
the first page and to the unit in the Laurent ring.

\emph{From a cap to a formal loop.}
An arbitrary Laurent series need not converge on any circle.
We go in the other direction. A cap is a map on a sphere with
one cylindrical end and a marked point. It solves the Floer
equation near the end and is holomorphic near the mark. Its
expansion at the mark gives a formal loop, and its limit at the
end is a Hamiltonian orbit. We use caps with contact of weight
\emph{at most} a given bound. At the mark, the weighted contact
of the remaining map drops by the energy concentrated there.
Keeping the principal map therefore leaves a point of the
same closed stage. On the layer where the
input and output weights agree there is no energy for a bubble.
The cap then gives the low-energy logarithmic Piunikhin--Salamon--Schwarz
(PSS) map of \cite{GP}. In Appendix~\ref{app:direct-pss} we check
invertibility on this layer directly. For a suitable perturbation
the incidence matrix is triangular and each diagonal entry is
the signed count of one regular cap.

\emph{How a singular class gives a Floer cochain.}
Locally the space of loops with bounded poles is a product of a
possibly singular finite-dimensional variety and a space of free
coefficients. We show that the same variety parametrizes the finite part
of the convergent germs on a small contour. Holding this parameter
fixed, we solve the equation outside the contour with the remaining
coefficients as boundary variables. After finitely many auxiliary
perturbations the solution space is locally a family of oriented
manifolds with corners over the finite part. Pulling a Borel--Moore
class through these oriented fibres accounts for the dimension shift
in loop cohomology. The faces where Floer trajectories break supply
the Floer differential. This gives maps on the stages compatible
with their localization sequences. The calculation on each layer
now proves the additive comparison by induction.

\emph{Two ways to degenerate a cap.}
Put two marks in one holomorphic neighbourhood. Bringing them together
along a real interval realizes the specialization defining fusion.
At the separated end, stretch a neck around each mark. The limiting
pieces are two one-marked caps and a pair of pants. When a trajectory
breaks along a neck it can be assigned to either adjacent piece.
We resolve the intersections of the corresponding closed pieces
to count each configuration once. Comparing the two ends of the
family gives the product identity at every bounded weight.

\emph{Rotating a cap.}
We also let the marker turn once. At the first end of a new
one-neck family the whole cap turns, so its expansion sees source
rotation. At the split end the angle lies on a continuation
cylinder and its count is the Floer BV operator. It is important
here that the angle enter the Fredholm problem on the cylinder,
rather than asking for regularity at every fixed angle.

\emph{Removing the bound.}
The cap data may depend on the bound. To pass to the full rings
we need comparisons that agree when restricted to smaller weights.
Two comparisons with the same leading terms differ by a triangular
automorphism with ones on the diagonal. After taking logarithms,
the changes still possible at a fixed weight bound form a descending
sequence of linear subspaces as the larger bound increases.
Finite dimensionality forces stabilization. We can then choose
compatible comparisons over \(\Q\).

\emph{Finiteness from the one-mark comparison.}
The constant on an exact contact stratum lifts to its own pole
stage by taking the fundamental class of its closure. In particular
the constants for a single turn around each boundary component
have no outgoing differentials, on either side. Their products
act on all pages. The first page is finite as a module over the
polynomial ring acting by these classes, so its increasing
sequence of boundary submodules stabilizes.

\emph{Normalization.}
Suppose \(\Div_M(\Omega)=-D\) and \(n=\dim X\) components meet.
The comparison need not be specified anew on the whole ring:
Theorem~\ref{thm:normalized-rigidity} shows that its associated
graded determines it modulo torsion over degree zero. It determines
it completely for surfaces and for smooth affine loop mirrors.

\subsection*{Organization}
Section~\ref{sec:log} describes the filtrations, proves conservation
of the contact class and reduces the algebra comparison to bounded
weights. Sections~\ref{sec:convergent-factors}--\ref{sec:cap-fredholm}
treat convergent germs, compactness and the relative cap equation.
Sections~\ref{sec:cap-transfer} and~\ref{sec:cap-split} construct
the transfer and analyze the split endpoint.
Section~\ref{sec:finite-caps} proves both comparison theorems.
Section~\ref{sec:finite-generation} proves Corollary~\ref{cor:finite}.
Section~\ref{sec:normalized} studies normalized comparisons.
Section~\ref{sec:floer-applications} proves the enumerative
applications and records the cubic example.
Appendix~\ref{app:direct-pss} gives the finite-level calculation
for the signed logarithmic PSS map.

\subsection*{AI use}
This article is part of the Loop and Mirrors project conceived,
guided and curated by N.~Budur. The text and proofs were generated
and revised with AI and have not been verified yet by a human.

\subsection*{Acknowledgement}
The project acknowledges support from the grants
KU Leuven Methusalem METH/21/03, FWO G0B3123N, FWO G021127N.

\section{The filtrations and the reduction to bounded weight}\label{sec:log}

\subsection{The logarithmic algebra}
We use \(\N=\{0,1,\ldots\}\) and write \(e_i\) for the standard
basis vectors of \(\Z^r\).

For \(I\subseteq\{1,\ldots,r\}\) put
\[
    D_I^\circ=\Bigl(\bigcap_{i\in I}D_i\Bigr)
                         \setminus\bigcup_{j\notin I}D_j,\qquad
    \one_I=\sum_{i\in I}e_i .
\]
Thus \(D_\varnothing^\circ=X\). Call \(I\) a face if
\(D_I^\circ\ne\varnothing\), and call \(v\in\N^r\) a contact vector
if \(\supp(v)=\{i:v_i>0\}\) is a face.

For a face \(I\) let \(S_I\) be the fibre product over \(D_I^\circ\)
of the unit circle bundles in \(N_{D_i/M}|_{D_I^\circ}\), \(i\in I\).
Put \(S_\varnothing=X\), \(H_I=H^*(S_I;\Q)\), and \(H_I=0\) for a
nonface. To define the restriction \(r_{I,J}:H_I\to H_J\) for
\(I\subseteq J\), form the oriented real blowup of \(M\) along \(D\).
In coordinates \(z_i=r_i e^{\sqrt{-1}\theta_i}\) it retains \(\theta_i\)
also at \(r_i=0\). The open corner indexed by \(I\) is \(S_I\).
Its inclusion in the corresponding closed corner is a homotopy
equivalence, by collars of the remaining faces. Thus the inclusions
of closed corners give the stated maps. They compose under chains of
inclusions.

Write \(I(v)=\supp(v)\). The logarithmic algebra is the direct sum
\begin{equation}\label{eq:log}
      \Hlog^*(M,D;\Q)=\bigoplus_{v\in\N^r}H_{I(v)}t^v .
\end{equation}
For \(I=I(v)\), \(J=I(v')\), \(K=I\cup J\) its multiplication is
\begin{equation}\label{eq:cup}
 (\alpha t^v)(\beta t^{v'})=
     \bigl(r_{I,K}\alpha\smile r_{J,K}\beta\bigr)t^{v+v'} .
\end{equation}
The unit is \(1t^0\). The filtration is the sum of the summands of
weight at most the specified bound. A class
\(\alpha\in H^p(S_{I(v)};\Q)\) gives a class of parity \(p\bmod2\).
In the presence of a volume form write
\[
  \Div_M(\Omega)=-\sum_i a_iD_i,\qquad
  \mu_\Omega(v)=2\sum_i(1-a_i)v_i,\qquad
  |\alpha t^v|_\Omega=p+\mu_\Omega(v).
\]
In particular a logarithmic volume form with simple poles along all
the \(D_i\) gives no shift. All generators and lifts used below are
homogeneous in the chosen grading.

\subsection{The input from the two constructions}
On the loop side a
\(\C\)-valued loop \(\Spec\C((z))\to X\) extends uniquely to
\(\Spec\C[[z]]\to M\) by properness. Writing \(s_i\) for a local
equation of \(D_i\), the order of its pullback is \(v_i\). Choose a
very ample multiple \(lA\) and a basis of sections beginning with
the section cutting out \(lA\). Dividing the remaining sections by
it gives functions \(g_j\) embedding \(X\) in affine space. The stage
of weight at most \(P\) is defined by the Laurent bounds
\(g_j\in z^{-lP}\C[[z]]\), with the corresponding equations in
families. Indeed the largest pole order of the \(g_j\) on a loop is
\(l w(v)\), since the sections have no common zero. One uses
normalized Borel--Moore homology, written cohomologically. Locally
a finitely presented \'etale chart has the form \(Y\times\A^J\),
where \(Y\) has finite type and \(J\) may be countable. The
projection \(\pi\) to \(Y\) is called a finite factor. With \(\Omega\)
the coefficient complex is locally \(\pi^{-1}\omega_Y[-2c_\pi]\),
where \(\omega_Y\) is the Verdier dualizing complex and \(c_\pi\)
is the volume index. Moving one complex coordinate from the free
factor to \(Y\) raises \(c_\pi\) by one, cancelling the shift in
\(\omega_Y\). In parity the coefficient complex is the pullback of
the two-periodization of \(\omega_Y\). Proper trace for closed inclusions gives the
transition maps. The product is specialization from two separated
punctures to a single puncture. See \cite[Sections~3--4, 6--10]{LM}.

On the symplectic side one uses the complement with the Liouville
structure from the ample boundary and the cofinal Hamiltonians of
\cite[Section~2]{GP}. A summand near a corner has winding vector \(v\) and
the interior contribution has vector zero. The continuation maps
respect the weight bound, and the pair-of-pants operation sends
weights at most \(P,Q\) to weight at most \(P+Q\). Here and below a
stage may be taken after the direct limit in Hamiltonian slope. Its
filtration on the final group is the image of stage cohomology, not
necessarily the stage cohomology itself.

We recall the spectral sequence statements of
\cite[Theorems~1.1, 1.2, 4.2]{LM} and
\cite[Section~2.4, Theorems~3.18, 4.30, 4.31 and Remark~4.32]{GP}.
Both increasing filtrations give convergent multiplicative spectral
sequences with
\begin{equation}\label{eq:ss}
 E_1(P)=\bigoplus_{w(v)=P}H_{I(v)}t^v,\qquad
 d_s:E_s(P)\longrightarrow E_s(P-s)[1],\qquad
 E_\infty(P)=\gr_P H .
\end{equation}
Here \(H\) denotes the respective abutment and \([1]\) indicates that
\(d_s\) raises total cohomological degree by one. The loop
first-page product is \eqref{eq:cup}. On the Floer side the
symbol is the low-energy logarithmic PSS map. It uses a punctured
sphere with a specified tangency at one marked point and one
Hamiltonian end. The weight-zero identification gives the ordinary
unit. The filtrations are exhaustive, vanish below zero, and have
finite-dimensional successive quotients at each finite weight.
For clarity we check the signed symbol and its product with our
conventions in Section~\ref{sec:finite-caps}. The finite-level
invertibility and the signed first-page calculation there do not
require a comparison with the sign choices in \cite{GP}.

\emph{Orientation and differential conventions.}
Use the orientation modules of \cite[(2.68)--(2.73), (3.22)]{GP},
generated by the two orientations of a determinant line with
their sum zero. Write \(o_x\) for the negative capping determinant
line of \(x\). For a rigid trajectory use the positive translation
\(\partial_s u\) first. For a rigid operation use the determinant
isomorphism with its inputs in tensor order. In particular a pair
of pants closes its inputs by
\(\det D_P\otimes o_y\otimes o_z\simeq o_x\).
There is no subsequent pairing of two graded duals. This is the
ordinary symplectic cohomology convention of
\cite[Sections~17.5, 17.10--17.16]{Ritter}. Indeed
\cite[Definition~17.2]{Ritter} caps a given positive list in
reverse order, whereas \cite[Section~17.13]{Ritter} already
reverses that list for the operation. For the output, pairing
a positive cap with a negative one to give the complex
orientation identifies their orientation generators. A change
of trivialization glues complex-oriented even factors, hence
induces the same comparison on orientation modules
\cite[Proposition~1.4.10]{Abouzaid}; cf.\ \cite[Remark~4.32]{GP}.
More explicitly, a
change of frame clutches a complex vector bundle \(E\) on the
sphere. The change in the capping determinant is the factor
\(\det_{\mathbb R}\bar\partial_E\otimes
 (\det_{\mathbb R}\C^n)^{-1}\), or its inverse. This is the
linear evaluation exact sequence at the gluing point, with
finite-dimensional stabilization if needed. Two such changes
compose: both evaluation targets are even and the identification
on the closed pieces preserves complex orientation by deformation
to complex-linear operators. Hence the comparisons commute with
ordered gluing in families, without requiring the orbit to bound a
disc. The corresponding index change need only be even.

Write \(d_F\) for this left differential with the usual tensor rule.
We take the ordinary telescope of continuation \(c\):
\(D(a)=d_Fa,\ D(qb)=(c-1)b-qd_Fb,\ |q|=-1\).
Equivalently, to write the telescope as in \cite[(2.110)]{GP},
put \(d_Ra=(-1)^{|a|}d_Fa\) in the finite right-differential slots.
The same product obeys
\(d_R(ab)=(-1)^{|b|}(d_Ra)b+a\,d_Rb\).
The resulting telescope differential on \(qb\) is
\(q d_Fb+(-1)^{|b|}(c-1)b\); the filtered change
\(a\mapsto a,\ qb\mapsto(-1)^{|b|}qb\) gives the ordinary
telescope above, including on subquotients. This specifies
our convention in that formula. Substituting \(d_F\) for
\(d_R\) there without changing the displayed signs would
multiply the connecting map from degree \(j\) by \((-1)^j\).
Equivalently one takes the direct limit of finite localization
sequences with \(d_F\), since filtered direct limits of vector
spaces are exact. Indeed \(c-1\) on the direct sum of successive
complexes is injective by the first nonzero summand test and its
cokernel is their direct limit, on every stage and layer.
In both theories connecting maps take the
differential of a lift.

\subsection{The spherical contact grading}\label{sec:labels}
The same quotient \eqref{eq:spherical} occurs in two ways. On a
family of formal loops, exceptional curves account for the change
of contact. On a Hamiltonian orbit, a change of capping disc
contributes a sphere. The former argument extends the proportional
divisor calculation of \cite[Lemmas~13.11 and~13.13]{LM}.

\begin{lemma}[Specialization of contact vectors]\label{lem:trait}
Let \(R=\C[[\tau]]\), let \(s_a\in\tau R\) be finitely many distinct
series, and set \(q(z)=\prod_a(z-s_a)\). For a map
\[
             \Spec R[[z]][1/q]\longrightarrow X
\]
write \(v_a\) for the generic contact vector at \(z=s_a\) and \(u\)
for the special contact vector at \(z=0\). Then \(\sum_a v_a-u\)
is a sum of intersection vectors of maps \(\PP^1\to M\) with
positive integral multiplicities. In particular
\(\sum_a\lab{v_a}=\lab u\).
\end{lemma}

\begin{proof}
Expand in \(z-s_a\) and invert \(\tau\) for the generic loops,
and reduce modulo \(\tau\) for the special loop. The rational
map from the regular surface \(\Spec R[[z]]\) to \(M\) extends
in codimension one by properness. Resolve its indeterminacy at
the closed point by point blowups \cite[Tag~0C5H]{Stacks}, giving
\(h:T\to M\). With \(E_j\) the exceptional curves and \(L,B_a\)
the strict transforms of the special fibre and the graphs,
\[
       \Div(\tau)=L+\sum_j m_jE_j,\qquad
       h^*D_i=\sum_a v_{a,i} B_a+\sum_j b_{ij}E_j .
\]
There are no other components since the map lands in \(X\) off
the graphs before blowing up. The transforms \(L,B_a\) are
isomorphic to the original traits. Thus \(h^*D_i\cdot L=u_i\)
and \(B_a\cdot\Div(\tau)=1\), by restriction to the traits.
The principal divisor \(\Div(\tau)\) has degree zero on each
proper \(E_j\). Computing \(h^*D_i\cdot\Div(\tau)\) in both orders
now gives
\[
       \sum_a v_{a,i}-u_i
        =\sum_j m_j\deg (h|_{E_j})^*\OO_M(D_i).
\]
Each \(E_j\) is a projective line. The degrees can be negative
when its image lies in \(D_i\).

This applies to the monic completion used for collision. Indeed
the \(q\)-adic completion of \(R[z]\) is \(R[[w]][z]/(q(z)-w)\)
by successive monic division. This finite free algebra over
\(R[[w]]\) has local closed fibre \(\C[z]/(z^{\deg q})\), hence
is complete local in its maximal ideal topology. Eliminating \(w\)
in the completed presentation gives \(R[[z]]\).
\end{proof}

\begin{proposition}[Contact labels]\label{prop:label}
Both theories are graded by \(G_D\), with label \(\lab v\) on
\(H_{I(v)}t^v\). The localization sequences and the differentials
preserve labels, and products add them.
\end{proposition}

\begin{proof}
\emph{Formal loops.}
On each bounded stage the label defines a partition into algebraic
open-and-closed subsets. We justify passing from traits to this
assertion because the stage need not be of finite type.
Use an \'etale chart \(Y\times\A^J\) as above, enlarging the
finite factor \(Y\) to retain any specified finite list of
coefficients. At one puncture the label is constructible on such
a factor. Indeed, divide the homogeneous tuple \((1,g_1,\ldots)\)
by its lowest power of \(z\), with exponent between \(-lP\) and
zero. On each chart where a resulting constant coefficient is a
unit, the centre and the tests of order along \(D_i\) through
\(\lfloor P/k_i\rfloor\) use only finitely many coefficients.
This follows by power series division and a finite cover of \(M\)
trivializing the boundary equations.

If a part of this finite constructible partition of \(Y\) were
not closed, choose a closed point of its closure outside the
part. Cut a curve through the point with generic point in the
part, normalize and complete at a point above the chosen one.
Lifting by the zero section of the affine factor gives a trait
contradicting Lemma~\ref{lem:trait}. Thus all parts are closed,
hence also open.

On the binary collision stage use the sum of the two labels off
the collision and the single label at collision. Retain the
collision parameter on \(Y\). On each of its nonzero and zero
loci this partition is open and closed by factorization and the
one-puncture result. Each part there is pulled back from its
restriction to the zero section, since the affine fibres are
connected. This gives a constructible partition of \(Y\).
The same curve argument across the collision now uses the two
graphs in Lemma~\ref{lem:trait}. The partitions agree on overlaps
by their pointwise definition and descend to the stages. They
are unchanged on increasing a pole bound. Localization and proper
trace respect the resulting direct sums of coefficient complexes.
Specialization along the collision stays in the same part, proving
additivity for fusion.

\emph{Hamiltonian orbits.}
For an orbit contractible in \(M\) take the intersection vector
of a capping disc in \(M\) with boundary in \(X\), modulo \(\GG\).
Orient its boundary in reverse Hamiltonian time, as on a cap
truncated at a negative end. Two discs differ by a sphere.
Closing a Floer or continuation cylinder in \(X\) by two such
discs, or a pair of pants by three, again gives a sphere.
The output and input boundary orientations are opposite. This
proves preservation for cylinders and addition for products.

The orbits contractible in \(M\) give a subcomplex closed under
products. Cylinders preserve the free homotopy class in \(M\),
so this subcomplex is a direct summand. The logarithmic PSS
caps on the first page have precisely the prescribed marked
intersections \cite[Definition~3.12 and proof of Corollary~5.20]{GP}.
Their ends are therefore contractible in \(M\) and have label
\(\lab v\). After passage to the direct limit in slope the other
summand has zero cohomology on each layer, hence at each stage
by induction in the localization sequences. This gives the stated
grading on all of symplectic cohomology.
\end{proof}

\subsection{Passing from bounded weights to the full rings}
\label{sec:exhaustion}
The geometric construction will use a different Hamiltonian and
possibly different perturbations for each weight bound. We first
explain why this suffices.

Write \(D^L_p\) for the cohomology of the loop stage of weight at
most \(p\), \(V_p\) for the cohomology of its quotient by the
previous stage, and \(s_p:D^L_p\to V_p\) for the symbol map. Thus
\(V_p\) is the summand of weight \(p\) on the first page, and
\(\ker s_p=\operatorname{im}(D^L_{p-1}\to D^L_p)\).  Set \(D^L_{-1}=0\).
The corresponding Floer spaces are \(D_p^S,V'_p\), obtained by taking the
direct limit in slope at each fixed weight.  All these spaces are
finite dimensional. For \(V_p,V'_p\) this follows from the
finitely many contact strata of weight \(p\). For \(D^L_p,D^S_p\)
it follows by induction from the localization sequences.  Put
\[
 \mathcal R=\varinjlim_p D^L_p,\qquad F_p \mathcal R=\operatorname{im}(D^L_p\to \mathcal R)
\]
and define \(\mathcal R'\) similarly.  A loop product of stage classes of
weights bounded by \(i,j\) is defined at stage \(i+j\).  Here and below graded maps preserve the \(G_D\)-grading together
with parity or the grading given by \(\Omega\). Only cohomological
degree enters the signs.

\begin{lemma}\label{lem:bounded-to-full}
Suppose that, for every \(N\), there are graded rational
isomorphisms \(D^L_p\to D^S_p\) for \(p\le N\), commuting with the
transition maps and with symbols under fixed isomorphisms
\(V_p\to V'_p\).  Suppose they preserve products of stage
classes in weights \(i,j\) with \(i+j\le N\) after passage to
\(\mathcal R'\). Explicitly, the image of the loop product must
equal the product in \(\mathcal R'\) of the two images.  Then there is a filtered unital graded rational algebra
isomorphism \(\mathcal R\to \mathcal R'\), inducing the prescribed comparison on
leading terms.
\end{lemma}

\begin{proof}
Fix \(P\).  For \(p\le P\) the increasing kernels
\(\ker(D^L_p\to D^L_N)\) stabilize for large \(N\), with union
\(K_p=\ker(D^L_p\to \mathcal R)\).  Choose one \(N\ge P\) giving equality
for all these \(p\), on both sides.  The comparison through \(N\)
carries \(K_p\) to \(K'_p\), so induces a filtered isomorphism
\(F_P \mathcal R\to F_P \mathcal R'\) preserving products of elements of \(F_i \mathcal R\)
and \(F_j \mathcal R\) for \(i+j\le P\).  Its associated graded map is
determined by the fixed symbol maps, since
\[
  \operatorname{gr}_p \mathcal R
        =D^L_p/\bigl(\operatorname{im}D^L_{p-1}+K_p\bigr)
        \simeq \operatorname{im}s_p/s_p(K_p),
\]
and similarly on the other side.  This argument uses neither a
uniform degeneration bound nor finite generation of the rings.

Let \(T_P\) be the nonempty set of all such partial isomorphisms
with these fixed graded maps.  It is a torsor by precomposition
under the group \(G_P\) of filtered graded automorphisms of
\(F_P \mathcal R\) inducing the identity on the associated graded and
respecting the same products.  These conditions are preserved
by inversion and restriction to smaller bounds.

The logarithm preserves the label decomposition, since it is a
polynomial in the automorphism. It identifies \(G_P\), as a set,
with the vector space of
label-preserving degree-zero endomorphisms \(L\) of \(F_P \mathcal R\)
lowering filtration
by at least one and satisfying
\[
      L(ab)=L(a)b+aL(b),\qquad
       a\in F_i \mathcal R,\ b\in F_j \mathcal R,\ i+j\le P .
\]
In fact the logarithm and exponential are finite sums.  For
\(u\in G_P\), the polynomial \(u^t=\exp(t\log u)\) respects
each indicated product for all nonnegative integers \(t\), hence
identically. Differentiating at zero proves the displayed rule.
Conversely its iterates give the binomial formula for
\(L^m(ab)\), so \(\exp L\) respects all these products.

For fixed \(P\) the images of \(G_Q\to G_P\), \(Q\ge P\),
therefore stabilize. Under logarithm they form descending vector
subspaces in a finite dimensional space, since logarithm commutes
with restriction.  The images of \(T_Q\to T_P\) are descending
nonempty cosets of these images and hence also stabilize.  Write
\(T_P^\infty\) for the stable image.  Then
\(T_{P+1}^\infty\to T_P^\infty\) is onto, as one sees by choosing \(Q\)
large enough for stabilization at both bounds and restricting from
\(T_Q\).  Successive lifts now give a compatible sequence.
Its union is the desired graded multiplicative isomorphism, and
the union of the inverses is its filtered inverse.  A surjective
ring isomorphism carries the unit to the unit.

The same argument allows an additional homogeneous linear
operator preserving the filtration, if the operators on the
two limits are intertwined on the images of all stage classes
through \(N\) by each bounded comparison. Indeed the partial
maps just constructed intertwine these operators on \(F_P\).
Impose this condition on \(T_P\) and commutation on \(G_P\).
Under logarithm commutation is precisely another linear
condition, so the same stabilization and lifting apply.
\end{proof}

\section{Convergent germs and formal finite factors}
\label{sec:convergent-factors}

The correspondence used in the proof is
\[
  \{\text{formal loops of bounded weight}\}
    \ \xleftarrow{\ \text{germ}\ }\ \{\text{caps}\}\
    \xrightarrow{\ \text{output}\ }\ \{\text{Hamiltonian orbits}\}.
\]
Only the left arrow concerns us in this section. We need to read
the same finite-dimensional parameters on formal series and on
holomorphic maps with a Sobolev trace. For multiplication we need
this also when two marks come together.

Near two marks \(a,-a\) we use the parameter \(q=z^2-a^2\).
A pair of formal germs at distinct points need not extend to one
connected neighbourhood. Even \(z\), a unit at each of the two
points when \(a\ne0\), vanishes between them. We work on the whole
inverse image of a small \(q\)-disc, writing functions as
\(u_0(q)+zu_1(q)\). The same description works at \(a=0\).

\subsection{The coefficient space}
Fix $X\subset\mathbb A^N$ smooth affine of dimension $n$, cut out
by a tuple $f$ generating its defining ideal.  Write
\[
 q=D(z)=\prod_{i=1}^k(z-a_i),\qquad
 O_R=R[[q]][z]/(D(z)-q),\qquad E_R=O_R[1/q].
\]
Here $R$ is a complex algebra and $D(z)$ temporarily denotes the
monic polynomial of the marks. The marks can vary and coincide.  In the basis
$1,z,\ldots,z^{k-1}$, the order $\nu$ of a tuple is its least
$q$-exponent.  In this section a bounded stage is
\[
 S_b(R)=\{x\in q^{-b}O_R^N:f(x)=0\},
\]
possibly with finitely many additional equations and open conditions
on its coefficients.  Thus we can impose the bounds at the individual
marks and the smaller pole stages.  We allow a finite dimensional
parameter space for the marks and these extra conditions. For
example, for two input bounds $p_1,p_2$ in the embedding of
Section~\ref{sec:log}, take $b=l\max(p_1,p_2)$ and impose
\[
      (z-a_1)^{lp_1}(z-a_2)^{lp_2} x\in O_R^N.
\]
Only finitely many negative coefficients have to vanish. When the
marks coincide the bound is exactly $l(p_1+p_2)$ in $z-a_1$.
This is the closed family of \cite[Section~6.2]{LM}.

Choose $r>0$ so that $D$ is unramified over $|q|=r$, and restrict
the parameters to a neighborhood where this remains true.  Write
$\mathcal H=H^\sigma(|q|=r;\mathbb C)$, $\sigma>1/2$, and write
$\mathcal H_+$ for its subspace of nonnegative modes.  Use the
Laurent expansion in $q$, so that the squared norm is equivalent
to $\sum_j(1+|j|)^{2\sigma}|u_jr^j|^2$.  The space $\mathcal H$
is a Banach algebra by weighted convolution and
$\sum_j(1+|j|)^{-2\sigma}<\infty$.  Let $T_m$ retain the modes
of exponent less than $m$. It has finite rank on any space with a
fixed lower bound.

Define $S_b^{\rm an}$ by the same equations in
$q^{-b}\mathcal H_+^{kN}$ using the multiplication table of
$O_{\mathbb C}$.  The latter has polynomial entries in $q$ and
the marks.  These are precisely the boundary values of maps on
$|D(z)|<r$ meromorphic in the affine coordinates, with
$q^b x$ holomorphic and with the indicated Sobolev regularity.
Indeed, pushforward of holomorphic functions under $D$ is free
in the displayed basis.  Locally over a value of $q$ this follows
by division by $D(z)-q$ at each inverse image and the Chinese
remainder theorem. Uniqueness makes the polynomial remainders glue.  On the
boundary the change of variables is an invertible Vandermonde
matrix on each evenly covered arc, with smooth coefficients.
This proves the assertion about the norms as well.  We use the
$q$-coefficient description for variation of the parameters.

\begin{lemma}[Analytic finite factors]\label{lem:analytic-factors}
Choose a relative finite factor of \cite[Section~7]{LM}, retaining
the marks and the other base parameters. Near a trace $x$ with a
chosen lift to this chart, the analytic germ is a product
\[
                  (Y^{\rm an},y_*)\times(K,0)
\]
over the same finite factor $Y$, where $K$ is a closed complex
Hilbert subspace of $q^{-b}\mathcal H_+^{kN}$. The statement concerns underlying reduced
analytic spaces. Formal vertical tangents are taken before reduction. The product chart and its inverse are restrictions of holomorphic
maps in ambient coordinates. The image of the
differential in the $K$ direction is exactly the space of Sobolev
traces in the formal vertical tangent space.

The assertion applies after retaining any finite list of additional
coordinates and on common finite-factor refinements. A compact set
of traces is covered by finitely many such neighborhoods.
\end{lemma}

\begin{proof}
Write the formal chart and its map to the stage as
\[
           U=Y\times\A^J\xrightarrow{\ \Phi\ } S_b ,
           \qquad \Phi(y_*,\lambda_*)=x .
\]
The map $\Phi$ is \'etale of finite presentation. Fix a local lift near $x$ and denote
its projection to $Y$ by $\pi$. The formal vertical tangent space
is the kernel of $d\pi$ on the tangent space of the stage.
Use affine coordinates on $Y$
including the base parameters. Each coordinate of $\pi$ and each
individual coordinate of the lift to $\A^J$ is locally a holomorphic
function of finitely many coefficients and the parameters, with
an ambient extension. Indeed, a local \'etale presentation uses
finitely many equations with invertible Jacobian in the auxiliary
variables. Their coefficients and the functions in question involve
only finitely many coordinates of the stage. Apply the ordinary
implicit function theorem. In the other direction each coefficient
of $\Phi$ is regular in $y$ and finitely many $\lambda_j$.

\smallskip\noindent
\emph{The vertical tangent space.}
Put $E=q^{-b}\mathcal H_+^{kN}$ with the induced boundary norm.
Denote by $T$ the differential at $x$ of the extra finite equations
and of $\pi$, using the ambient extensions and holding the parameters
fixed. Set
\[
               K=\{h\in E:df_x h=0,\ Th=0\}.
\]
This is a closed subspace. By the unique lifting property over the
dual numbers it is exactly the intersection of $E$ with the formal
vertical tangent space, computed on the original scheme.
Consequently there is a linear map $L:K\to\C^J$ with
$d_\lambda\Phi_{(y_*,\lambda_*)}Lh=h$. Each component of $L$ is
bounded, by the finite coefficient description of the lift.
No norm on $\C^J$ is needed.

\smallskip\noindent
\emph{Extending a finite jet.}
Smoothness lifts
the identity of $X$ to its first infinitesimal neighborhood in
affine space. Polynomial representatives give a map $p$ with
\[
       p(u)-u=G(u)f(u),\qquad
       f(p(u))=B(u)(f(u),f(u)),
\]
where $B$ is bilinear in the last two entries. In particular
$P=dp_x$ has image $\ker df_x$ on the full boundary space and
fixes that kernel. On a bounded neighborhood of $x$ in the full
boundary Banach algebra, uniformly for nearby parameters, we have
\[
 \|p(u)-u\|\le A\|f(u)\|,\qquad
 \|f(p(u))\|\le A\|f(u)\|^2 .
\]
After shrinking the initial neighborhood the increments are summable
and the iterates stay within the original neighborhood. Thus the iterates converge
locally uniformly to a holomorphic map $\rho$ with $f(\rho(u))=0$
and $d\rho_x=P$, since $P^2=P$.

There is also a constant $C\ge0$ such that, for tuples of order
at least $-b$, an error $f(u)$ of order $e>C$ gives an increment
of order at least $e-C$ and a new error of order at least $2e-C$.
Indeed the entries of $G$ and $B$ have a uniform lower order bound.
Enlarge $C$ to bound also the loss of order in polynomial differences
of $f$ and the pole order of $dp$. If $u$ agrees below
order $m>2C$ with an exact formal solution, then $e\ge m-C$.
Continuity of each Laurent coefficient shows that $\rho(u)$ agrees
with $u$ below order $m-2C$. In particular the correction
preserves the original pole bound.

For $\eta\in K$ near zero put
\[
 u(y,\eta)=T_m\Phi(y,\lambda_*+L\eta)+(1-T_m)(x+\eta).
\]
Use the parameters given by $y$ in the multiplication table.
Only finitely many components of $L$ occur. At $(y_*,0)$ this
tuple is $x$, and its derivative in $\eta$ is the inclusion of $K$.
Choose $m$ so large that all the extra conditions, the local
\'etale presentation and $\pi$ use only modes below $m-2C$.
The correction $\psi(y,\eta)=\rho(u(y,\eta))$ then satisfies
\[
        \pi(\psi(y,\eta))=y,\qquad
        d_\eta\psi_{(y_*,0)}h=Ph=h\quad(h\in K) .
\]
Indeed its retained coefficients agree with those of the displayed
formal solution, whose lift is on the chosen local branch by
continuity of the finitely many auxiliary coordinates. For ambient
extensions project the output of $\rho$ back to $E$.

\smallskip\noindent
\emph{Uniqueness.}
Let $Q:E\to K$ be orthogonal projection. The implicit function
theorem applied to $Q(\psi(y,\eta)-x)$ in the variable $\eta$
gives a local right inverse to
\[
                v\longmapsto (\pi(v),Q(v-x)).
\]
Here one first applies the theorem to ambient extensions and then
restricts to $Y^{\rm an}$. We show this map is injective near $x$.

For $h\in E$ we claim
\[
       \operatorname{dist}_E(h,K)
             \le C'\bigl(\|df_x h\|+|Th|\bigr).
\]
Indeed $Ph\in E'=q^{-b-C}\mathcal H_+^{kN}$ and
$h-Ph=-G(x)df_x h$. Extend $T$ to $E'$ by ignoring the modes
below $-b$. On the closed subspace $\{a\in E':Pa=a\}$ the map
recording those lower modes and $Ta$ has kernel $K$. Its image
is finite dimensional, so a linear section on that image is bounded.
Applying this to $Ph$ bounds its distance to $K$ by a constant
times $\|Ph-h\|+|Th|$, proving the claim.

If $v,w$ have the same image, their base parameters agree.
For $h=v-w$ the mean value estimate applied at those common
parameters to $f$, the extra equations and $\pi$ gives
$\|df_x h\|+|Th|=o(1)\|h\|$ as $v,w$ approach $x$.
Since $Qh=0$, the left side of the claimed inequality is $\|h\|$.
Thus $h=0$ after shrinking. This proves the product assertion.
At the centre the vertical differential has image $K$ by construction.
At any nearby point one may repeat the construction with that
point as centre. The two parametrizations are related by inverse
holomorphic changes in the fibre variables, so their vertical
images agree.
The proof uses only a finite jet of the chosen product chart.
It therefore applies to the common refinements of
\cite[Sections~3 and~7]{LM}. On a smooth refinement the new
finite projection is locally the old one together with finitely
many complex coordinates. Its vertical tangent is the kernel of
their differential on the old vertical tangent.
\end{proof}

\subsection{The sign of the index}
We compute the finite change of the inside boundary condition.
This calculation is made at a single solution and does not
require a frame varying across a collision.

\begin{lemma}\label{lem:inside-index}
Suppose $x$ extends across the cutting contour, as it does at
every cap solution. Let $\Lambda$ denote the formal vertical tangent space of a
finite factor $\pi$ at $x$, and write $\Lambda^{\rm an}$ for
its analytic vertical tangent.  In a meromorphic tangent frame
on the inside, holomorphic and invertible away from the marks,
put $\Lambda_+=\mathbb C[[q]]^{kn}$ and
$\mathcal H_+^{kn}$ for the corresponding positive lattices.
For $l$ sufficiently large,
\[
 q^l\mathcal H_+^{kn}\subset\Lambda^{\rm an}
                    \subset q^{-l}\mathcal H_+^{kn},\qquad
 \Lambda^{\rm an}/q^l\mathcal H_+^{kn}
       \simeq\Lambda/q^l\Lambda_+ .
\]
When a nowhere vanishing algebraic $n$-form $\Omega$ is given,
one can use a frame of volume one.  In such a frame
\[
 \dim_{\mathbb C}\bigl(\Lambda^{\rm an}/q^l\mathcal H_+^{kn}\bigr)
                -knl=-c_\pi(x),
\]
where $c_\pi$ is the coefficient-residue index of
\cite[Section~8]{LM}.  Thus the change of real
Fredholm index from the positive lattice is $-2c_\pi(x)$.
Without a volume normalization the change is still even.
\end{lemma}

\begin{proof}

On each component of $\{|D(z)|\leq r\}$ take the ring of
holomorphic germs on a neighbourhood of that component and
invert $D(z)$. This is a B\'ezout domain.  Indeed
a nonzero germ has finitely many zeros there.  Remove the common
zero divisor of a finite tuple by dividing by a polynomial. A
linear combination of the remaining entries equals one, by
interpolating the inverse of the other entries modulo the zeros,
with multiplicities, of a chosen nonzero entry.  Localization
preserves the assertion.  A finitely generated submodule of a
finite free module over such a domain is free. To see this,
project to the
first coordinate, split off the principal image if nonzero, and
continue with the kernel.  Apply this to the image of $dp_x$.
Here $p$ is the polynomial correction in the proof of
Lemma~\ref{lem:analytic-factors}. The splitting by the idempotent
$dp_x$ gives a left inverse to the frame, with poles only at the
marks.
If $\Omega$ is given, its value on the frame is a unit in the
ring of such functions with $D$ inverted, since $\Omega$ and its
dual trivialization are algebraic.  Divide the first vector by
this unit.  For $n=0$ the statement is immediate.

In these coordinates $\Lambda$ lies between
$q^l\Lambda_+$ and $q^{-l}\Lambda_+$ for all sufficiently large $l$. The upper
bound follows from the pole bounds, and a sufficiently high
tangent displacement changes none of the finitely many recorded
coefficients.  More explicitly, it satisfies the linearized
equations and pole bounds over the dual numbers, and all
finite-factor functions use finitely many coefficients on an
\'etale lift.  Lemma~\ref{lem:analytic-factors} gives the
inclusions for the analytic tangent.  Truncation below $q^l$
in this frame represents every class by a convergent vector,
proving the quotient assertion.

Put $d_0=kn$.  In the dual frame the residue pairing is
$\operatorname{Res}_{q=0}\lambda(uv)\,dq$, with $\lambda$
extracting the coefficient of $z^{k-1}$.  Its matrix on the
$z$-basis before taking residue is unimodular over
$\mathbb C[[q]]$ since it has ones on the anti-diagonal and zeros
on the side of smaller total exponents.  Thus the annihilator
of $q^l\Lambda_+$ is $q^{-l}\Lambda_+^\vee$ in the dual
coordinates.  The kernel of the coefficient-residue map is
exactly $\Lambda^\perp$, since the formal product coordinates
differentiate to all vertical directions.  The perfect pairing
of the finite quotients therefore gives
\[
 c_\pi(x)=
 \dim(\Lambda^\perp/q^l\Lambda_+^\vee)-d_0l
          =d_0l-\dim(\Lambda/q^l\Lambda_+).
\]
The last Fredholm assertion follows by restricting both
operators to their common subspace with inside condition
$q^l\mathcal H_+^{d_0}$ and then adding back finite dimensional
complex summands.  These summands carry their complex
orientations.
\end{proof}

\section{Where a cap can lose energy}\label{sec:cap-compact}

We work in the compact target \(M\). A sphere can bubble at a
mark and lower the contact there. We show that retaining the
principal map gives compactness for closed pole conditions, and
that every other degeneration comes from Floer breaking or the
specified splitting of the domain.

\subsection{Keeping the complex structure on the marked discs}
\label{subsec:tame-snc}

The discs used to read off Laurent series must be holomorphic for
the original complex structure \(J_0\) of \(M\).  On the cylindrical
ends, by contrast, it is convenient to have commuting normal circle
actions.  Here we explain why these requirements can be met using a
single symplectic form.  Regularization alone, as in
\cite[Definition~2.2 and Theorem~2.3]{GP}, would not specify that this
form still tames \(J_0\).

\begin{lemma}\label{lem:tame-snc}
Let \(D=\bigcup_iD_i\) be a simple normal crossings divisor on a
smooth projective variety \((M,J_0)\), with \(A=\sum_i k_i D_i\)
ample and \(k_i\) positive integers.  There is a representative
\(\omega\) of \(c_1(\mathcal O(A))\) taming \(J_0\) and a compatible
system of symplectic normal tubes for \(D\).  On \(X=M\setminus D\)
one can choose a primitive \(\theta\) of \(\omega\) which, on each
punctured normal fibre, is
\[
              \sum_i \left(\frac{r_i^2}{2}
                         -\frac{k_i}{2\pi}\right)d\varphi_i ,
      \qquad \varphi_i\in\mathbb R/2\pi\mathbb Z .
\]
Here the sum runs over the normal directions of that fibre.
The resulting convex structure is deformation equivalent to the
affine one.
\end{lemma}

\begin{proof}
Choose a positive metric on \(\mathcal O(A)\), with curvature form
\(\omega_0\) normalized to represent \(c_1\).  We will change the form
by exact terms on \(M\), keeping it tame throughout.

\smallskip\noindent
\emph{The local model.}
For \(Z=D_I=\bigcap_{i\in I}D_i\) the normal bundle is canonically
\(N=\bigoplus_{i\in I}N_i\), with
\(N_i=(TM|_{D_i}/TD_i)|_Z\).  In a tubular map \(\psi\) with normal
derivative the identity, the desired form is
\begin{equation}\label{eq:tame-snc-model}
             \pi^*(\omega|_Z)+
               \frac12\sum_{i\in I}d(r_i^2\alpha_i).
\end{equation}
Here \(\pi:N\to Z\), \(r_i\) is the norm on an oriented Euclidean
plane bundle and \(\alpha_i\) is the angular connection form, equal
to \(d\varphi_i\) on its circles.  The auxiliary complex structures
defined by the oriented metrics need not be the quotient complex
structures of \(J_0\).  We require \(D_i\) to be given by \(v_i=0\)
in the tube for \(i\in I\).  Compatibility means that over this tube
the normal tube of \(D_{I'}\), \(I'\subset I\), is obtained by
regarding the \(v_i\) with \(i\notin I'\) as base coordinates.
The remaining normal variables are identified by the normal
derivative of \(\psi\), and their metrics and connections are
pulled back from \(Z\).  Formula \eqref{eq:tame-snc-model} has
exactly this property.

\smallskip\noindent
\emph{Extending the data.}
Work in descending order of \(|I|\).  Write \(\tau\) for the form
already obtained.  Near
\(Z^+=\bigcup_{j\notin I}(Z\cap D_j)\) the preceding rule gives
a tube of \(Z\) with its metrics and connections, in which
\(\tau\) already has form \eqref{eq:tame-snc-model} with
\(\tau|_Z\) on the base.  These prescriptions agree as germs because
in the tube of a deeper intersection, putting two groups of
variables successively in the base is the same as putting their
union in the base, by the chain rule for the normal derivative.
As there are finitely many compact strata we may shrink all old
tubes to make the agreements hold on overlaps.  Indeed the overlap
of sufficiently small tubes of two compact strata lies in any
prescribed neighbourhood of their intersection.

The vertical derivative of a tube along \(Z\) is a real splitting
\(S:N\to TM|_Z\) of the quotient map.  In the coordinates
\(TZ\oplus N\) it defines, the matrix of \(J_0\) is
\[
        \begin{pmatrix}J_Z&B_S\\0&J_N\end{pmatrix},
        \qquad B_S=J_0S-SJ_N ,
\]
where \(J_N\) is the quotient complex structure.  If \(\sigma_i\)
are the fibre area forms of the metrics, tameness at the zero
section says precisely that for \((v,y)\ne 0\),
\[
 (\tau|_Z)(v,J_Zv)+(\tau|_Z)(v,B_Sy)
                  +\sum_i\sigma_i(y_i,J_{N_i}y_i)>0 .
\]
For fixed \((v,y)\) this is affine in \((S,(\sigma_i)_i)\).
It holds for the inherited data and for any complex-linear
splitting with positive fibre areas.  A partition of unity therefore
extends the splitting and areas over \(Z\) while preserving the
inequality and leaving them fixed near \(Z^+\).  Extend the metrics
by convex interpolation followed by a scalar adjustment of the area,
and the metric connections by the affine property of connections
preserving a fixed metric.

Here are details on extending the tubular map.  Use a torsion-free
connection on \(M\) for which the \(D_i\) are totally geodesic.
Near \(Z^+\) require, in addition, that straight lines in each
inherited normal fibre of \(Z\) be affinely parametrized geodesics.
Locally take flat connections in the inherited product coordinates
there, using coordinates on \(Z\) adapted to the remaining faces
and linear coordinates in each normal summand.  Elsewhere use
ordinary normal crossings coordinates.  Both conditions are affine
conditions on the connection where imposed, so a partition of
unity gives the required connection on a smaller neighbourhood.
The map \(\psi(z,y)=\exp_z(S_z y)\) has the prescribed derivative
and agrees with the old map near \(Z^+\).  It maps \(y_i=0\)
into \(D_i\), since \(S_z y\in T_zD_i\) there.  The inverse
function theorem gives equality of these faces as germs.
This constructs all the data needed in \eqref{eq:tame-snc-model}.

\smallskip\noindent
\emph{Changing the form.}
Transport the model to the tube and call it \(\mu\).  It tames
\(J_0\) on a smaller tube by the inequality just proved.  Since
\(\mu-\tau\) is closed and restricts to zero on \(TZ\), radial
contraction in the bundle gives
\(\mu-\tau=d\eta\), with \(|\eta|=O(r)\),
\(r^2=\sum_i r_i^2\).  The primitive vanishes on the smaller
inherited tubes where the models agree, since contraction stays
in the agreement region.  For a cutoff \(\chi\) equal to one
near zero and supported in the tube put
\[
   \tau'=\tau+d(\chi\eta)
          =(1-\chi)\tau+\chi\mu+d\chi\wedge\eta .
\]
The convex combination has a uniform positive taming bound on a
small closed tube.  Taking a cutoff in \(\log r\) makes
\(\sup r|\chi'(r)|\) as small as desired, so \(\tau'\) and the
whole segment from \(\tau\) to \(\tau'\) tame \(J_0\).
The change is zero near the deeper intersections.  At the same
depth the supports can be made disjoint, since the base points
outside the agreement regions form disjoint compact sets.
This completes the induction.  Restricting the tubes to sufficiently
small product discs now gives the compatibility above.

\smallskip\noindent
\emph{The primitive.}
For the defining section \(s_A\) put
\(f=-(2\pi)^{-1}\log\|s_A\|\) and
\(\theta_0=-df\circ J_0\), so \(d\theta_0=\omega_0\).
Write the path just constructed as
\(\omega_t=\omega_0+d\gamma_t\) for smooth forms on \(M\),
and set \(\theta_t=\theta_0+\gamma_t\).  If
\(\iota_{Z_t}\omega_t=\theta_t\), then
\[
         df(Z_t)=\omega_t(Z_t,J_0Z_t)-\gamma_t(J_0Z_t)>0
\]
uniformly near \(D\), because the first term dominates a positive
multiple of \(|Z_t|^2\) and \(|Z_t|\to\infty\) there. Indeed,
\(f\) is a sum of negative logarithms of absolute values of
independent coordinates plus a smooth function. Thus we have
a finite type convex deformation from the compactification
primitive, which represents the affine convex structure
\cite[Lemma~5.19]{McLean}.

On a punctured fibre the difference between \(\theta_1\) and the
asserted form is closed by \eqref{eq:tame-snc-model}, with zero
periods by the meridian residues of \(\theta_0\).  It therefore
has a fibre primitive smooth in the base. Construct local primitives
by integrating from local sections and patch them by a partition
of unity on the base.  Subtract the differential of this primitive,
with a cutoff that is one on smaller tubes.  As before work from
deeper to shallower intersections. Where the fibre restriction
is already correct the primitive is constant on each fibre. By
subtracting a function from the base make it zero there after
shrinking.  This gives the desired \(\theta\), as in
\cite[Lemma~5.17]{McLean}.

To see directly that the segment from \(\theta_1\) to \(\theta\)
is convex, let \(T_i=\partial_{\varphi_i}\) be the circle fields.
On a sufficiently small punctured tube,
\(\theta_1(T_i)\le -c<0\) uniformly.  Indeed in a product chart
each holomorphic defining coordinate \(z_i\) has the form
\(L_i(v_i)+O(r_i^2)\) in the \(i\)-th normal variable, with
\(L_i\) an orientation preserving real isomorphism depending
smoothly on the other variables.  Hence
\[
     d\arg z_i(T_i)=
       \frac{\det(L_i)\,r_i^2}{|L_i(v_i)|^2}+O(r_i)
\]
is uniformly positive.  For \(j\ne i\),
\(d\arg z_j(T_i)=O(r_i)\), since the derivative of \(z_j\)
in the \(v_i\) direction is \(O(r_j)\) by vanishing on
\(v_j=0\).  Now
\(\theta_1=-\sum_j(k_j/2\pi)d\arg z_j+\text{a smooth form}\).
The same negative bound holds for \(\theta(T_i)\) by its formula.
For the Liouville field \(Z\) of any intermediate primitive
\(\theta'\) one has \(d(r_i^2/2)(Z)=\theta'(T_i)\).
Consequently the sum of the \(-\log r_i\), each cut off to a
constant by a nonincreasing function of \(r_i\) within these
tubes, is a common exhausting function strictly increasing along
the fields near infinity.  This proves the last assertion.
\end{proof}

\subsection{Data and conventions}
Write \(J_0\) for the complex structure of \(M\).
We use a symplectic form \(\omega\) of class \(A=\sum k_i[D_i]\),
taming \(J_0\), for which the \(D_i\) are regularized, and a primitive
\(\theta\) on \(X\) of residue \(-k_i\) around \(D_i\).
In particular, on a surface \(C\) mapping to \(M\) with boundary
mapping to \(X\),
\begin{equation}\label{eq:area-intersection}
 \int_C u^*\omega=\int_{\partial C}u^*\theta+
                 \sum_i k_i (u_*[C]\cdot D_i).
\end{equation}
One checks this on transverse maps by excising small discs and then
uses homotopy invariance. This relative homology identity
does not require a sign for \(D_i\cdot B\) on a sphere \(B\subset D_i\).

Fix \(0<\epsilon<1/100\). We specify a single cofinal system
for both continuation and products. Choose
\(\lambda_m\in\Z+\tfrac13\) with \(\lambda_1>2\) and
\(\lambda_{m+1}>4\lambda_m+1\). Use consecutive members
\[
  \widehat H^{2m-1}=H_1^{(m)},\qquad \widehat H^{2m}=H_2^{(m)}
\]
of slopes \(\lambda_m,2\lambda_m\) on the \emph{same} rounded
Liouville domain for each pair. The domains in
\cite[(2.43)]{GP} are nested, not necessarily strictly. The
integers in \cite[(2.45)]{GP} are
\(\lfloor\lambda_m\rfloor,2\lfloor\lambda_m\rfloor\) and
increase strictly. Both slopes are away from the limiting
integral periods. The first members alone are cofinal.

For a finite weight bound \(N\) use any sufficiently late pair,
write \(\lambda=\lambda_m>N+2\), and suppress \(m\). Make the
rounding sufficiently close to the divisor for both slopes at
once. The unperturbed functions are \(h\) and \(2h\), with
\(h\geq0\) and \(h=\lambda(R-1)\) on and beyond a common shell
in the Liouville coordinate \(R\). In its interior designate
two thinner bands with levels
\[
  1<K^{(1)}<\mu^{(1)}<K^{(2)}<\mu^{(2)}<\min_D R
\]
arbitrarily close to one by making the bend sufficiently narrow.
The linearity condition \cite[(2.38)]{GP} holds from either
lower level on; these bands serve as the disjoint shells of
\cite[(2.47)--(2.49)]{GP}. Impose the shell conditions throughout
the common shell. Use the explicit end perturbations of
Appendix~\ref{app:direct-pss} for \(H_1\).
For \(b=1,2\), write \(H_b\) for the small time-dependent perturbation
of \(bh\), trivial on the shell. Its flow preserves the divisors,
all orbits are nondegenerate, and the orbits in \(X\) lie inside
the shell. As in \cite[Lemma~2.10 and Section~4.1]{GP},
the calculation below gives
\begin{equation}\label{eq:cap-approx}
 \mathcal{A}_b(x)=-\int x^*\theta+\int H_b(t,x(t))\,dt,
 \qquad |\mathcal{A}_b(x)+w(x)|<\epsilon
\end{equation}
simultaneously for these orbits, by first fixing the slopes and
then taking the rounding close enough to the divisor. We suppress \(b\)
when it is clear from the orbit. The index \(b\) always refers
to the slope multiplier. An orbit of \(H_b\) can have any of the
winding weights allowed by that Hamiltonian. Our convention is
\(\iota_{X_H}\omega=-dH\), \(J\partial_R=R^{-1}X_R\) on the shell
in contact coordinates, hence \(\theta\circ J=dR\).
Indeed \(\theta(X_h)=Rh'(R)\). This fixes the contact sign
throughout our calculations, including the boundary estimate
below. When using the contact-type condition of \cite[(2.67)]{GP}
we use this convention. In particular a minus sign on the
right of \(\theta\circ J=dR\) would be incompatible with
\(\theta(JZ)=\omega(Z,JZ)>0\) on the Liouville field \(Z\).

\emph{The two slopes and the far perturbations.}
We record the support choices needed also for continuation in
Section~\ref{sec:finite-caps}. Put \(s_i=1-\pi r_i^2/k_i\)
in the tubes of Lemma~\ref{lem:tame-snc}. Then \(Zs_i=s_i\).
Use the same cutoff \(q\) in each normalized radial variable in
\cite[(2.32)--(2.36)]{GP}, with support in
\([0,\varepsilon_1^2]\) and level \(\varepsilon_3\) positive
and small. Flowing backwards by \(\log R\) to the rounded
boundary gives
\[
 \sum_iq\bigl(2(1-s_i/R)\bigr)=\varepsilon_3,\qquad
 R_i:=\partial_{s_i}R=\frac{R q'_i}{\sum_j s_jq'_j}\ge0,
 \qquad \sum_i s_i R_i=R .
\]
Here \(q'_i\) is evaluated at the indicated argument. Terms are
zero outside their tubes and the denominator is nonzero by
strict decrease on the active part of the level.
For \(\delta=\varepsilon_1^2/2\), on the exterior \(R\ge1\)
active variables satisfy \(1-\delta\le s_i\le1\) and
\(R\le(1-\delta)^{-1}\). Thus
\(1\le\sum_i R_i\le(1-\delta)^{-2}\).
Take \(2\lambda((1-\delta)^{-2}-1)<1/3\).

In the linear exterior the clockwise turns per unit time are
\(b\lambda R_i/k_i\) by the fibre formula for \(\theta\).
For a time-one fixed point in \(X\) every \(b\lambda R_i\)
would be integral, whereas their sum lies in
\([b\lambda,b\lambda+1/3)\), which contains no integer.
At a fixed point of \(D_J^\circ\) integrality still holds
for \(i\notin J\). All \(R_i\) for \(i\in J\) coincide, since
their \(s_i\) are one. Resonance on even one zero coordinate
would therefore make every \(b\lambda R_i\) integral, again
impossible. In particular the normal fixed-point equation is
invertible; nonzero angular speed alone would not suffice.

For a small perturbation preserving the divisors the normal
displacement still vanishes on \(D_J\), so by the implicit
function theorem every nearby fixed point belongs to \(D_J\).
Compactness rules out new exterior fixed points in \(X\)
and accumulation of fixed points of an open stratum on a deeper
one. One can regularize on each such stratum by Hamiltonians
supported in small time intervals along its orbits, extended
constant in the normal variables near the zero section and cut
off in the tubes. The first derivatives of these Hamiltonians
give every tangential direction: differentiation of the time-one
map integrates the variations transported to time one, and
normalized time cutoffs approximate evaluation at an interior
time. Take a finite spanning collection on the compact exterior
fixed set and apply Sard's theorem on each stratum. The normal
block remains invertible. This permits the divisorial perturbation
of \cite[(4.3)]{GP} to be supported arbitrarily near \(D\),
taking its size small after fixing its support.

For an unperturbed orbit in the bending region the winding numbers
are \(n_i=bh'(R)R_i/k_i\). Then
\[
 \mathcal A_b+w(n)
    =bh(R)-bh'(R)R+bh'(R)\sum_iR_i
    =bh(R)+bh'(R)\sum_i(1-s_i)R_i .
\]
There \(R\) tends uniformly to one as the collar shrinks,
\(s_i\ge R(1-\delta)\) for active coordinates, and
\(0\le h'\le\lambda\). This proves the claimed simultaneous
action approximation by taking the collar and rounding small
for the fixed slopes, then taking small perturbations in their
isolating neighbourhoods. The Hamiltonian \(C^0\)-norms can
also be made arbitrarily small, since the functions vanish
on the inner region and \(R\le(1-\delta)^{-1}\) on the exterior.
Make these norms \(<\epsilon\), reserving room for the small
perturbations and the exterior constant introduced below.
Choose the Morse data of Appendix~\ref{app:direct-pss} once
for each support, before choosing any roundings. For each fixed
slope make the rounding and the bending collar small enough for
the estimates below and those of the appendix through
\(\lfloor\lambda\rfloor\), and for the orbit estimates at
\(2\lambda\). Choose roundings successively so that the common
shell of the next pair lies entirely farther towards \(D\) than
the present common shell, with an intervening annulus. Then
put the divisorial perturbations of both members beyond the
next pair's common shell. Use contact-type end data on the
pair's own common shell and also on the next pair's. These are
disjoint prescriptions. The extra outer one is away from the
unmarked trajectories for this pair, and on caps it is imposed
only on the cylindrical end.

For \(H_2\) take the same interior orbit perturbation as in
the appendix, with \(2h\) in place of \(h\) and its own small
positive coefficient. The orbit calculation through
Lemma~\ref{app-pss:crit} applies: the fractional part is \(2/3\),
the exterior nonresonance bound above includes this case, and
in the bend the total integral weight is at most
\(\lfloor2\lambda\rfloor\). The later exterior adjustment does
not affect these orbits. In particular for either Hamiltonian
the only constant orbits in \(X\) are the critical points \(d\)
of the weight-zero Morse function \(f_0\); near each such point
the Hamiltonian is \(\tau f_0\) for the corresponding small
coefficient \(\tau>0\). No invertibility result for the
second member of a pair will be used.

On a punctured surface let \(K\) be a Hamiltonian one-form and
let \(J\) be a family of \(\omega\)-tame almost complex structures.
The equation is
\begin{equation}\label{eq:cap}
             (du-X_K)^{0,1}_J=0.
\end{equation}
An output is a negative end and an input a positive end. By a
\emph{cap} we mean a finite-energy solution on a sphere with one
negative puncture, with a prescribed limiting orbit there and one
or two interior marks. We fix the coordinates on this sphere.
The orientation of the cylindrical coordinates is \(ds\wedge dt\),
\(t\in\mathbb R/\Z\). Prescribe \(K=H_b\,dt\) near each end
labelled by \(H_b\), and \(K=0,\ J=J_0\) on inner open discs containing
the marked points. Everywhere, the Hamiltonian vector fields are
tangent to each \(D_i\) along it and \(J\) preserves \(TD_i\).
On unmarked pieces and on the fixed Floer ends choose
\(\omega\)-compatible structures of contact type on the shell,
with Nijenhuis tensor tangent along each divisor as in
\cite[Definitions~2.11--2.13]{GP}. On the marked discs we use
\(J_0\), which is integrable and tamed by \(\omega\).
For interpolation away from these regions it suffices to preserve
the divisor tangents. The scalar normal equation used below
explains this point.

Here are the families of surfaces used below, all with fixed
asymptotic coordinates.
\begin{enumerate}
\item A one-mark cap with output Hamiltonian \(H_b\).
\item A cap with two ordered marks \(s,-s\), \(0\le s\le s_0\),
and output Hamiltonian \(H_2\). Both marks lie in the same fixed
integrable disc. At zero this is the one-mark \(H_2\) cap.
\item With \(s=s_0>0\) fixed, shrink to two disjoint integrable
discs and deform the data on their complement. Stretch \emph{both}
necks to the same length. The limit consists of two \(H_1\) caps
and a pair of pants with inputs for \(H_1\) and output for \(H_2\).
\item Stretch one neck on a one-mark \(H_2\) cap to obtain an
\(H_1\) cap and a continuation cylinder from \(H_1\) to \(H_2\).
\end{enumerate}
For item 3 put the output at infinity and take the linear
coordinates \(z-s_0,z+s_0\) on the two small discs. Plumb to the
caps using the reciprocal of the affine coordinate on each cap
at its output. Use positive real plumbing parameters. At the
initial smooth fibre the marked coordinates then differ only by
positive rescalings from \(z-s_0,z+s_0\). Such rescalings act as
the identity on cohomology by the source-coordinate comparisons
and the action of \(\C^\times\) in \cite[Sections~9 and~12]{LM},
since they are joined to the identity by paths of rescalings.
The intervening deformation in item 3 permits independent germs
on two disjoint discs before the necks are stretched.

For completeness one can choose \(K=h\beta+K'\) where \(d\beta\le0\),
\(\beta=b\,dt\) on the ends, and \(\beta=0\) on the prescribed
inner discs. Take decreasing cutoffs on caps and continuation
cylinders and a closed form on the pair of pants, which exists
because \(1+1=2\). These choices glue along the necks and interpolate
by convex combinations on fixed surfaces. The small term \(K'\)
extends the perturbations on the ends and permits small
domain-dependent perturbations in free open patches of the
exterior. It vanishes on the target shell on the unmarked pieces.
Put
\[
 E_{\rm top}(u;U)=\int_U \bigl(u^*\omega-d(u^*K)\bigr),\qquad
 E_{\rm geom}(u;U)=\int_U \omega(v_s,Jv_s)\,ds\,dt,\quad
                       v=du-X_K.
\]
Expansion of \(\omega(v_s,v_t)\) shows that the difference
\(E_{\rm geom}-E_{\rm top}\) is the integral of the curvature
\(\partial_s K_t-\partial_t K_s+\{K_s,K_t\}\) evaluated on \(u\)
(with \(\{F,G\}=\omega(X_F,X_G)\)). The unperturbed curvature
\(h\,d\beta\) is nonpositive.

We make one harmless adjustment to obtain nonpositive curvature
\emph{everywhere beyond the shell on the unmarked operations}.
Choose a smooth radial \(\chi\), zero on and inside the shell and
one before the support of the far perturbations, with transition
in a compact nonresonant annulus. Add \(\varepsilon'\chi\) to
\(H_2\) only. Place that transition after both designated bands
and before the next pair's common shell. After fixing the annulus
take \(0<\varepsilon'<\epsilon/4\) so small that the addition
is \(C^2\)-small, the \(C^0\)-bound is retained and the transition
creates no orbit. Indeed the original time-one map has no fixed point
on this compact annulus, and elsewhere its vector field is
unchanged. No action in \(X\) changes. On the pair of pants and
on continuation add \(\varepsilon'\chi\zeta\) to the original
one-form, where \(\zeta=dt\) at the negative end, zero at the
positive ends, and \(d\zeta\le0\), strictly negative on the
compact transition region of the far perturbations. Such a form
is obtained by prescribing a nonpositive compactly supported
two-form of integral \(-1\) and adjusting a cutoff of \(dt\)
by a compactly supported primitive of the difference. On a
cap for \(H_2\) use a decreasing cutoff of \(dt\). These one-forms
glue and can be interpolated as before. The function \(\chi\)
Poisson commutes with \(h\) and with all far perturbations,
the latter by disjoint derivative supports. Take the far
perturbations after \(\varepsilon'\), small enough that their
curvature errors are dominated by
\(-\varepsilon'\chi\,d\zeta\) there. This is possible since the
errors are zero on the fixed ends and the specified transition
region is compact. On ordinary cylinders the curvature is zero
without any correction.

 On long constant cylinders the
curvature is zero, including the time-dependent perturbation.
The remaining transition regions have bounded area and lie in a
fixed finite list of pieces. Thus, by choosing the perturbations
small after fixing \(h\),
\begin{equation}\label{eq:cap-energy-error}
       \sum_j E_{\rm top}(u;U_j)\ge
       \sum_j E_{\rm geom}(u;U_j)-\epsilon
\end{equation}
on any disjoint collection of subdomains, also after stretching
and breaking. In particular no error is charged per Floer level.

\subsection{Compactness after forgetting the bubbles}
A solution to be counted takes values in \(X\) off the marks.
On the integrable discs its coordinate functions are meromorphic
with the prescribed pole bounds. A meromorphic tuple defining a
map to \(X\) on the punctured disc extends holomorphically to \(M\).
Indeed, in projective coordinates we can clear the poles and divide
by the common vanishing factor. Conversely the pole bound from the embedding by
a multiple \(lA\) is \(l\) times the bound on total weighted contact
at that mark. Indeed, at least one of the projective coordinates
does not vanish there. At collision the permitted orders add. Write
\(p\le N\) for the sum of the actual weighted contacts. In a
sequence we may pass to a subsequence with the contacts fixed,
as the positive weights leave finitely many possibilities.

\begin{proposition}[Compactness at bounded weight]\label{prop:cap-compact}
For a cap in the above families with output \(x\) in \(X\),
one has \(w(x)\le p\). From any sequence, with the auxiliary data
in a compact subset of the allowed parameter sets, one can extract
a subsequence converging away from the marks to a broken solution,
including the prescribed splitting of the domain. All intermediate
orbits are in \(X\). The only possible sphere bubbles are over the
marks. After omitting these bubbles the remaining caps still satisfy
the imposed pole bounds. Convergence on the integrable discs is
convergence of the pole-cleared functions with all derivatives
on compact subdiscs. If \(w(x)=p\), no nonconstant bubble is omitted.
\end{proposition}

\begin{proof}
\emph{The total energy.}
Equations \eqref{eq:area-intersection} and \eqref{eq:cap-approx}
give
\[
 E_{\rm top}(u)=p+\mathcal{A}(x),\qquad
             0\le E_{\rm geom}(u)\le p-w(x)+2\epsilon.
\]
The weights are integers, so \(w(x)\le p\). We extract just the
principal maps and cylindrical levels. We will not need an
identity summing the energies of all the bubbles.

\emph{Local convergence.}
Pass to convergent data on the fixed pieces. In a source
coordinate disc the graph of a solution in the closed target
\(M\) is holomorphic for
\[
  \widetilde J(a,\xi)
       =\bigl(ja,\ J(\xi-X_K(a))+X_K(ja)\bigr).
\]
Here \(j\) is the source complex structure. This structure is
tamed by \(\omega+B\,ds\wedge dt\) for \(B\) large: the mixed
terms are bounded by \(C|a||\xi|\) and the vertical term
controls \(|\xi|^2\). The graph has bounded area on compact
discs since \(|du|^2\le C(1+\omega(v_s,Jv_s))\). These bounds
also hold on translated patches in the constant cylindrical
regions. The equation is fixed near coalescing marks; for this
extraction we may forget the marks.

Take a weak limit on compact sets of the geometric energy
measures. Every point of derivative blowup carries mass at
least one. Indeed choose shrinking discs about that point on
which the maximum of distance to the edge times \(|du|\)
tends to infinity, passing to a subsequence. Centre at a
maximizer and dilate by the derivative norm there. On expanding
discs the new derivative norms are at most two and equal one
at the centre. The Hamiltonian one-form scales to zero and
the structure on \(M\) freezes in the source variable.
The local elliptic lemma \cite[Lemma~5.17]{Wendl} applied to
the graphs gives smooth convergence on compact sets after
extraction: in small charts the derivative bound gives the
required \(W^{1,p'}\) bounds for \(p'>2\), and the structures
converge in every \(C^k\). The resulting nonconstant plane has
finite area bounded by the mass at the point, by first taking
limits on fixed rescaled discs and then exhausting the plane.
It extends at infinity by \cite[Proposition~5.16]{Wendl}, since
\(M\) is compact and the limiting structure is tame. Its area
is a positive integer by integrality of \([\omega]\).

Away from the finitely many atoms of mass at least one, the
same elliptic lemma now gives smooth convergence. At each
exceptional point apply the removal theorem to the limiting
graph: on a smaller closed disc its image stays in a compact
set and the graph area is finite. Thus the principal maps are
smooth, and the defect in the geometric energy measure is
supported on the exceptional points.

\emph{Cylindrical levels.}
Choose disjoint small \(C^2\)-neighbourhoods of the finitely
many periodic orbits in \(M\), including those in \(D\).
For some \(0<\delta<1\), energy less than \(\delta\) on a
constant-data strip of length four forces the loops of the
middle strip of length two into a single such neighbourhood.
Otherwise the preceding argument gives a smooth zero-energy
limit on that middle strip, necessarily a stationary cylinder.
On the ends and the long necks take a maximal disjoint list
of length-four strips of energy at least \(\delta\). Its size
is bounded by the total geometric energy divided by \(\delta\).
After extraction, distances between centres on each cylinder
and to its finite ends are either bounded or tend to infinity.
Group centres at bounded distances and extract a translated
limit for each group escaping the fixed pieces. Retain even
stationary limits for now if there is concentration.

Between groups, apart from bounded end portions, the loops
stay in one neighbourhood by the strip estimate and overlap.
On each finite-energy tail, translates out the tail have
energy tending to zero on compact sets; hence the loops
converge smoothly to the unique orbit in that neighbourhood.
This also gives the specified orbit on each exterior end.
Thus successive limits match. The tail estimate in
Section~\ref{sec:cap-fredholm} gives control in the weighted
norms near these nondegenerate orbits.

\emph{No intermediate orbit in \(D\).}
We give the estimate since a shell argument on an integrable
marked disc would require a compatibility which we have not imposed.
Suppose some intermediate orbit belongs to \(D\). Starting at the
final output follow the tree of cylinders and unmarked pairs of
pants upwards, stopping on each branch at the first divisor orbit
or just before a marked cap. At least one of the resulting positive
ends belongs to \(D\) since all components with marks are terminal in
this tree. This uses the simultaneous stretching in item 3.
All negative ends of the retained components are in \(X\).

Cut each retained surface along a regular level of \(R\) in the
shell. Let \(U\) denote the part on the inside and \(V\) the
remaining part. Orient the cutting circles \(\Gamma\) as boundary
of \(V\). If \(\nu\) is the outward normal of \(V\), then
\[
  \theta(v(j\nu))=dR(du(\nu))\le0,
 \qquad \theta(X_K)-K=\lambda\beta
                  \quad\text{along }\Gamma .
\]
Consequently
\[
 \int_\Gamma (u^*\theta-u^*K)\le
 \lambda\int_\Gamma\beta\le
 -\lambda\sum_{\text{positive ends in }D} b.
\]
The last inequality is Stokes on \(V\). Stokes on \(U\), which
maps to the exact part, now gives
\[
 E_{\rm top}(u;U)\ge \mathcal{A}(x_{\rm out})-
 \sum_{\text{positive ends in }X}\mathcal{A}(y)
       +\lambda\sum_{\text{positive ends in }D}b .
\]
Summing cancels internal actions. There are at most two final
positive ends in \(X\), each with action at most \(\epsilon\).
Take compact exhaustions of all the retained inside pieces
\(U\), truncating their ends and avoiding their concentration
points. At any fixed stage they are represented by disjoint
subdomains of the original surfaces, with smooth convergence.
On the entire complement together \eqref{eq:cap-energy-error}
bounds the topological energy below by \(-\epsilon\). Passing
to the limit and exhausting gives
\[
             \sum E_{\rm top}(u;U)\le p+\mathcal A(x)+\epsilon .
\]
Indeed the principal maps extend at the deleted points and
on the tails the curvature vanishes. We get
\[
      p+\mathcal{A}(x)\ \ge\ \mathcal{A}(x)+\lambda-3\epsilon ,
\]
a contradiction. This is the two-input version of the argument in
\cite[Lemma~4.14]{GP1}.

\emph{No new intersections away from the marks.}
Each principal component has an end in \(X\), so is not contained
in any \(D_i\). Its intersections with \(D_i\) are isolated and
positive. In fact in a smooth normal trivialization the normal
component satisfies a scalar Cauchy--Riemann equation up to a
zeroth-order real-linear term. Indeed the inhomogeneous vector fields
are tangent along \(D_i\), and the difference of the complex
structures in normal coordinates from their values on \(D_i\)
is \(O(|u_{\rm nor}|)\). The leading complex structure is smooth
and the real-linear zeroth-order coefficient locally bounded,
hence locally in \(L^{p'}\) for \(p'>2\). The similarity principle
\cite[Theorem~2.2]{FHS} gives the assertion.

Take a small disc \(B\) about an intersection, a concentration
point or a limiting mark, with boundary disjoint from \(D\)
and the exceptional points. Include the entire cluster when
marks coalesce. Let \(B_\nu\) be the corresponding discs in
the sequence, \(p_B\) the sum of the actual weighted contacts
there, and \(p'_B\) the weighted intersection of the principal
map on \(B\). Smooth convergence on the boundary and
\eqref{eq:area-intersection} give
\begin{align*}
 \lim_\nu E_{\rm top}(u_\nu;B_\nu)-E_{\rm top}(u;B)
   &=p_B-p'_B\\
   &=\lim_\nu E_{\rm geom}(u_\nu;B_\nu)-E_{\rm geom}(u;B)
      \ \ge 0 .
\end{align*}
The second equality uses dominated convergence for the smooth
bounded curvature term. The last difference is precisely the
concentration mass in the disc. Away from the marks \(p_B=0\),
so neither new intersections nor concentration occur. This
applies also to translated cylinders. We may now discard
stationary breaking levels.

\emph{The marks.}
The same formula gives \(p'_B\le p_B\) at each marked cluster.
Any concentration costs at least one, which is impossible
when \(w(x)=p\) by the total energy estimate. No sign has been
assumed for the intersection of an individual divisor with a
sphere contained in it.
Finally a fixed circle separating the marked cluster from the
rest of its integrable disc converges smoothly into \(X\), by the
preceding paragraph. The pole-cleared coordinate functions therefore
converge on that circle. Cauchy's formula gives convergence on
every smaller disc, including at the marks. For clarity, let \(F\) be one such
pole-cleared coordinate, and \(q\) the monic product of the
marked linear factors. Its polynomial remainder modulo \(q(z)-w\)
is
\[
 \frac{1}{2\pi i}\int_{|\zeta|=R}
 F(\zeta)\frac{q(\zeta)-q(z)}
             {(\zeta-z)(q(\zeta)-w)}\,d\zeta .
\]
Indeed this is polynomial in \(z\) of degree less than \(\deg q\),
and Cauchy's formula shows that its difference from \(F(z)\) is
divisible by \(q(z)-w\), including at multiple roots. If the
marks have modulus at most \(r<R\), the integrals converge with all
derivatives on compact subdiscs of \(|w|<(R-r)^{\deg q}\).
The coefficients are exactly the moving monic coordinates of
Section~\ref{sec:convergent-factors}. This proves convergence also
in the fixed boundary norms on smaller regular contours.
\end{proof}

We use broken convergence off the marks and convergence of the
pole-cleared functions near them. This topology remembers the
principal maps and the nonconstant Floer levels. It is Hausdorff
because restrictions off the marks determine the principal maps,
and separated nonconstant levels are unique up to translation.
It is second countable. On the finitely many possible ordered
lists of ends, use compact exhaustions of the cores, smooth norms
of integer order and rational tolerances on these exhaustions
and on the marked subdiscs. Translates of a nonconstant level
can be fixed locally by a transverse slice, and a countable
collection of slice neighbourhoods suffices by separability of
the smooth mapping spaces. In a breaking neighbourhood one
allows arbitrarily long intervening cylinders near the prescribed
orbits, with integer lower bounds on their lengths. These tests
also describe convergence after partial breaking. Thus the
sequential compactness argument proves compactness over each
compact set of auxiliary parameters. It applies to already
broken configurations componentwise, by passing to a fixed list
of levels first.

\section{The cap over its finite factor}\label{sec:cap-fredholm}

An actual map inside the cutting circle is not a finite jet.
Nevertheless, after fixing a finite factor, the remaining inside
variations give an elliptic boundary condition on the exterior.
We explain this first, then make this relative problem regular.
The finite factor itself need not be smooth.

\subsection{The linear boundary condition}
Choose an inner contour \(|q|=r\) as in
Lemma~\ref{lem:analytic-factors}, within an open set where the data
are integrable. We use \(\sigma=3/2\) there. Write \(Y\) for the
finite factor, \(a\in Y\) for its coordinate, \(\eta\) for the
Hilbert parameter and \(B(a,\eta)\) for the inside trace. The marks
are among the finite parameters. We may restrict the parameter
of collision to a closed real interval. All smoothness assertions
over such a \(Y\) mean restrictions of smooth maps on ambient open
sets. The product structure is smooth in the variables other
than \(a\). The space \(Y\) itself may be singular.

Use \(H^2\) maps on the exterior with fixed nondegenerate asymptotic
orbits. Sections on cylindrical ends are in \(H^2\) relative to the
given orbit. Moving the contour causes no loss of derivatives in the
unknown map. Indeed, near a given \(a_*\) solve
\(q_a(\varphi_a(z))=q_{a_*}(z)\) on a regular annulus, starting with
\(\varphi_{a_*}=\id\), and extend to the exterior by a cutoff.
Pull the equation and the coefficients back to the fixed surface.
In these coordinates the boundary identification on the inside
uses just the smoothly varying matrix with entries
\(\varphi_a(z)^\nu\), \(0\le\nu<\deg q\).
For a separated pair we can instead use independent discs.

The zero set consists of the exterior equation and equality of
the two traces. In local bundle coordinates its derivative at
fixed \(a\) is
\begin{equation}\label{eq:calderon}
       (\xi,\tau)\longmapsto
           (D_u\xi,\ {\rm tr}\,\xi-B_\eta\tau)
       \quad\text{with target } H^1\oplus H^{3/2}.
\end{equation}
The second factor is the trace space of \(u^*TX\). One may form the difference of the traces in
an exponential chart along the reference trace. For ambient extensions
of the finite parameters, first project nearby traces to \(X\) by
a smooth tubular projection on the cutting circle. This causes no
change over \(Y\). The Sobolev multiplication and trace theorems
give smooth maps of Hilbert spaces. Locally the derivative of
\(B\) in \(\eta\) is an isomorphism onto the analytic vertical
lattice of Lemma~\ref{lem:analytic-factors}. A matching pair
is an actual solution off the marks. Indeed the two maps have equal
traces, hence glue in \(H^1\), and the equation on the seam is the
ordinary holomorphic equation. Holomorphic coordinates there and
the distributional Cauchy--Riemann equation give smoothness across
the seam. The converse follows by restriction.

\begin{lemma}[Relative index]\label{lem:cap-index}
The operator \eqref{eq:calderon} is Fredholm. In the grading given
by \(\Omega\), with the one-output cohomological convention, its
index at a cap with output \(x\) is
\[
                            |x|-2c_\pi .
\]
Without \(\Omega\) its index has parity \(|x|\).
Its determinant is oriented by the orbit orientation line and
the complex orientation of the finite lattice changes. These
identifications compose under smooth finite-factor refinements.
\end{lemma}

\begin{proof}
Use a meromorphic inside frame as in Lemma~\ref{lem:inside-index}.
At a solution one can take the frame smooth on the cutting circle,
since the actual solution extends over a larger annulus. First
replace the vertical lattice by the full positive lattice in this
frame. Fill the circle with a trivial bundle in the frame and the
standard \(\bar\partial\)-operator. On the common collar this
is the same operator as the linearization of the holomorphic
equation. The resulting operator on the filled surface is precisely
a capping operator for \(x\). In the volume-one frame there is no
determinant winding since the determinant trivialization on the outside
is the one from \(\Omega\) transported from \(J_0\) to \(J\).
Such transport is canonical up to homotopy, since tame structures
on a symplectic bundle are contractible. This gives the index
\(|x|\) by the capping definition of the cohomological grading.
Without a volume normalization changing the clutching adds twice
an integer. This uses the genus-zero surface with one cylindrical
end, even if several circles have been filled.

Here are the functional analytic details of that identification.
Adjoin the inside \(\bar\partial\) equation and allow all \(H^2\)
inside sections. The jump of the two traces has a bounded right
inverse by the trace theorem. With jump zero the pairs are exactly
the global \(H^1\) sections whose image under the filled operator
belongs to \(H^1\) on each side. Indeed, local tangential differentiation
does not differentiate a jump of the image across the interface.
Applying the interior \(H^1\) estimate to the tangential difference
quotients gives one more tangential derivative in \(H^1\), and
the equation, whose normal symbol is invertible, gives the second
normal derivative on each side. Thus the range is the intersection
of the range of the \(H^1\)-to-\(L^2\) filled problem with the
piecewise \(H^1\) target. It is closed with unchanged codimension
by density, and the kernels agree. The inside \(\bar\partial\)
onto \(H^1\) has a bounded right inverse, by extension to a compact
set in the plane and the Cauchy integral. Eliminating that equation
leaves exactly the positive trace space, since the holomorphic
\(H^2\) space maps isomorphically to its \(H^{3/2}\) traces.
This proves the assertion for the positive lattice.

Now restrict the two boundary conditions to their common high
sublattice. Each enlargement changes the index by the real
dimension of the quotient, and tensors the determinant by its
top exterior power. Lemma~\ref{lem:inside-index} gives the stated
index and sign. Additivity of the finite dimensions and the
complex orientation in exact sequences give transitivity,
including when \(c_\pi\) is negative.

The orientations vary continuously even if a single meromorphic
frame has only been chosen at one solution. To see this, glue a
fixed complementary capping operator at the end. On the compact
surface thus obtained the trace condition is complex linear.
Deform the real-antilinear zeroth-order part of the linearized
operator to zero, leaving the holomorphic collar fixed. This is
a compact perturbation through Fredholm operators, ending at a
complex-linear problem. Its complex orientation, together with
determinant gluing at the fixed end, orients the relative problem
continuously. At a single solution this agrees with filling in
the positive lattice, since restricting and restoring the finite
complex quotients commutes with the deformation.
\end{proof}

\emph{Changing the contour.}
Compare a regular outer contour with smaller contours around
all the marks. Insert the intervening region with its holomorphic
equation and inner jumps. In a meromorphic tangent frame, lift
the prescribed inner jumps by a bounded trace right inverse on
this region. Divide the remaining forcing by \(Q^a\), where
\(Q\) is a polynomial vanishing just at the marks and \(a\)
is sufficiently large that multiplication by \(Q^a\) sends
positive inner lattices into the prescribed vertical lattices
by Lemma~\ref{lem:inside-index}. Division is bounded on the
intervening region. Extend the forcing by zero on the interior
holes, using an \(H^1\) extension and cutoff beyond the outer
contour, and apply the planar Cauchy right inverse. The solution
is \(H^1\) on the filled region and piecewise \(H^2\) by the
tangential argument above. It is holomorphic on the holes.
Multiplying back gives admissible inner traces and solves the
residual equation. Thus the auxiliary operator is onto and its
homogeneous kernel is the original holomorphic inside space with
the same germ constraints, by matching across the seams.
Eliminating the auxiliary equations and gluing across the outer
seam therefore identify the Fredholm problems. All changes on
the inserted region are complex linear and respect the geometric
determinants. Nonnested contour choices admit common smaller
contours.

\subsection{A finite space of perturbations}
We use ordinary regular Floer data on the unmarked pieces, with the
asymptotics fixed. Only finite-dimensional thickenings are needed
on the caps. In particular no smoothness or transversality for
the singular locus of a finite factor will be used.

\begin{lemma}[Relative regularity]\label{lem:cap-reg}
At an unbroken solution, adjoining finitely many real,
domain-dependent Hamiltonian perturbations supported on a free
open patch of the exterior makes \eqref{eq:calderon} surjective.
The patch may be chosen as close to a cylindrical end as desired,
without meeting the prescribed data at infinity, the divisors or
the target shell. Surjectivity persists in an open neighbourhood
over the finite factor. The same assertion holds with any fixed
finite list of common refinements, using the span of the respective
perturbations.
\end{lemma}

\begin{proof}
The orbit of the exterior end lies strictly inside the shell in
\(X\). Choose a relatively compact open patch at finite distance
on that end whose image still lies there. At a given solution the
variation of \(K\) on this patch gives every smooth compactly
supported inhomogeneous term along its graph. In the \(dt\)
component prescribe the spatial derivative of a Hamiltonian
along the graph, extend by linear functions in local coordinates,
and multiply by cutoffs. The domain variable is available even
if the map is multiply covered.

Let \((\lambda,\gamma)\) in the dual of the displayed target
annihilate the image and these variations. The distribution
\(\lambda\) on the interior solves \(D_u^*\lambda=0\) and vanishes
on this patch. Interior elliptic regularity and unique continuation
for the adjoint, a Cauchy--Riemann type operator after reflection
of a coordinate \cite[Theorem~2.2]{FHS}, make it zero on the
connected interior of the exterior domain. We must also examine
the boundary because the dual
of \(H^1\) can have functionals on the boundary. Since
\(\lambda\) vanishes on \(H^1_0\), it factors through the \(H^{1/2}\)
trace. Take \(\xi\) with zero trace and arbitrary \(H^{1/2}\)
normal derivative, using the \(H^2\) extension theorem. The normal
symbol of \(D_u\) is invertible, so \({\rm tr}\,D_u\xi\) is
arbitrary. Thus \(\lambda=0\), and arbitrary traces of \(\xi\)
then imply \(\gamma=0\). The original cokernel is finite
dimensional, so a finite list of perturbations suffices. Use
their span for finitely many charts. A bounded right inverse
persists under a small operator-norm change, proving the last
assertions.
\end{proof}

We include the perturbation parameters in the unknowns, keeping
the finite factor fixed. They range over a small open ball \(L\)
about zero. We may add
dummy parameters and arrange that \(\ell=\dim L\) is even. By the
implicit function theorem the local zero set, over \(Y\), is
a product with an open subset of \(\mathbb R^\rho\), where
\[
                     \rho=|x|+\ell-2c_\pi
\]
in the integer grading. In the parity case use the actual integer
index of the augmented operator for \(\rho\). When one additional
real parameter of the surface is free, add one to \(\rho\).
We count each real parameter only once. The collision parameter
is already in \(Y\), and in an ordinary homotopy over a fixed
formal input we put the interval in the base and keep \(\rho\)
as the relative dimension. We have used the implicit function theorem on
ambient extensions and then restricted to \(Y\).

\subsection{The ends of the relative problem}
Write \(F_{xy}\) for the compactified space of unparametrized
nonconstant Floer cylinders with input \(y\) and output \(x\).
Thus the interior of a component of dimension \(m\) satisfies
\(m+1=|x|-|y|\) in the integer grading and the analogous
congruence in the parity grading. We always separate components
of different dimensions. Order the orbits by increasing action,
refining ties arbitrarily. A nonconstant cylinder in \(X\) has
positive energy and \(\mathcal{A}(y)<\mathcal{A}(x)\). Only finitely
many orbits and finitely many breakings occur in our window.
For the unmarked operations use the compactified moduli
of regular solutions in \(X\). Write \(P_{x;yz}\) for the pair
of pants and \(C_{x;y}\) for continuation. Their input and output
breaks are included. These are the usual exact Floer moduli since
the contact shell prevents escape, and \eqref{eq:area-intersection}
excludes bubbling. Indeed all asymptotic ends lie inside the shell.
If an unmarked solution in \(X\) crossed a regular level of the
shell, the region \(V\) beyond it would have
\[
  0\le E_{\rm geom}(u;V)\le E_{\rm top}(u;V)
     =\int_{\partial V}(u^*\theta-u^*K)\le0
\]
by the curvature choice and the shell calculation in
Proposition~\ref{prop:cap-compact}. Hence \(du=X_K\)
there, contrary to regularity of the crossing since \(dR(X_K)=0\)
on the shell. This also identifies the unmarked operations with
the ones computed on the exact completion.

\emph{Regularity with the prescribed supports.}
Keep the end Hamiltonians fixed. For nonstationary cylinders
vary the compatible \(J_t\) near points inside the shell in \(X\),
away from the constant orbits. The injective-point and adjoint
argument of \cite[Theorems~4.3 and~5.1(i)]{FHS} works with
exactly these supports, as checked in the proof of
Lemma~\ref{lem:equal-weight} below. For continuation and pants
with regular ends one may vary the Hamiltonian one-form on
a free source patch as in Lemma~\ref{lem:cap-reg}, with no
boundary trace equation. Indeed the preceding no-escape
argument leaves room for the patch: make the cut in a slightly
wider linear band and reserve a thinner outer band for the
shell conditions. No prescribed end or divisorial data are
changed by these interior variations.

Here is also a finite way to make the choices. Order the
nonstationary cylinders by increasing positive action difference.
For each difference compactness modulo breaking and translation
follows from the preceding confinement and the local and
cylindrical arguments of Proposition~\ref{prop:cap-compact}:
exactness excludes nonconstant spheres inside. Near a broken
solution all components are regular by induction, so the cutoff
inverse in the proof of Proposition~\ref{prop:cap-charts} below,
with kernel coordinates adjoined, gives surjectivity there
and for nearby data. This use of that inverse requires only
regularity of the limiting components. Away from such
neighbourhoods the remaining solution set is compact modulo
translation. Finitely many localized variations therefore make
the augmented problem regular. Sard's theorem on its
finite-dimensional zero sets gives arbitrarily small regular
choices; compactness and the same inverse preserve the earlier
steps. For continuation and pants order by output action minus
the sum of input actions, again a finite list. Removing any
ordinary cylinder break strictly decreases this number for
the remaining operation, so the same induction applies.

Let \(K_x\) denote the compactification of the thickened cap
obtained by retaining the broken components in
Proposition~\ref{prop:cap-compact}, with only the principal maps
at the marks. There are maps
\[
           S \ \xleftarrow{\ e_x\ }\ K_x
              \ \xrightarrow{\ h_x\ }\ L ,
\]
where \(S\) is the corresponding formal stage, \(e_x\) takes
the marked germs and \(h_x\) remembers the perturbation. For
a family of surfaces we include its parameter in \(K_x\). In
the collision family it is also in \(S\). For a homotopy with
fixed formal input it is not. In the latter case we use the
enlarged evaluation \((e_x,t):K_x\to S\times I\), where \(t\)
is the interval parameter, whenever we regard the homotopy as a
family over its base.

\begin{proposition}[Charts at broken maps]\label{prop:cap-charts}
The perturbation spaces can be chosen finite and common to the
finitely many stages under consideration, with the following
properties.
\begin{enumerate}
\item \(h_x\) is proper. Near a point with \(j\) output breaks, \(K_x\)
is homeomorphic over its finite factor \(Y\) to an open subset of
\[
                  Y\times\mathbb R^{\rho-j}\times[0,\infty)^j,
\]
where \(\rho\) is the relative dimension. For an ordinary homotopy include
the interval in \(Y\), with a half-interval at an endpoint.
The output faces are the closed images \(F_{xy}\times K_y\).
Multiple faces are the corresponding iterated products.
\item The boundary coordinate of the homotopy belongs to the base.
At the stretched endpoint the faces, in addition to the output
breaks, are tiled respectively by
\[
 \coprod_{y,z}P_{x;yz}\times K_y\times K_z,\qquad
 \coprod_y C_{x;y}\times K_y .
\]
The two caps in the first formula have independent perturbation
parameters. Unused parameters give extra product factors. Interiors
of the tiles are disjoint. Their common walls are the alternative
choices of the cut in a broken input cylinder.
\item The charts restrict to charts after any of the prescribed
closed base changes on \(Y\). Their relative orientations have
the usual Floer gluing rule. Replacing the finite factor by
one of the prescribed, simultaneously regular smooth refinements
removes the complex orientation of the extra parameters from
the geometric fibre orientation.
\end{enumerate}
\end{proposition}

\begin{proof}
We detail the gluing argument to specify what is needed of the
inside boundary condition. Fix a broken map. On each terminal cap
choose a perturbation space as in Lemma~\ref{lem:cap-reg}. There
is only one such cap unless we are at the split endpoint of the
product. Use independent copies there. Use regular Floer data
on the remaining components. The perturbations on a terminal
cap extend over long necks by translation of their compact
supports, with no change in a neighbourhood of a mark. At fixed
\(a\) each component operator is onto. On the nonconstant
cylinders use a slice for translation, given by a smooth compactly
supported integral test positive on \(\partial_s u\), and
normalize its value to zero in local coordinates. On each sliced
component or cap choose further finite-dimensional coordinates
on the kernel by bounded linear functionals. These functionals
can be taken on the compact core, the trace variables and the
finite perturbation parameters, since truncating the ends approximates
the identity on a finite-dimensional kernel. After adjoining
these coordinate equations the derivatives on the components
are isomorphisms. First solve the nearby component problems
with the common finite base and the kernel coordinates prescribed.
Preglue those solutions, rather than varying the base after
pregluing; this avoids multiplying a base error by a neck length.

We recall the estimates giving the uniform inverse. On an end
at \(y\) the limiting operator has the form
\(\partial_s+A_y\), with \(A_y\) self-adjoint and invertible in
unitary coordinates. Its eigenvalues are bounded away from zero.
On an end where the nonlinear solution is close to \(y\), the
equation for its difference from \(y\) is this equation up to
a first-order operator with small coefficients. For the linear
part the spectral decomposition gives
\[
 \|\xi\|_{H^2(\mathbb R\times S^1)}
                 \le c\|(\partial_s+A_y)\xi\|_{H^1}.
\]
Indeed the Fourier multiplier in \(s\) on an eigenvector of
eigenvalue \(\mu\) has modulus
\((\zeta^2+\mu^2)^{1/2}\). Ellipticity of \(A_y\) identifies its
graph norms with the corresponding circle Sobolev norms. The
same estimate with an exponential weight holds for any sufficiently
small exponent by absorption of the bounded zeroth-order change.
On a finite neck use a weight increasing from either end to its
middle, smoothing the corner with uniformly bounded logarithmic
derivatives of size \(O(\delta)\) for exponent \(\delta\). Apply
the estimate to a cutoff which is one except on end strips of
width one. Absorb the small coefficient errors, using the
\(C^1\) bounds on the coefficients from interior regularity in a
small neighbourhood of the orbit. This bounds the weighted
\(H^2\) norm by a constant times the norms on the end strips.
Truncating the weight before letting the length tend to infinity
gives the half-cylinder estimate as well. This proves the
exponential estimates used below, including for a sequence in a
broken neighbourhood after the nonconstant levels have been
separated.

Preglue at large lengths \(T_i\) by cutting to the limiting orbit
near the middle of each neck in exponential coordinates. The error
in the equation is \(O(\sum_i e^{-c T_i})\) in \(H^1\) for
some \(c>0\). There is no error in the inside matching equation.
Transport the inverse operators on the components using cutoffs
\(\chi_\nu\) with \(\sum\chi_\nu^2=1\), equal to one on the
compact cores of the respective pieces and changing on middle
thirds of the necks with derivatives through order two bounded
by \(O(1/\min T_i)\). Apply the local inverse to the data
multiplied by \(\chi_\nu\), multiply the result again by
\(\chi_\nu\), and sum. All finite coordinates and all boundary
data belong to a single core and are transported unchanged.
The error in either order of composition is bounded in operator
norm by
\[
                  C\bigl((\min T_i)^{-1}
                              +\sum_i e^{-c' T_i}\bigr).
\]
In fact the cutoff commutators are multiplication by their first
derivatives, with the indicated \(C^1\) bound, and the coefficients
of the operators on overlaps differ from their cylindrical
limits by the second term. The operators on the fixed trace
spaces have not been compared across different radii on a neck.
The Neumann series gives an inverse uniform in the lengths.
Here the translation slices fix the positions of the inserted
cylinders. Their positions vary with the length
parameters and hence contribute no further kernel directions.

The local Sobolev multiplication constants on the long surfaces
are uniform by using strips of bounded overlap. The second derivative
bounds for the nonlinear equation on a fixed small ball, including
the trace equations on the unchanged cores, are therefore uniform.
The implicit function theorem, or contraction with the preceding
inverse, gives one nearby solution for prescribed small kernel
coordinates, \(a\in Y\), and lengths. For surjectivity, recover
the nearby slice positions by the scalar implicit function
theorem. In each integral test move the translation onto its
smooth kernel by a change of variables. This gives continuous
dependence and a nonzero translation derivative without
differentiating translation as an \(H^2\)-valued map. Anchor
a retained core in each block. Consecutive slice differences
recover the lengths by a triangular change of variables with
unit absolute determinant. The weighted estimate makes the
remaining tails small in the unweighted \(H^2\) norm after
removing long compact core segments, so a converging broken
sequence lies inside the uniqueness ball. The estimates are
uniform on smaller parameter neighbourhoods. Shrink the correction
radius below the uniqueness radius. When only some lengths
diverge, take limits on the intervening blocks and apply the same
estimate on their remaining ends. Each limit has the prescribed
slice values and kernel coordinates, hence is the prescribed
partial gluing by uniqueness on that block. This proves continuity
in both directions up to the broken strata. No differentiability
in an exponential gluing coordinate at zero is needed.

For a fixed domain the lengths at the output breaks are
independent. On a stretched arm the sum of the lengths is the
prescribed neck length. Thus for the product homotopy the two
lists of lengths satisfy one relation. Choose the lengths
between consecutive slice positions, using the two fixed ends
of each neck for the first and last positions. Their sum on
each side is the prescribed neck length, with fixed additive
constants absorbed in the end coordinates. Exponentiating gives
the local model
\[
         a_i,b_j\ge0,\qquad \prod_{i=1}^{m}a_i
                              =\prod_{j=1}^{n}b_j=p .
\]
This is a topological half-space even at a point with several
breaks on both necks. Write \(a_i=d_i+s\) where
\(s=\min a_i\), and \(b_j=e_j+t\) similarly. The vectors of
nonnegative entries with minimum zero are parametrized by the
differences from their last entry. Given these differences and
\(p\ge0\), the equations for \(s,t\) have unique continuous
nonnegative solutions, by strict increase of the products.
Thus the model is
\(\mathbb R^{m+n-2}\times[0,\infty)\), locally at the full
break, \emph{over} the parameter \(p\). For the one-neck
homotopy the identical argument for just the \(a_i\) identifies
its model with \(\mathbb R^{m-1}\times[0,\infty)\) over
\(p=\prod_i a_i\). At \(p=0\) the chambers of unique minima choose precisely
one cut on each side. Their closures give the stated tiles,
with multiplicity one. Along a wall the two boundary orientations
are opposite, by the half-space description. In a chamber the
ordinary gluing orientation is obtained by increasing the common
length towards the split endpoint. The dependence on either
chosen neck length has positive derivative in the interior.
In the comparison of the two endpoint maps the interval direction
is a base direction at both ends. The signs of the endpoints
therefore enter only through the boundary of the interval.

These arguments also apply to endpoint product data with extra
unused parameters. Here is the simultaneous choice of perturbations. At zero
perturbation first cover the compact spaces of unary caps, including
their output breaks. At a broken point put the perturbations on
the last cap. At each subsequent family use the prescribed data
on its ends and extend those perturbations to collars, using the
pregluing construction just described. In the two-neck family the
two copies of the unary parameter space are independent. On the
remaining compact part of a family the additional perturbations
can be cut off away from its ends.

There are two details about this finite-cover argument. Only a
prescribed finite system is made regular, not all refinements
of a chart: moving \(d\) more complex coordinates to the base
lowers the relative index by \(2d\). First choose a finite
closed shrinking of the chart cover at zero perturbation.
For each nonempty intersection of these compact sets choose a
finite cover by common refinements, including the finitely many
closed pole conditions. Work in increasing order of cardinality
of the intersections, retaining the already required projections
on the corresponding smaller-face covers. It suffices to compare
the original charts locally on overlaps: the scalar comparison
in Lemma~\ref{lem:cap-purity} needs only one common regular
refinement near each point, not a simultaneous refinement of
arbitrarily many witnesses for the same overlap. This is possible by
Lemma~\ref{lem:analytic-factors} and the finite diagram construction
of \cite[Section~7.5]{LM}. On each intersection one may retain
all the indicated finite coordinates at once. Make the operators
surjective on the refinements as well. If a direction is needed
at an endpoint, add it already on the corresponding terminal cap
and extend it to every family using that cap. At the split
endpoint the refinements can be taken separately on the arms,
although the overlaps need not split. Indeed on the separated
fibre take the product \(U=U_1\times U_2\) of the arm charts.
The common fibre product \(W\) with the other required charts
is finitely presented \'etale over \(U\). Work locally near
the chosen lifts. Enlarge the two finite factors to retain
the coefficients of an affine finite presentation of \(W\)
and any open conditions. Then
\[
  W=W_0\times\A^J,\qquad W_0\longrightarrow Y_1\times Y_2
          \quad\text{is \'etale}
\]
by base change along the zero section of the remaining tail.
Enlarge again to retain all projections to earlier factors
\(Y'\), including the closed pole conditions. Each resulting
\(W_0\to Y'\) is smooth: the composite \(W\to Y'\) is formally
smooth as an \'etale chart map followed by a product projection,
and a section of \(W\to W_0\) transfers the infinitesimal
lifting property, as in \cite[Section~3]{LM}. On the chosen
analytic sheet \(W_0\) is locally isomorphic to the product
base. This gives the required product refinement.
Enlarging any of the parameter spaces preserves surjectivity,
since a right inverse can have zero new coordinates. Extra directions
unused at an endpoint are independent product factors.

Second, after these finitely many choices shrink the product of
parameter balls about zero. The open neighbourhoods of regularity
cover every solution for parameters in the smaller balls, with
the required refinements on overlaps. Otherwise a sequence of
parameters tending to zero would have a convergent subsequence of
solutions by Proposition~\ref{prop:cap-compact}, contradicting the
cover at zero. Here the closed shrinkings may be slightly enlarged
inside the original open charts so that their intersections are
still covered by the chosen refinements. The same argument applies
to the output faces, where perturbations and evaluations come
from the last cap. This proves the claimed simultaneous regularity.

For the orientation compare determinants at finite lengths.
With positions and kernel coordinates fixed, the augmented
cutoff operator identifies the determinants in the order of
the components: the small inverse error is joined to zero
by the Neumann homotopy. For an inserted cylinder choose a
core functional \(f\) positive on \(\partial_s u\). In the
slice equation
\[
                f\bigl(u(\,\cdot+\tau)-u_{\rm ref}\bigr)=0
\]
the derivative in \(\tau\) is positive, as seen by translating
the test kernel. Thus increasing the position of the centre
in fixed surface coordinates has sign \(-\partial_s u\).
Increasing separation moves the detached cylinder towards
negative \(s\) at an output and positive \(s\) at an input,
giving \(+\partial_s u\) and \(-\partial_s u\), respectively.
For several positions use the triangular change to successive
differences above. This determines the orientation in the
unique-cut chambers and hence by continuity on their walls;
no derivative at an infinite neck is involved.
A smooth refinement is,
in the local analytic coordinates, the operation of moving
finitely many complex tail parameters to the base. Its vertical
kernel sequence is exact by regularity on the refinement.
The determinant comparison is therefore by precisely the complex
orientation of the omitted parameters.
\end{proof}

\section{Pulling a singular class through a cap}\label{sec:cap-transfer}

We describe the chain construction. There are two difficulties. One
cannot integrate a differential form on a singular finite factor as
though the factor were smooth. Nor can one push the relative
fundamental class of a single compactified cap to a point because that
cap has boundary. The first problem is resolved by relative
orientation over the finite factor. To resolve the second we retain
the chains on \emph{all} broken faces until the last pushforward.

\subsection{Chains and signs}
All coefficients are in \(\Q\). Write \(\omega_Z\) for the
dualizing complex of a locally compact finite-dimensional space
\(Z\) and \(\mathcal{C}(Z)\) for its Borel--Moore chain complex, with
\(i\)-chains in degree \(-i\). We use the following chain model to
make products and proper maps strict. In particular we do not
restrict a locally finite singular chain to an open set by
discarding the simplices which cross its boundary.

Take normalized cubical singular chains, modulo the action of
the symmetries of a cube by their orientation signs. The product
is concatenation of cube coordinates. It is associative, is
symmetric with the Koszul sign, and has the usual boundary rule.
Use the direct limit under simultaneous binary subdivision of all
cube coordinates and sheafify the presheaf of relative chains
\(U\mapsto C_*(Z,Z\setminus U)\) in this model. Write
\(\mathcal C_Z\) for the result, \(\mathcal{C}(Z)=\Gamma(Z,\mathcal C_Z)\).
The ordinary finite chains map to this model. A positive-dimensional
cube projected away in a product is degenerate.

We justify the properties of this model that we will use.
The alternating projection commutes with the boundary. In the
boundary of the average each signed face occurs with the average
on the remaining coordinates. It preserves the subcomplex of degeneracies. It induces the identity on homology, as does
binary subdivision. One can see both assertions by the usual
cube induction. For a natural difference of chain maps already
null-homotopic in dimensions \(<d\), subtract the homotopy on
the faces of the identity \(d\)-cube and fill the resulting cycle
in the contractible cube. For normalized chains, first use the
canonical representatives annihilated by all coordinate deletion
maps by applying the commuting projections \(1-s_i p_i\), with
\(p_i\) deletion and \(s_i\) insertion of the zero coordinate
on the model cube. Equivalently, on singular cubes one first
subtracts the constant-in-coordinate extensions of the zero
faces. The representatives form a subcomplex (the zero faces
vanish), and the quotient by degeneracies is isomorphic to it.
Thus one may carry out the induction on unnormalized cubes and
precompose with these representatives, taking values in normalized
chains. Averaging identifies the signed quotient with the image
of the alternating projection. Subdivision commutes with the
projection and with products. For products in the direct limit
pass to one common subdivision level on both factors.

The sheaves of subdivided chains are soft for compact supports.
Indeed, a section along a compact set is represented on a finite
cover by finite chains. On compact shrinkings of the overlaps
take a common subdivision level so that all representatives agree
as relative chains there. Subdivide further until cubes meeting
the compact set are subordinate to the cover of that set and to
the neighbourhoods of agreement on overlaps. Keep each such cube
with its common coefficient only once, using a fixed representative
modulo the symmetries. This gives an extension supported in any
given neighbourhood. The same argument identifies compactly
supported sections over an open set with the subdivided finite
chain complex there by using the zero chain on a collar of the
compact support. These complexes compute ordinary singular homology
by the preceding cube argument. The spaces to which we apply
this construction are locally products of finite analytic or
semialgebraic sets with open subsets of orthants, and have finite
covering dimension. On these locally compact paracompact spaces
compact softness gives acyclicity for sections with compact
supports, and softness for ordinary sections by a locally finite
compact exhaustion. The chain sheaf is the dualizing complex. Indeed
the augmentation of compactly supported chains defines the map
to \(\omega_Z\) by adjunction, and on a basis of contractible
open sets its compactly supported sections give the isomorphism
\(\Q\to R\operatorname{Hom}(R\Gamma(U,\Q),\Q)\).
The basis test follows by the compact-support Mayer--Vietoris
resolution (or Verdier duality). Thus ordinary sections compute
Borel--Moore homology. In using these complexes, unbounded to
the left, one can truncate below any given degree minus the
covering dimension before computing cohomology in that degree.
Proper pushforwards, exterior products and exterior multiplication
by a fixed compact chain are defined on these sheaves by the
cube formulas. Cubes outside a preimage do not contribute to
the target germ. They realize the usual duality maps, as is also
seen from the local augmentation. This description only concerns
the finite-dimensional spaces in the cap construction. On these spaces
the dualizing complex has bounded amplitude. Together with finite
cohomological dimension this allows us to compute derived sections
before periodization, since in each total degree only finitely many
even translates contribute to cohomology.

\emph{Compact integration and geometric chains.}
Put \(\epsilon(q)=(-1)^{q(q-1)/2}\) for an integer \(q\). Thus
\begin{equation}\label{eq:orientation-epsilon}
 \epsilon(u+v)=\epsilon(u)\epsilon(v)(-1)^{uv},
 \qquad \epsilon(u-2e)=(-1)^e\epsilon(u).
\end{equation}
The geometric fundamental chain and the orientation dual to
ordinary integration must be distinguished. Give ordinary scalar
cochains the differential \(\delta f=f\partial\).
On coordinate balls the map from a geometric \(i\)-chain \(C\)
to the cohomological dual of compact cochains pairs it with a
compact test form \(\eta\) by \(\epsilon(i)\int_C\eta\).
Indeed the dual differential in degree \(-i\) is
\((-1)^{i+1}\) times precomposition with \(\delta\). Stokes
and the positive-point augmentation require
\(t_0=1,\ t_{i-1}=(-1)^{i+1}t_i\), giving \(t_i=\epsilon(i)\).
For this local check extend scalars to the reals and use smooth
cubes. The pairing respects signed symmetries, degeneracy and
subdivision; its adjoint on compact chains is the augmentation,
by testing on the constant function. Smooth and continuous cubes
give the same relative generator of a ball, represented by a
small coordinate cube. This determines the rational scalar.
The cross product requires no further correction:
\((-1)^{ij}\) in \eqref{eq:orientation-epsilon} is exactly the
dual tensor sign. On arbitrary finite factors the adjoint of the
cross product followed by trace is the tensor of the two compact
augmentations, as only products of points contribute; this
characterizes the duality product. The same test with one
augmentation gives the proper trace.

Thus on a smooth complex \(h\)-fold \(Y\) the purity map
\(\Q\to\omega_Y[-2h]\) takes \(1\) to
\(\epsilon(2h)[Y]_{\rm cube}=(-1)^h[Y]_{\rm cube}\)
in this resolution. More generally, if \(W\) has real
codimension \(j\) and \(\det TY=\det TW\otimes\det N_W\),
its ordinary Thom class \(\alpha\) satisfies
\(\int_Y\alpha\smile\beta=(-1)^{j(2h-j)}\int_W\beta\)
for a complementary compact test class. Its cubical
representative with supports is therefore
\begin{equation}\label{eq:thom-cube}
 \epsilon(2h-j)(-1)^{j(2h-j)}[W]_{\rm cube}
               =\epsilon(2h)\epsilon(j)[W]_{\rm cube}.
\end{equation}

\emph{Relative and auxiliary orientations.}
Choose orbit orientations. Write \(a_x=|x|\), using a parity
representative if necessary. The perturbation ball \(L\) is oriented
of even dimension \(\ell\). On a cap chart over \(Y\) let
\(\rho_x\) be the actual relative dimension before imposing any
mandatory breaks, and \(\kappa_x\) its geometric vertical orientation.
Use
\begin{equation}\label{eq:cap-orientation}
  r_x=\rho_x-\ell,\qquad \lambda_x=\epsilon(r_x),\qquad
  \lambda_x\kappa_x\ \text{before the base chain}.
\end{equation}
For an unmarked operation of actual unparametrized dimension \(q\)
and sum of input parities \(A\), multiply its geometric
fundamental chain by
\begin{equation}\label{eq:aux-chi}
                   \chi(q;A)=\epsilon(q)(-1)^{qA}.
\end{equation}
Use the dimension of each component separately. The rigid counts
of Section~\ref{sec:log} are unchanged, since \(\chi(0;A)=1\).
At the end we evaluate the \emph{geometric} fundamental
chain of \(L\) to one. Neither \(\epsilon\) nor the first slot
of \(\chi\) ever uses an arbitrary lift of a parity.

For \(m_{xy}=\dim F_{xy}\) denote by \(c_{xy}\) the coherent
chains oriented by \(\chi(m_{xy};a_y)\) times the geometric
cylinder orientation. Then
\begin{equation}\label{eq:cylinder-sign}
             \partial c_{xy}=(-1)^{a_x+1}
                   \sum_z c_{xz}\times c_{zy}.
\end{equation}
All faces are pushed forward by their proper inclusions. In a
two-level cylinder the two translations in order are replaced
by their sum and their difference, the latter pointing outwards
as the separation grows. The change has negative determinant;
moving the second translation past the first unparametrized
factor contributes \((-1)^{m_{xz}}\).
The ratio of \(\chi(m_{xy};a_y)\) to the two child multipliers
is \((-1)^{a_z+1}\) by \eqref{eq:orientation-epsilon}, since
\(m_{xy}=m_{xz}+1+m_{zy}\). Multiplication by the geometric
boundary sign \((-1)^{m_{xz}+1}\) proves the formula.
On an output break of a cap the first translation itself points
outwards. Here \(r_x=m_{xy}+1+r_y,\ r_y\equiv a_y\pmod2\),
so \(\lambda_x=(-1)^{a_x+1}\chi(m_{xy};a_y)\lambda_y\).
Thus the corrected vertical orientation has boundary on this face
\begin{equation}\label{eq:cap-boundary-sign}
        (-1)^{a_x+1}\operatorname{or}(c_{xy})\,
                              \lambda_y\kappa_y .
\end{equation}

To choose the chains, proceed in order of dimension. The right
side of \eqref{eq:cylinder-sign} is a cycle on the boundary by
the boundary rule and the lower-dimensional identities. It is the
fundamental cycle of that boundary, as can be checked in the open
facets. Start with any relative fundamental chain and correct its
boundary by a chain on the boundary itself. This gives the stated
equality of chains. The same construction
will apply to continuation and to the pair of pants.

\subsection{A complex recording the breaks}
For the moment consider a fixed cap or the entire collision
family. In a homotopy of surfaces with fixed input regard its
closed interval as \emph{part of the base}, as in the coordinate
\(p\) of Proposition~\ref{prop:cap-charts}. Thus the only vertical
faces are output breaks. Put
\begin{equation}\label{eq:cap-twisted}
 T=\bigoplus_x \mathcal{C}(K_x)[-a_x-\ell],\qquad
 (Db)_x=(-1)^{a_x}\partial b_x+\sum_y c_{xy}\times b_y .
\end{equation}
Here and below an integer shift is used when the grading is
integral, and the indicated periodization otherwise. Equation
\eqref{eq:cylinder-sign} gives \(D^2=0\). Proper push along \(h_x\)
gives a map from \(T\) to \(\mathrm{CF}^*\otimes\mathcal{C}(L)[-\ell]\) since
the positive-dimensional cylinder factors disappear, and their
zero-dimensional counterparts give exactly the Floer differential.
The orientation identifies \(H^{\rm BM}_\ell(L)\) with \(\Q\),
all other groups being zero. It remains to construct a map into
\(T\).

For example, with just one possible break \(x\to y\), a chain
on \(K_x\) must have the prescribed boundary on
\(F_{xy}\times K_y\). We encode this condition by the cone of
the face inclusion. With several breaks we must also include
the intersections of faces. The following resolution performs
both steps at once.

For a nonempty decreasing string
\(\sigma=(x_0,\ldots,x_s)\) in the action ordering put
\[
 K_\sigma=F_{x_0x_1}\times\cdots\times F_{x_{s-1}x_s}\times K_{x_s}.
\]
For a singleton this means \(K_{(x)}=K_x\). A string
requiring an empty cylinder space contributes zero. All strings form a finite poset under inclusion of their
sets of vertices. For \(\tau\supseteq\sigma\) with the same first
vertex, \(K_\tau\) is a closed face of \(K_\sigma\). If the first
vertex changes, first forget the prefix and then include the
remaining face. These are maps \(K_\tau\to K_\sigma\) over the
formal stage \(S\).

On \(K_\sigma\) form the following sheaf complex, with \(i_\tau\)
the indicated closed inclusion.
\begin{equation}\label{eq:cap-face}
 \mathcal{Q}_\sigma=
 \bigoplus_{\substack{\tau\supseteq\sigma\\\tau_0=x_0}}
    (i_\tau)_*\mathcal C_{K_\tau}[r-a_{x_0}-\ell],
                   \qquad r=\#\tau-1 .
\end{equation}
On the \(\tau\) summand the vertical differential is
\((-1)^{a_{x_0}+r}\partial\). The other differential drops a vertex
of \(\tau\) not in \(\sigma\), by the face inclusion, with sign
\((-1)^{r-j}\) at position \(j\), counting positions from zero.
Opposite orders of dropping two vertices have opposite signs.
Write \(D_\sigma=\Gamma(K_\sigma,\mathcal{Q}_\sigma)\). These are
derived sections by the preceding chain model.

There are strict maps of complexes \(D_\sigma\to D_{\sigma'}\)
for \(\sigma\subseteq\sigma'\). With the same first vertex, keep
only the entries having the additional mandatory breaks. For
a new prefix, the entry indexed by
\(\tau=(z_0,\ldots,z_j=x_0,\ldots,z_r)\) is
\[
          c_{z_0z_1}\times\cdots\times c_{z_{j-1}z_j}
                  \times b_{(z_j,\ldots,z_r)}.
\]
Use the two rules together for a general inclusion. In the prefix
the boundary of the \(i\)-th cylinder has sign \((-1)^{r-i}\)
by \eqref{eq:cylinder-sign}. It cancels the entry from inserting
one vertex, whose sign is \((-1)^{r+1-i}\). At the suffix the
remaining sign is its own vertical sign. This proves the chain
rule. Associativity of exterior products proves strict composition.
The formulas also give maps from the inverse image of the source
sheaf complex to the target sheaf complex.

\begin{lemma}\label{lem:cap-limit}
The natural map \(T\to\operatorname{holim}_\sigma D_\sigma\)
is a quasi-isomorphism.
\end{lemma}

\begin{proof}
First the ordinary limit is \(T\). Indeed, all entries of a
compatible system are forced by its singleton entries
\(b_x\in\mathcal{C}(K_x)[-a_x-\ell]\), since a longer string has the
displayed prefix product ending in \(b_{z_r}\). The differential
on a singleton drops the only optional vertex of a two-term
string with positive sign. This gives precisely
\eqref{eq:cap-twisted}.

For the comparison with the homotopy limit add the vertices one
at a time in increasing order. When adding \(x\), all the new
strings are \(x\sigma\), where \(\sigma\) is an old string or the
empty one. On the nonempty old strings the diagram
\(D_{x\sigma}\) has surjective matching maps. Indeed mapping to the
limit over strict enlargements of \(\sigma\) simply forgets the
single entry with no optional break. This follows by assigning
each retained entry independently and checking agreements by
projection. The same is true for \(D_x\) mapping to the limit
over nonempty tails. Thus on the new boundary diagram ordinary
limits compute homotopy limits, by downward induction from
maximal strings using surjective pullbacks of complexes. On the
whole poset the homotopy limit is the homotopy pullback
\[
 \operatorname{holim}_{\sigma\ {\rm old}}D_\sigma
   \longrightarrow
 \operatorname{holim}_{\sigma\ {\rm old}}D_{x\sigma}
   \longleftarrow D_x .
\]
Indeed the nerve is the union of the old nerve times the
one-simplex and the cone of new strings, glued on the copy of the
old nerve at the new end. Any mixed chain of inclusions lies in
the first part. The right arrow can be computed by the surjective
map just described, so ordinary pullback suffices. Induction
proves the lemma.
\end{proof}

\subsection{The map and its naturality}
Write \(\mathcal{A}_S=\omega_S^{\rm n}\) for the normalized loop
complex on \(S\). Its local description over \(\pi:S\to Y\) is
\(\pi^{-1}\omega_Y[-2c_\pi]\) in the integer grading and the
periodization of \(\pi^{-1}\omega_Y\) otherwise. For a closed
parameter interval use here the \emph{absolute} dualizing complex
of the finite factor over the interval. This convention includes
the base and allows proper push from either endpoint. On a product over the open
interval, orientation of the interval identifies this complex
with the pullback of the fibre complex shifted by one. In the
notation of \cite[Sections~5 and 10]{LM} the slash in
\(\omega^{\rm n}_{S_L/L}\) indicates the relative normalization
index. The absolute dualizing complex already includes this shift. All finite-factor changes
used below are the smooth comparisons of
\cite[Section~3]{LM}, restricted if necessary to the inverse images
of the parameter interval.

\begin{lemma}[Relative orientation]\label{lem:cap-purity}
Write \(e_\sigma:K_\sigma\to S\) for the evaluation on the last cap.
There are compatible identifications
\[
               e_\sigma^{-1}\mathcal{A}_S\simeq\mathcal{Q}_\sigma .
\]
Under these identifications the arrows of the break diagram
are pullbacks. They commute with the closed pushforwards for
the prescribed inclusions of stages and endpoints.
\end{lemma}

\begin{proof}
First work over \(Y\) without periodizing. Let \(\rho\) be the
actual real fibre dimension at the first orbit, that is, before
the \(s\) mandatory breaks. On the \(\sigma\) face the dimension
is \(\rho-s\). Locally this face is a product of \(Y\) with an
oriented manifold with corners. Its vertical faces are the
additional breaks. The complex of all its closed faces, including
the face itself and with the alternating face differential, is
the cone of the boundary-chain map to the chains of the whole
space. Indeed the positive-depth part resolves chains of the
union of the boundary hypersurfaces by closed Mayer--Vietoris, since
at a point of the union the augmented complex of the covering
indices is the augmented simplex of the available faces. This
argument is the dual of the ordinary finite closed-cover
resolution, so uses proper push on dualizing complexes and does
not require a simplex to be contained in just one member of a
closed cover. The cone is the direct image from the relative
interior of its dualizing complex. On the local product with
an orthant this is \(p^{-1}\omega_Y[\rho-s]\) by the relative
orientation, where \(p\) denotes projection to \(Y\). Explicitly
the open positive orthant in every small orthant ball is
contractible. The extra shift in \eqref{eq:cap-face} is
\(s-a_{x_0}-\ell\). Thus the result is
\[
                 p^{-1}\omega_Y[\rho-a_{x_0}-\ell].
\]
The exponent is \(-2c_\pi\) by Lemma~\ref{lem:cap-index}
in the volume grading, and is even in the parity grading.
For the split endpoint the walls between the tiles are not
vertical faces. The product coordinate of the preceding section
gives the half-space with these walls \emph{inside} its boundary.

We record why these identifications use the indicated arrows,
including at corners. At a point with additional breaks only
the deepest containing face can have a nonzero dualizing stalk, since
the absolute dualizing complex of a product with a positive
dimensional half-orthant is zero along its boundary, by the
relative homology of a ball at a boundary point. The projection
to a mandatory face retains precisely this same deepest entry.
To compute the sign, start with \(\lambda_{x_0}\kappa_{x_0}\)
before the base chain. On an entry \(\tau=(x_0,\dots,x_r)\)
the resulting relative class uses
\[
 c_{x_0x_1}\times\cdots\times c_{x_{r-1}x_r}
                                  \times\lambda_{x_r}\kappa_{x_r}
\]
before that chain. Indeed for a break in the \(i\)-th cylinder,
or \(i=r+1\) for the cap, the dimensions of earlier factors
sum to \(a_{x_0}-a_{x_{i-1}}-(i-1)\) modulo two. Adding
\(a_{x_0}+r\) from the vertical differential and
\(a_{x_{i-1}}+1\) from \eqref{eq:cylinder-sign} or
\eqref{eq:cap-boundary-sign} gives \(r-i\) modulo two.
The deletion exponent \(r+1-i\) cancels it. For a boundary on
the base the total exponent is even. This proves the formula
by successive insertions on the local orthant and also covers
a cylinder subdivided in a prefix. A new initial vertex inserts
exactly its cylinder factor. Thus the mandatory projection and
the prefix arrow make the same comparison at the deepest entry;
one does not recompute \(\lambda\) using face dimension.

We next check coherence of the local identifications. For an oriented
product over \(Y\) the derived sheaf of endomorphisms of
\(p^{-1}\omega_Y\) is \(\Q\) in degree zero. On product boxes
this follows by projection to \(Y\) with contractible fibre
and biduality of the constructible complex \(\Q_Y\), and hence
holds as a sheaf assertion. On any such open the global
derived endomorphisms are therefore the ordinary cochains
of the open; they need not be concentrated in degree zero.
They have no negative cohomology, and degree zero consists
of locally constant scalars. Consequently two orientation
identifications agree if their scalar on every product box agrees,
and the space of homotopies between agreeing identifications is
contractible. Apply this first to ordinary integer shifts of the
displayed product complexes. In the parity case take on each
regular box of \(K_\sigma\) the ordinary lift
\[
           p^{-1}\omega_Y[k_Y],\qquad
           k_Y=\rho-a_{\sigma_0}-\ell ,
\]
where \(\rho\) is the actual fibre dimension before the
mandatory breaks. For a further smooth refinement \(Z\to Y\)
of relative complex dimension \(d\) put \(k_Z=k_Y-2d\),
even if this refinement was not itself made regular. On
a regular refinement this is exactly the dimension change
in Proposition~\ref{prop:cap-charts}. Thus the rule agrees
across a common regular witness. Any two witnesses can be
compared on a further common refinement, not necessarily
regular, by additivity of smooth relative dimensions. This
uses only the ordinary smooth purity comparisons of
\cite[Section~3]{LM} on the finite bases.
For a prefix of \(j\) cylinders of dimensions
\(m_1,\ldots,m_j\), shift the old complex before pullback by
\[
        \sum_{i=1}^{j}(m_i+1)-a_{\rm new}+a_{\rm old},
\]
where the two \(a\)'s are the degrees at the new and old first
vertices. This is the degree correction read from
\eqref{eq:cap-face}. It is even and adds under concatenation.
Subdividing a cylinder leaves the sum unchanged since the
new cylinder dimensions add to the old one minus one.
Thus the comparisons are between ordinary shifted complexes on
each box and on their intersections. For a common refinement
of relative complex dimension \(d\), smooth purity on the base
inserts \((-1)^d\) times the geometric relative \(2d\)-chain
by \eqref{eq:thom-cube} with \(j=0\). This is local on a
product with a ball, hence holds by exterior product even over
singular \(Y\). The vertical kernel sequence of
Proposition~\ref{prop:cap-charts} removes that plane with its
positive complex orientation. The plane commutes with the other
factors, and the change in \(\lambda_x\) is
\(\epsilon(r_x-2d)/\epsilon(r_x)=(-1)^d\), cancelling the
purity sign. The comparisons compose by the exact sequences of
vertical kernels. Prescribed closed base changes leave \(r_x\)
unchanged, as does adjoining an unused even parameter factor.
One may therefore glue the ordinary orientation comparisons
with these shifts, and only then apply the even-shift
identifications in the periodization. This recovers the
periodic finite-factor comparisons, without an integer lift
on the entire stage \(S\). The order matters because a
periodic endomorphism complex can have negative cohomology.

For a prescribed closed change \(i:Y'\hookrightarrow Y\)
restrict the product boxes to \(Y'\). On each box the
coefficient map is
\[
          p^{-1}i_*\omega_{Y'}\longrightarrow p^{-1}\omega_Y .
\]
Inverse image commutes with the closed push on the left, as can
be checked on stalks. The displayed arrow is proper trace
times the same oriented fibre. The face-chain model gives
exactly this arrow by proper push on every term. Uniqueness also follows by adjunction.
Since \(i^!\omega_Y=\omega_{Y'}\), the local mapping complex is the
endomorphism complex just computed on the closed subspace.
The comparisons therefore glue and compose with the break
arrows. This proves the claimed compatibility.
\end{proof}

Pull back sections along \(e_\sigma\), use
Lemma~\ref{lem:cap-purity}, take the homotopy limit, and use
Lemma~\ref{lem:cap-limit}. With the proper push after
\eqref{eq:cap-twisted} this gives
\begin{equation}\label{eq:cap-map}
 R\Gamma(S,\mathcal{A}_S)
 \longrightarrow \operatorname{holim}_{\sigma}D_\sigma
 \xleftarrow{\ \sim\ } T
 \longrightarrow \mathrm{CF}^*\otimes\mathcal{C}(L)[-\ell]
 \simeq \mathrm{CF}^* .
\end{equation}
We invert the backward quasi-isomorphism for the whole finite
diagram of stages. This produces the required map in the derived
category, with its transition maps.
Enlarging \(L\) by an unused even-dimensional
factor leaves the resulting map unchanged. Indeed the cap spaces
and all face spaces acquire that factor, with its fundamental
class, and the final orientation map evaluates this class to one.

\begin{proposition}[Closed stages and collision]\label{prop:cap-ray}
The maps \eqref{eq:cap-map} commute with the inclusions of the
prescribed pole stages. For the one-point caps they give a
morphism of localization triangles from successive stages to
successive weight complexes. On the collision interval the
map at the merged mark, preceded by normalized specialization,
equals on cohomology the map at the separated marks. For an
ordinary homotopy over a fixed input the two endpoint maps agree
on cohomology.
\end{proposition}

\begin{proof}
Proper push on every face commutes with projection onto retained
entries and with crossing by the cylinder chains. The first
assertion follows from Lemma~\ref{lem:cap-purity}. At weight
\(p\) there is no solution with output weight above \(p\), by
Proposition~\ref{prop:cap-compact}. A nonconstant cylinder can
only preserve or lower the weight, by the action estimate
\eqref{eq:cap-approx}. Thus the maps land in the respective
weight subcomplexes. The closed comparison gives a map of
cofibres. To identify it at weight \(p\), retain just the
components of the target of weight \(p\). Indeed, each summand in the face
diagram that begins at weight \(p\) must end at some weight
at least \(p\) by this estimate and at most \(p\) by compactness
for the last cap. Every orbit in the string has weight \(p\).
Its evaluation therefore misses the preceding pole stage. The
inverse image of the source localization triangle on those spaces
is the triangle with
first term zero and the other terms the same open coefficient
complex. In particular the map on the quotient uses exactly the
open weight-\(p\) locus. There is no chain-level restriction
of a nonproper family of cycles in this argument.

For the collision let \(\mathcal Z_I\) denote the family over
\(I=[0,s_0]\) and \(i_0,i_1\) its two closed endpoint inclusions.
Over \(0<s<s_0\) the marked formal coordinates identify the
open family with the separated product times the open interval.
For a class \(\alpha\) of the separated product take the exterior
product of the oriented open interval, directed towards zero,
with \(\alpha\), in that order. In the localization sequence for
\(\mathcal Z_0\sqcup \mathcal Z_{s_0}\subset \mathcal Z_I\) its boundary is
\[
                    (\operatorname{Sp}^{\rm n}\alpha,-\alpha).
\]
At the first end this is precisely the definition of normalized
specialization in \cite[Section~10]{LM}, by excision to a
shorter ray. At the second it is the ordinary interval boundary
in a product. These statements can be checked on the finite
factors. On the open interval their absolute dualizing complexes
include precisely the orientation shift just used.
Exactness gives
\[
    (i_0)_*\operatorname{Sp}^{\rm n}\alpha=(i_1)_*\alpha
                    \quad\text{in }H^*R\Gamma(\mathcal Z_I,\mathcal{A}_{\mathcal Z_I}).
\]
Apply \eqref{eq:cap-map} over this entire interval and use closed
naturality. This gives the asserted equality, with no assumption
of local triviality of the collision at zero. For an ordinary
homotopy the base is the fixed formal input times an interval,
so the same boundary argument has the identity in place of
specialization.
\end{proof}

\section{The split endpoint}\label{sec:cap-split}

At an infinitely long neck a broken input cylinder may be cut
in several places. The corresponding pieces of the split space
overlap. We resolve their intersections to identify the map from
the entire endpoint with the product of the two unary transfers
followed by the Floer operation.

\subsection{Orientations of the unmarked operations}
Use the ordered determinant convention of Section~\ref{sec:log}.
For a component of \(P_{x;yz}\) of actual dimension \(d\), write
\(p_{x;yz}\) for its coherent fundamental chain oriented by
\(\chi(d;a_y+a_z)\) times its geometric determinant.
In the volume grading \(d=a_x-a_y-a_z\), and in parity
this equality holds modulo two. For continuation omit the
second input. Write \(m_{ty}=\dim F_{ty}\) on each component.
On a tile with the two independent cap parameters
one has \(r_x=d+r_y+r_z\), using \eqref{eq:cap-orientation}
on the split cap and on the two unary caps. In particular
\begin{equation}\label{eq:split-lambda}
       \lambda_x=(-1)^{a_y a_z}
                 \chi(d;a_y+a_z)\lambda_y\lambda_z .
\end{equation}
This follows from \eqref{eq:orientation-epsilon}; it is the
comparison of the corrected relative orientations, not a sign
on the rigid pair of pants itself. The boundary rule is
\begin{align}
 (-1)^{a_x}\partial p_{x;yz}
   ={}&-\sum_t c_{xt}\times p_{t;yz}
   +\sum_t(-1)^{a_z m_{ty}}p_{x;tz}\times c_{ty}
       \notag\\
   &+\sum_t(-1)^{a_y}p_{x;yt}\times c_{tz}.
 \label{eq:pants-boundary}
\end{align}
Indeed the geometric coefficients of the output, first input and
second input faces, with an incoming cylinder appended, are
\[
  1,\qquad (-1)^{d_1+1},\qquad
                   (-1)^{d_2+1+a_y(m_{tz}+1)},
 \quad d_1=\dim P_{x;tz},\quad d_2=\dim P_{x;yt}.
\]
The output translation points outwards. At a positive end,
increasing the separation translates the detached cylinder by
\(-\partial_s u\). Moving this direction past the \(d_i\)
pants directions gives \((-1)^{d_i+1}\) including that minus
sign. For the second input first commute the parametrized
cylinder of dimension \(m_{tz}+1\) past \(o_y\).
This gives exactly the three coefficients above. Equivalently,
on a common wall they give opposite boundary orientations on
the adjacent tiles: taking the boundary of the first cap passes
the pants, while taking that of the second passes the pants and
the first cap, after which the unparametrized cylinder is moved
back before the first cap. By
\eqref{eq:orientation-epsilon} the ratios of the parent
\(\chi\) to the products of the child multipliers are respectively
\[
 (-1)^{a_x+1},\qquad
 (-1)^{a_x+1+d_1+a_z m_{ty}},\qquad
 (-1)^{a_x+1+d_2+a_y m_{tz}} .
\]
Here \(d\) is the sum of the dimensions of the two factors of that face plus one.
Multiplying by the geometric coefficients gives
\eqref{eq:pants-boundary}. The same boundary induction as for
\eqref{eq:cylinder-sign} gives coherent chains. The rigid
one-output operations use the ordered orientations since
\(\chi(0;A)=1\).

Let \(T_1,T_2\) be the two cap complexes and \(T_\infty\) the
complex of the split fibre with its output breaks. Suppress unused
perturbation factors, with their orientations. For chains \(b,d\)
of the two cap complexes define
\begin{equation}\label{eq:pants-cross}
       \Phi(b,d)_x=\sum_{y,z}(-1)^{a_z\dim b_y}
                    p_{x;yz}\times b_y\times d_z
\end{equation}
by closed push from the indicated tiles. The chain dimensions
in signs are the unshifted homological dimensions. Equations
\eqref{eq:cap-twisted} and \eqref{eq:pants-boundary} imply the
chain-map identity. For example, on a break at the first input
the dimension of \(b_y\) increases by \(m_{ty}\) upon crossing
with \(c_{ty}\), exactly the middle sign in
\eqref{eq:pants-boundary}. For a break at the other input one
moves \(c_{tz}\) past \(b_y\) and uses the tensor differential.
The continuation formula is \(\sum_y p_{x;y}\times b_y\).

\begin{proposition}[Gluing at the split fibre]\label{prop:cap-pants}
Under \eqref{eq:cap-map} the map of the split fibre on exterior
products is induced by \(\Phi\). After proper push to the perturbation
spaces it is the ordinary Floer product of the two unary maps.
For the one-neck homotopy it is continuation of the unary map.
\end{proposition}

\begin{proof}
\emph{Resolving the different cuts.}
Denote the split space at \(x\) by \(E_x\). On the two arms let
\(\gamma=(y_0,\ldots,y_k)\) and
\(\delta=(z_0,\ldots,z_l)\) be nonempty ordered sets of cuts,
listed from the pair of pants towards the cap. By strict action
decrease they have a unique order. Prescribing all these cuts
gives the closed intersection
\[
 E_{x;\gamma,\delta}=
             P_{x;y_0z_0}\times K_\gamma\times K_\delta .
\]
Indeed the successive segments are the compactified cylinders
between consecutive prescribed orbits and the two final caps.
Inconsistent prescriptions give the empty set. These are closed
embeddings because a broken configuration determines each factor once
its cuts are specified, and the maps are proper by compactness
over the perturbation balls. Every intersection is covered in
this way, since the choices of cuts on the two arms are independent.

Resolve a term of \eqref{eq:cap-face} for \(E\) by the double
closed-cover complex in these two sets of cuts. More explicitly
write \(F_\tau\) for the product of the cylinder factors of an
output string \(\tau\) with last vertex \(t\), and \(r=\#\tau-1\).
Over a mandatory output string \(\sigma\), use the terms
\begin{equation}\label{eq:cut-complex}
 \mathcal{C}\bigl(F_\tau\times P_{t;y_0z_0}
                       \times K_\gamma\times K_\delta\bigr)
                  [r+k+l-a_{\sigma_0}-\ell]
\end{equation}
with \(\tau\supseteq\sigma,\ \tau_0=\sigma_0\).
The vertical sign is \((-1)^{a_{\sigma_0}+r+k+l}\).
For deletion of the vertex in position \(j\) use the signs with
exponents
\[
                 r+k+l-j,\qquad k+l-j,\qquad l-j
\]
on the output, first input and second input respectively.
Do not delete a mandatory vertex or the only vertex of an input.
The augmentation keeps \(k=l=0\) and pushes to the corresponding
output term. It is a quasi-isomorphism because the underlying constant-sheaf
closed-cover resolution is exact on stalks, where it is the
tensor product of the two augmented simplices on the available
cuts. Verdier duality gives the asserted proper-push resolution
for dualizing complexes. Each arm thus contributes one simplex of cuts.

We can impose nonempty mandatory input sets
\(\alpha\subseteq\gamma,\ \beta\subseteq\delta\), omitting the
deletions of their vertices. Write \(W_{\sigma;\alpha,\beta}\)
for these complexes. Making a cut mandatory is projection onto
the retained terms. As in Lemma~\ref{lem:cap-limit} the matching
maps are surjective since they forget the entries with no additional
cut. The homotopy limit over nonempty mandatory sets on both
arms therefore equals the whole double closed-cover complex.
In detail, in the ordinary limit each pair \((\gamma,\delta)\)
occurs once, its copies being identified by projection. The
differential is the displayed one, since a deletion to any
nonempty pair is allowed in the component indexed by that pair.
These statements are compatible with the output diagram.

\emph{Comparing orientations before augmentation.}
On the locus with the prescribed cuts the corresponding sheaf
\(W_{\sigma;\alpha,\beta}\) is the relative orientation
resolution, with the indicated shifts. To see this, additional
cuts before the first mandatory input give the incoming faces
of the pair of pants, those between mandatory inputs are the
faces of the intervening cylinders and those after the last are
the output faces of the cap. The extra output breaks give the
remaining faces. Thus this is the all-face resolution of
Lemma~\ref{lem:cap-purity} on the prescribed closed intersection.
Equivalently, on restricting the entire double resolution to the
intersection its projection to the mandatory terms is an
isomorphism on stalk cohomology. Only the term with every
available cut and break can survive there, by the vanishing of the
absolute dualizing stalk on a boundary. This also shows that
the orientation of a tile extends over its walls with the
sign prescribed by the augmentation.

To compare the diagrams, project the prescribed intersection to
the two unary face spaces by forgetting the output prefix, the
pair of pants and the cuts before the first mandatory cut on each
arm. We describe the sheaf map from the inverse image of the
exterior product along this projection. Take the entries of
\(D_\alpha\) and \(D_\beta\) of the two unary problems. For
\(\gamma\supseteq\alpha,\delta\supseteq\beta\), extend each
entry to its earlier cuts by the cylinder prefix rule of
\eqref{eq:cap-face}. Call the resulting entries \(b_\gamma\)
and \(d_\delta\), and put \(i=\dim b_\gamma\), including the
prefix factors. In \eqref{eq:cut-complex} take
\begin{equation}\label{eq:cut-terms}
   (-1)^{(a_{z_0}+l)i+(a_{y_0}+k)l}\,
       c_{\tau_0\tau_1}\times\cdots\times c_{\tau_{r-1}t}
                 \times p_{t;y_0z_0}\times b_\gamma\times d_\delta .
\end{equation}
These are maps of diagrams. To check the differential, the
cylinder prefixes have the cancellations of
Lemma~\ref{lem:cap-limit}. Crossing the pair of pants contributes
its dimension \(a_t-a_{y_0}-a_{z_0}\) modulo two. For a vertical
boundary of \(b_\gamma\) the exponent in
\eqref{eq:cut-terms} changes by \(a_{z_0}+l\), and for a boundary
of \(d_\delta\) it does not change. Deletion of a noninitial
vertex in \(\gamma\) changes the exponent by \(l\). In \(\delta\)
it changes it by \(i+a_{y_0}+k\), which includes the tensor
differential sign. If a new initial vertex \(y'\) is inserted,
the exponent changes by \(a_{z_0}m_{y'y_0}\). If \(z'\) is
inserted, the change is \(i m_{z'z_0}+a_{y_0}+k\). The term
\(i m_{z'z_0}\) moves the new cylinder past \(b_\gamma\).
These are precisely the two incoming boundary cancellations
of \eqref{eq:pants-boundary} with the indicated deletion signs.
Adding mandatory cuts is projection or cylinder prefix insertion,
so the formulas commute strictly with these arrows.

Over the open interior of a tile the map just written is
exterior multiplication by its relative orientation. Indeed,
for an input chain on the first finite factor of dimension \(j\)
we have \(\dim b_y\equiv a_y+j\) modulo two, and bringing the
second cap orientation past that input contributes
\((-1)^{a_z j}\). This leaves \((-1)^{a_y a_z}\), precisely
the sign in \eqref{eq:split-lambda}. With extra prescribed cuts
each boundary repeats \eqref{eq:cap-boundary-sign} or
\eqref{eq:pants-boundary}; projection retains the same deepest
entry.

To specify the ordinary shifts also here, let \(t\) be the
last vertex of the mandatory output string \(\sigma\), let
\(m_i\) be its cylinder dimensions and put
\(d=\dim P_{t;\alpha_0\beta_0}\) on the component in question.
Relative to the two lifted unary factors the extra shift in
\eqref{eq:cut-complex} is
\[
        \sum_{\rm output}(m_i+1)+d
                       -a_{\sigma_0}+a_{\alpha_0}+a_{\beta_0}.
\]
Indeed each output cylinder contributes its dimension and
one cut, the pants contribute \(d\), and the input cut
numbers and perturbation dimensions cancel. The shift is
even. Prefixing an input subtracts its prefix shift from
this expression: the pants dimension drops by the sum of
the new cylinder dimensions plus the number of new breaks.
Prefixing the output adds its prefix shift. Inserting a
noninitial cut on an arm leaves the expression unchanged.
Subdividing an output cylinder or cutting off another output
cylinder from the pants also preserves the total, by the same
codimension-one face formula. Thus the corrections telescope
on every path.
The ordinary shifted orientation uniqueness in
Lemma~\ref{lem:cap-purity} consequently identifies this
diagram map with pullback of the exterior product from
the two formal inputs. Here exterior product means external
tensor followed by inverse image along the projections to the
two cap factors, so the assertion is local on the finite factors
and does not require a singular cycle to be transverse to a
singular base.

Finally pass to the homotopy limits. They are the ordinary limits
described above. Tensoring commutes with these finite derived
limits over a field. The augmentation of the double resolution
leaves exactly \eqref{eq:pants-cross} on singleton entries.
This proves the first assertion. Under proper projection to the
product of the two parameter balls the formula factors through the
two separate pushes. Indeed, the terms with positive-dimensional
\(p_{x;yz}\) vanish by cubical degeneracy. In the remaining terms
\((-1)^{a_z\dim b_y}\) is the tensor sign for moving the second
orbit line past the first parameter chain, since both parameter
shifts are even. The resulting map is therefore the Floer product
tensored with the exterior product of the parameter chains.
On homology the latter takes \([L_1]\otimes[L_2]\) to
\([L_1\times L_2]\). This proves the second assertion.
The one-arm argument is the same proof with
the second set of cuts and all its signs suppressed.
\end{proof}

\section{Comparison on a bounded interval}\label{sec:finite-caps}

Fix \(N\geq0\). Use a sufficiently late consecutive pair
\(H_1,H_2\) of Section~\ref{sec:cap-compact}. Write \(B_p\)
for the normalized loop complex at weight at most \(p\), using
the chosen grading. By Proposition~\ref{prop:cap-ray}, restriction
of one set of cap data to the closed stages gives maps
\[
  T_{b,p}:H^*(B_p)\longrightarrow H^*(F_p\mathrm{CF}(H_b)),
  \qquad 0\leq p\leq N,\quad b=1,2.
\]
We need an isomorphism on the layers only for \(b=1\).

\begin{lemma}[The equal-weight map]\label{lem:equal-weight}
On the layer of weight \(p\) the one-mark transfer for \(H_1\)
is low-energy logarithmic PSS, with the same cochain conventions
on the two sides. In particular its composite with passage to the
limit in slope is a fixed isomorphism, independent of \(N\).
\end{lemma}

\begin{proof}
\emph{The moduli problem on the layer.}
Fix an orbit \(x\) and a contact vector \(v\) with \(w(x)=w(v)=p\).
Proposition~\ref{prop:cap-compact} excludes nonconstant bubbles.
At a breaking the weight cannot increase from the cap to the final
output. Hence every intermediate orbit has weight \(p\), and the
intersection number with each \(D_i\) on a small circle at the
mark fixes the contact vector of the remaining cap. Inverting the
sphere coordinate in \cite[(3.39)--(3.41)]{GP} puts the output at
infinity and the mark at zero, with the same positive real tangent ray.

On the reduced exact-contact stratum take smooth finite factors
retaining the centre and the leading normal vectors. These are
ordinary arc jets in boundary coordinates, up to smooth refinement
\cite[Section~3.2 and Propositions~3.21--3.22]{LM}. Include these
refinements when choosing the perturbations. Evaluation of the
leading vectors on the chosen ray, followed by division by their
positive lengths, is the enhanced evaluation
\[
                  \operatorname{ev}:K_x(v)\longrightarrow S_{I(v)}
\]
of \cite[(3.48)]{GP}. Here \(K_x(v)\) is the corresponding part
of the thickened cap space. The marked value lies in
\(D_{I(v)}^\circ\): orders outside \(I(v)\) are zero. The
clockwise orientation in \cite[(3.3)]{GP} does not conjugate
rays; we use the identity of the underlying spaces of positive
rays. For \(v=0\) the evaluation just records the value in \(X\).
On each open face it is a submersion. Indeed,
the projection to the finite factor is a submersion there and the
leading nonzero vectors are free jet coordinates over the centre.

If the finite factor has complex dimension \(m\), its normalization
satisfies \(2c_\pi=2m+\mu_\Omega(v)\) in the volume grading.
Restoring its parameters gives the dimension
\[
       (|x|+\ell-2c_\pi)+2m=|x|+\ell-\mu_\Omega(v).
\]
In either grading write \(d+\ell\) for the actual dimension on
the component in question. Thus imposing an ordinary coefficient of
degree \(j\) and fixing the auxiliary parameter leaves dimension
\(d-j\). Each break lowers the dimension by one. The determinant
comparison agrees with imposing vanishing normal jets directly.
In the linearized problem, cutting at the contour and restoring
the free jets gives the space of inside holomorphic sections
satisfying precisely those vanishing conditions. The jump and
inside equation can be eliminated as in Lemma~\ref{lem:cap-index}.
The changes of finite jet coordinates in this calculation are
complex oriented.

\emph{Computing the proper pushforward.}
We explain why the orientation construction on this smooth stratum
gives the usual incidence count. Represent the input by a Morse
cocycle of ordinary degree \(j\) on \(S_{I(v)}\). Use the
Morse--Smale data with inward negative gradient at the compact
corners as in \cite[(3.19)--(3.27)]{GP}, specified also in
Appendix~\ref{app:direct-pss}. We need no invariance of the
stable cells under partial radial actions, since we compute the
product separately. The Poincar\'e dual of the cocycle is supported
on the union \(Z_j\) of stable strata of index at least \(j\).
Indeed the compactification by broken gradient trajectories puts
the frontier of an index-\(j\) stratum in \(Z_{j+1}\). In the
filtration by these closed supports, the relative groups for each
successive difference are the Thom groups of its stable cells,
concentrated in their codimension. Take Morse--Smale data standard
in small critical-point charts. The normal of a stable stratum
at \(c\) is oriented by the unstable line \(U_c=\det T_cW^u(c)\),
extended along the stratum. A generator represents the ordinary
Thom class evaluating to one on the oriented normal disc.
For a trajectory from \(c'\) to \(c\) with index difference one,
let \(v_-\) be the negative gradient along it. The comparison
\(U_{c'}=\mathbb R v_-\otimes U_c\) gives the sign of its
incidence. Indeed test the differential of a lift on the local
unstable disc at \(c'\). It evaluates the lift on the boundary
sphere with outward direction \(v_-\) first, leaving exactly
the transverse normal test for \(W^s(c)\). Thus the connecting
maps are the ordinary Morse differential \(\delta_M\).
Since \(H^{<k}_{Z_k}=0\) by downward induction, \(H^j_{Z_j}\)
injects into the degree-\(j\) group of the difference with image
the kernel of this differential. Thus the given cocycle lifts to
\(H^j_{Z_j}(S_{I(v)};\Q)\) with exactly its Morse coefficients.
We use the open corner; the negative gradient points inward
at the outer boundary and the critical points and connecting
trajectories lie in the interior, as in \cite[(3.19)--(3.27)]{GP}.

Use this class with supports throughout \eqref{eq:cap-map}.
In detail, pull back to the last cap with support in
\(\operatorname{ev}^{-1}Z_j\), and apply derived sections with
that support to the face resolution. All arrows preserve it
because the last evaluation is unchanged on a break. On a
dualizing term, sections supported on a closed set are computed
by its dualizing complex, by proper trace. Equivalently one can
take the fibre of restriction to the complementary open set
throughout Lemma~\ref{lem:cap-limit}. Finite homotopy limits
commute with this fibre construction.

Choose a common regular value \(\lambda\in L\) for the projections
of all open faces and their incidence strata, by Sard's theorem.
We may compute the coefficient of \([L]\) on any smaller open ball
\(U\) about \(\lambda\). Restriction takes \([L]\) to \([U]\)
and commutes with the proper push. In particular we need no
smoothness of the closures of the Morse cells.

Here is an ordinary grading of this particular calculation, even
in the parity case. On the smooth exact-\(v\) locus separate
the components by the actual \(d=\dim K_x(v)-\ell\). In the
face resolution use \(d\) at the first vertex in place of
\(a_x\), thus shifting a singleton by \([-d-\ell]\).
This is an integer presentation of the same periodic complex
since \(d\equiv a_x\) modulo two. For a finite factor of complex
dimension \(m\) the resulting pulled-back coefficient is
\(\omega_Y[-2m]\simeq\Q_Y\), consistently under refinements.
Indeed \(\rho_x=d+\ell-2m\); and \(d_x=d_y+\dim F_{xy}+1\)
gives genuinely degree-zero prefix maps and a degree-one total
differential. In the volume grading this simply suppresses the
common even layer shift. A singleton entry on a component of
dimension \(d+\ell\) therefore has chain dimension
\(d+\ell-j\). On the fibre over
\(\lambda\) an incidence of index \(k\ge j\) on a face with \(r\)
breaks has dimension \(d-k-r\). Thus the support is empty for
\(d<j\). For \(d=j\) it misses every proper face and every
higher-index cell. These exclusions persist over a small ball
\(U\), by closedness of the corresponding supports and properness.
There are only finitely many local components to consider over a
compact neighbourhood of \(\lambda\), by the product charts.

Here is the effect on the complex \(T\) with supports. Projection
to the entries with \(d<j\) is a quotient map of complexes, since
a break strictly decreases \(d\). Over \(U\) this quotient is
acyclic by the preceding exclusions, filtering the quotient by
the action of the first orbit. We may therefore take those entries to be zero. The
\(d=j\) entries are now cycles in their own right. On the target
of the push choose a chain functional on \(\mathcal C(U)[-\ell]\)
which evaluates \([U]\) to one and is zero outside degree zero.
Such a functional exists by splitting complexes over \(\Q\).
It kills every \(d>j\) entry by dimension.

For \(d=j\) the remaining support over \(\lambda\) is compact and
discrete, hence finite. Near each of these points the incidence
stratum projects diffeomorphically to a neighbourhood of
\(\lambda\). After shrinking \(U\), properness excludes any other
points above it. Excision and the local Thom coefficients show
that the push is the sum of the oriented degrees of these sheets
times \([U]\).

To compute the sign, let \(W\) be the inverse image of the stable
cell in a smooth finite factor \(Y\) of complex dimension \(m\).
Use the convention \(\det TY=\det TW\otimes\det N_W\).
At a rigid incidence \(r_x=j-2m\). Thus \eqref{eq:thom-cube}
and \eqref{eq:cap-orientation} give the multiplier
\[
        \lambda_x\epsilon(2m)\epsilon(j)
       =\epsilon(j-2m)\epsilon(2m)\epsilon(j)=1 .
\]
With \(V\) the vertical tangent, the resulting orientation is
\(\det V\otimes\det TW\), the kernel orientation with the
Morse normal last. Removing the even parameter factor gives
exactly the ordered incidence count \(P\) of
\cite[(3.49), (3.55)]{GP} on the regular fibre.

For clarity the signed boundary of a one-dimensional constrained
space is \(d_F P-P\delta_M\). At the output the Floer translation
points outwards. At a Morse break the positive \(v_-\) points
\emph{from} the limiting stratum into the original stable cell.
Thus the outward direction is its negative, giving the opposite
of the preceding Morse sign with the normal last. In standard
saddle coordinates \((u,w)\) with \(u\) unstable, the exit
coordinates at \(|u|=\eta\) are
\((u/|u|,|u|w/\eta)\). At a connecting trajectory transversality
solves the stable-cell condition on this exit face for the
angular variable. Hence \(|u|\ge0\) is the local coordinate
on the incident branch. This remains true under pullback by
a map transverse to the limiting stratum, since the unstable
variables then give normal coordinates.

\emph{Comparison of data.}
Interpolate from this regular fibre to regular logarithmic PSS data
with the same Hamiltonian end, keeping the Hamiltonian zero on a
smaller marked neighbourhood. At the PSS endpoint take
\(K=\gamma(s)H\,dt\) as in \cite[(3.41)--(3.43)]{GP}, where
\(H\) is the end Hamiltonian and \(\gamma\) decreases from
one to zero, strictly on \((0,1)\). Use the
structures of \cite[Definitions~2.11, 3.9--3.10]{GP}, including
the condition on the Nijenhuis tensor, with the contact sign
specified in Section~\ref{sec:cap-compact}. Along the path we need only tame structures
preserving each divisor and independent of the source near the mark.
Relative to a compatible reference structure preserving the divisor
tangents, tame structures are represented by complex-antilinear graph
maps of norm less than one. Preserving each indicated subspace is
a linear constraint on the graph map, so interpolation is possible.
Use the same curvature bound as in Section~\ref{sec:cap-compact}.

Here is why tangency can be imposed throughout this larger class.
In a smooth complex normal frame the scalar similarity principle
identifies order at least \(v_i\) with vanishing of the first
\(v_i\) derivatives along the ray, counting the value as the
zeroth derivative. The first nonzero homogeneous normal term is a
complex multiple of \(z^{v_i}\) for exact order \(v_i\), as follows
also by taking the leading term of the normal equation.
Use Sobolev regularity above all the specified jet orders.
Hamiltonian variations on an exterior patch make the jet and
Morse conditions transverse. Indeed an adjoint distribution
annihilating these variations vanishes off the mark by unique
continuation. It is then a finite sum of derivatives of a point
mass. Its highest transverse derivative gains one transverse
derivative under the adjoint, with invertible coefficient, whereas
the jet multipliers involve only derivatives along the ray. Thus
the distribution vanishes. Independence of the normal jet
coordinates and the submersion to the leading rays then kill the
remaining multipliers. This argument works relative to the regular
endpoints.

The energy and shell arguments of Proposition~\ref{prop:cap-compact}
still apply. Equal weight excludes bubbles, so there is smooth
convergence at the mark and no need for a Laurent expansion during
this interpolation. The one-dimensional parametrized incidence
spaces have only the two endpoints and the usual Floer and Morse
breaks. Putting the homotopy parameter first, the endpoints
have signs \(+,-\), the Floer translation crosses that parameter
once, and the Morse face still has the negative sign. Thus the
boundary formula is \(P_1-P_0=d_F K+K\delta_M\).

\emph{Regularity with the prescribed Hamiltonian.}
Here are details ensuring regular choices at this endpoint,
where the preceding Hamiltonian variations are not used.
Let \(J_*\) be the compatible split structure constructed in
Appendix~\ref{app:direct-pss}. Use \(J_*\) near the mark, and
keep the structures equal to \(J_*\) along \(D\) to first order
and at all the critical points of \(f_0\) in value, for every
source point, including on the Floer ends. The prescriptions
at these points are disjoint from the target shells. The
condition on the Nijenhuis tensor is satisfied: at \(D_i\)
tangent pairs give tangent values, and on the complex normal
line the tensor vanishes on normal pairs. For a mixed pair,
use a horizontal lift and a constant vertical field in the
\(i\)-th tube. The normal part of their bracket is the action
of a unitary connection matrix on the vertical field. This
commutes with multiplication by \(\mathrm i\), so the four
normal terms in the Nijenhuis tensor cancel. The same computation
applies on the deeper strata.

For the trajectory equations use compatible time-dependent
structures. The local argument of
\cite[Theorems~4.3 and~5.1(i)]{FHS} applies with
\(\phi=\mathrm{id}\): the ambient manifold \(M\) is compact
and all time-one fixed points are nondegenerate. On a
nonstationary trajectory in \(X\) there is an open patch near
an end with image off the prescribed shells and the finite
set of constant orbits. Indeed the end orbit misses the
shells and a solution constant on an open set would be
stationary by unique continuation if its value were one of
these points. The patch contains a regular point injective at its
time, by the first of those theorems. Localized variations
therefore suffice in the proof of the second, even with our
restrictions. Stationary cylinders are regular by invertibility
of the asymptotic operator.

For a nonconstant cap one can vary \(J\) on the transition
interval depending on the full source point, without any shell
restriction there. There is a patch
there with \(\partial_s u\ne0\) and image off the prescribed
points. Otherwise \(\partial_s u=0\) throughout the transition,
so \(u=x(t)\) with \(\dot x(t)=\gamma(s)X_{H_t}(x(t))\).
Varying \(s\) gives a constant equilibrium and then unique
continuation gives a constant cap. On the patch,
\(\partial_tu-\gamma X_{H_t}\ne0\). Infinitesimal compatible
variations of \(J\) applied to any nonzero vector span the
tangent space: in a unitary basis with that vector in the
first direction, a symmetric complex-antilinear matrix can
have arbitrary first column. Thus the adjoint vanishes there
and the point-mass argument above gives universal regularity
with all incidence constraints; compare
\cite[Lemma~4.17]{GP1}. No injectivity of the cap is needed.

A constant cap has vector zero and is at \(d\in\operatorname{Crit}(f_0)\),
with incidence necessarily in \(W^s(d)\). In the fixed tangent
space, writing \(A\) for the Hessian endomorphism of \(f_0\) in
the \(J_*\)-metric, its kernel equation is
\[
  \partial_s\xi+J_*(d)\partial_t\xi=-\tau\gamma(s)A\xi .
\]
The mean-zero part is square integrable on the cylinder by
decay at the orbit and smoothness at the mark. On such fields
\(\|\partial_s\xi+J_*(d)\partial_t\xi\|_2\ge2\pi\|\xi\|_2\)
by integration by parts and the circle inequality. Choose
\(\tau\|A\|<2\pi\). Only the mean remains; decay at the
negative end puts its marked value in the negative space
of \(A\), whereas \(T_dW^s(d)\) is positive for the Hessian.
Thus the kernel vanishes. The constrained index is zero:
the small Morse orbit has cap index the Morse index of \(d\),
which is exactly the codimension imposed at the mark.
This proves regularity also for the constant solutions.

In these genericity arguments the localized variations can
be chosen in a separable Banach family of smooth sections.
Take countably many test sections dense on the free patches,
scale the \(j\)-th to have \(C^j\)-norm at most \(2^{-j}\),
and use summable coefficients in a graph chart. The sums are
smooth and retain the prescribed jets. Annihilators still
vanish by density. The universal zero set is regular and its
projection is Fredholm by the fixed-parameter Fredholm
property. Sard--Smale gives simultaneous regular choices for
the countably many components, first on the ends and then
for the incidence problems. The same local argument applies
relative to fixed regular ends of a homotopy.

\emph{The signed continuation triangle.}
Let \(H^a,H^b\) be the first members of consecutive pairs,
of slopes \(\lambda_b>4\lambda_a+1\), and write \(P_a,P_b\)
for their logarithmic PSS maps. Set \(H_1=H^a\) and let
\(H_2\) be its doubled-slope partner. Our system uses
\(c_{12}\) and \(c_{2b}\) as its consecutive continuations.
We give the argument first for direct continuation \(c_{ab}\)
and then for these two arrows. Take \(0\le p\le
\lfloor\lambda_a\rfloor\), the covered weights for \(H^a\).
We verify the triangle of \cite[Lemma~3.16]{GP} in our
orientation convention.
Use the shell and norm choices of Section~\ref{sec:cap-compact}
and the choices for \(H_1\) in Appendix~\ref{app:direct-pss}. On the outer
shell of \(b\), both Hamiltonians are linear in their respective
radial coordinates. The functions \(R_a,R_b\) commute there,
as they depend on the commuting squared radii of the same
product tubes. Write \(\beta(s)\) for an increasing cutoff
from zero to one on \([1,2]\). For the continuation datum
\(H_s=(1-\beta(s))H^b+\beta(s)H^a\), on that shell we have
\begin{equation}\label{eq:moving-shell}
 dR_b(X_{H_s})=0,\qquad
 \theta(X_{H_s})-H_s=\kappa(s)
   =(1-\beta(s))\lambda_b+\beta(s)\lambda_a .
\end{equation}
This is the calculation of \cite[(2.80)--(2.82)]{GP}, not
an identification of the two radii. Use compatible structures
of contact type on the outer shell and perturb the continuation
equation only on its inner side.

For an unmarked continuation trajectory in \(X\) both ends
are inside. If it crosses a regular level of the outer shell,
let \(V\) be the portion outside. It is compact and contained
in the exact part. The boundary estimate of
Proposition~\ref{prop:cap-compact} and Stokes give
\[
 0\le E_{\rm geom}(u;V)
 \le\int_V\bigl(\partial_sH_s(u)+\kappa'(s)\bigr)\,ds\,dt
 \le0 .
\]
Indeed the last integrand is
\(\beta'(s)(H^a-H^b+\lambda_a-\lambda_b)(u)\le0\)
by the small norms and the slope gap, including on the support
of the far perturbations. Zero energy contradicts regular
crossing. The same count is obtained on the common completion:
extend the two linear Hamiltonians by homogeneity of their
radial terms, with \(R_a/R_b\) constant on the Liouville rays.
This ratio is Reeb-invariant by commutation, and bounded by
two on the shell by the rounding estimate. The last integrand
there becomes \(\beta'(\lambda_a R_a-\lambda_b R_b)\le0\).
These homogeneous ends introduce no new orbits, since radial
scaling carries any one of them back to the nonresonant shell.
This gives the usual continuation from the smaller completion;
the product collars are identified by flow of the same
Liouville field. It is the continuation in
\cite[Section~2.3, (2.98)--(2.100)]{GP}.

For the marked continuation family use the coordinates of
\cite[(3.39)--(3.41)]{GP} and a decreasing cutoff \(\gamma\)
from one to zero on \([0,1]\). Put
\[
       K_T=\gamma(s-T)\bigl((1-\beta(s))H^b+
                          \beta(s)H^a\bigr)\,dt,\qquad T\ge0 .
\]
At \(T=0\) this is the \(b\)-cap; for large \(T\) it gives
the continuation cylinder, a long \(a\)-neck and the translated
\(a\)-cap. Translation rescales the marker by a positive real
number. Use the prescribed regular data at the ends, gluing
the regular pieces for large \(T\) and making regular variations
on the remaining compact parameter interval, as above.
The integral of the positive part of curvature on any disjoint
collection of subdomains is at most \(3\epsilon\) before these
variations: the derivative of \(\gamma\) costs at most
\(\epsilon\), that of \(\beta\) at most \(2\epsilon\).
Allow \(4\epsilon\) after the small variations, with no error
per constant cylinder. At equal weight the topological energy
is \(p+\mathcal A_b(x)\), so the geometric energy is below
\(5\epsilon\), excluding all nonconstant bubbles.

If an intermediate orbit lies in \(D\), follow the chain from
\(x\) to its first positive end in \(D\). The piece with that
end is an ordinary Floer cylinder or the continuation cylinder.
On the latter use \eqref{eq:moving-shell}; on an ordinary
cylinder use its own shell and constant. In the notation of
Proposition~\ref{prop:cap-compact} the shell integral on the
boundary of the outside is bounded above by
\(\int_{\partial V\,\mathrm{on\ shell}}\kappa(s)\,dt
\le-\kappa(+\infty)\), by Stokes and \(\kappa'\le0\).
Thus the inside has topological energy at least the action
of its negative end plus \(\kappa(+\infty)\). Adding earlier
pieces cancels intermediate actions; all omitted pieces
cost at most \(4\epsilon\). This would give
\[
 p+\mathcal A_b(x)\ge
 \mathcal A_b(x)+\kappa(+\infty)-4\epsilon ,
\]
which is impossible since \(p\le\lfloor\lambda_a\rfloor\)
and \(\kappa(+\infty)>p+1/4\).
For \(c_{2b}\) use the second member \(H_2\) of the earlier
pair, with \(2\lambda_a-\varepsilon'\) in place of
\(\lambda_a\) on the next pair's common shell. The small
far constant cancels in the homogeneous energy calculation;
\(2\lambda_a R_a<\lambda_b R_b\) by the same ratio bound.
For the continuation
\(c_{12}\) on the original common domain use its common shell
and the datum
\[
           \big((1-\beta)H_2+\beta H_1\big)\,dt
\]
with a small regularizing variation on the inner side.
Thus in Section~\ref{sec:cap-compact} take
\(\zeta=(1-\beta)\,dt\) on this cylinder, with \(\beta\)
strictly increasing during the far transition. Its far
perturbation error is a multiple of \(\beta'\), dominated
by \(\varepsilon'\chi\beta'\). Use this very cylinder,
including its compact variation, at the split end of the
one-neck homotopy and of the marked continuation family.
The exterior adjustment of \(H_2\) does not change ordinary
continuation: ramping from zero to \(\varepsilon'\chi\)
towards the negative end has \(\partial_s H_s\le0\),
uses the same shell cut and gives the identity inside.

The usual positivity argument now excludes new intersections,
and a small circle at the mark fixes all contact orders. No
intermediate weight can differ from \(p\) by integrality and
the action bounds. The enhanced evaluation therefore stays
in the open corner up to breaking. The only other boundary
terms are the usual Floer and Morse breaks. The split endpoint
has sign \(+\): its continuation has index zero and increasing
neck length is outward. With the parameter first the preceding
boundary calculation gives
\[
               c_{ab}P_a-P_b=d_F K+K\delta_M
\]
for the corresponding homotopy count \(K\). Applying the
argument to \(c_{12}\) and \(c_{2b}\) gives
\[
           c_{2b}c_{12}P_1=c_{2b}P_2=P_b
\]
on the covered layers in cohomology. The first members form a
cofinal subsystem with actual transitions \(c_{2b}c_{12}\).
The signed symbol in the limit is therefore independent of
the bound. No invertibility assertion for \(P_2\), nor any
chain-level equality of direct and composite continuation,
is needed.

For the chosen \(H_1\), apply
Theorem~\ref{app-pss:main} to the same signed incidence map.
That calculation uses the boundary and homotopy arguments above
but not the asserted invertibility. It applies at finite slope,
also in the two-periodic case. The signed continuation triangle
therefore gives the asserted isomorphism in the limit.
\end{proof}

\begin{remark}[Two sign checks]
For \(X=\mathbb A^1\), \(M=\PP^1\), \(A=\{\infty\}\) and
\(\Omega=dx\), write \(x(z)=az^{-1}+b+O(z)\).
Through weight one take \(Y_1=\C^2_{a,b}\), \(Y_0=\{a=0\}\)
with common normalization index one. The normalized complexes
are \(\Q[2]\) and \(\Q\). Localization gives an isomorphism
\(H^1(\C^\times\times\C)\to H^0(\C)\), since the flanking
groups for \(Y_1\) vanish. The counterclockwise angular class
of the leading normal \(1/a\) is the positive real ray in the
\(a\)-plane with normal \(-\partial_{\operatorname{Im}a}\).
Its tangent is \(-\partial_{\operatorname{Re}a}\) before the
\(b\)-plane, so its boundary is \(+[Y_0]_{\rm cube}\).
The ray has cubical coefficient \(+1\) by \eqref{eq:thom-cube},
but the normalized unit on \(Y_0\) is \(-[Y_0]_{\rm cube}\).
Hence \(d_1^L\) gives minus the unit. The two incidence
multipliers \(\epsilon(1-4)=+1\) and \(\epsilon(0-2)=-1\)
make both normalized classes give their positive geometric
counts. Equivalently, choose a common regular parameter
for the ray and its tip. For an interior output of degree zero,
fixing the parameter in the cap with pole bound one leaves
dimension two, hence one after imposing the ray. At the tip
the sign is \(+P_0\), and a further break there has negative
dimension. At an output break the first translation points
outwards, giving \(+d_F P_1\) modulo weight-zero coboundaries
from intermediate weight zero. Thus \(d_1^S P_1=-P_0\)
with the same angular convention.

On two smooth factors of complex dimensions \(h,h'\) the
normal-last orientation of the product incidence in codimensions
\(j,k\) differs from the ordered product of the tangent
orientations by \((-1)^{j(2h'-k)}=(-1)^{jk}\).
This cancels the identical factor
\(\epsilon(j+k)/(\epsilon(j)\epsilon(k))\) in
\eqref{eq:thom-cube}; in particular two ordered angular
generators on \((\C^\times)^2\) give the positive ordered
cup product.
\end{remark}

\subsection{Rotating the marker}\label{sec:marker}

A turn of the holomorphic coordinate at the mark and a turn of the
asymptotic marker are two ways to put a circle on the same cap.
We move the turn from the mark to the output by stretching one neck.
The geometry is that of \cite[Section~4.7]{GP1}. There the
comparison is made for certain primitive admissible classes in log
cohomology. Here the input is a class on the entire closed pole
stage. This distinction matters at the boundary of the family:
a loss of contact at the mark remains in the domain of the same
class.

Write \(\Delta^L\) for the action of the counterclockwise circle
\(z\mapsto e^{2\pi i r}z\), \(r\in\mathbb R/\Z\), as in
\cite[Section~12]{LM}. On the Floer side use the rotating-output
cylinder of \cite[(2.31)--(2.32)]{GP1}. Thus, with positive
parameter \(r\), the input at \(+\infty\) is \(y(t)\); the
output at \(-\infty\) is \(x(t-r)\), with the corresponding
rotation of both end data. Identify its orientation line by
rotation of the capping problem. This lift closes after one
full turn: in the rotating frame it is induced by reparametrizing
the cap, and the final reparametrization is the identity. There is
no quotient by any shorter period of the orbit. Orient the
parametrized determinant by the positive parameter \emph{before}
the fixed-parameter determinant, using the ordered convention of
Section~\ref{sec:log} for the latter. Equivalently, on rigid
solutions one can use \(t+r\) and put the parameter last:
the fixed-parameter index is \(-1\), so both changes reverse
the sign. Compare \cite[Section~2.2]{Abouzaid}.

Use \(H_1\) at the input and \(H_2\) at the output. Denote the
resulting degree \(-1\) count by \(R_{12}\). Write \(c_{12}\)
for ordinary continuation and \(T_{b,p}\) for the cap maps
already used above.

\begin{proposition}[The two turns]\label{prop:marker}
The count \(R_{12}\) preserves the weight filtration in the
sense of mapping weight \(\le p\) into weight \(\le p\).
After passage to ordinary symplectic cohomology it computes
the native Floer BV operator. For \(p\le N\) one has
\begin{equation}\label{eq:marker}
 R_{12}T_{1,p}=T_{2,p}\Delta^L
              =c_{12}T_{1,p}\Delta^L .
\end{equation}
The identities hold on stage cohomology and on the cohomology
of each successive quotient. On the quotient \(\Delta^L\) is
\(\sum_i v_i\iota_i\) on the summand of contact \(v\), where
\(\iota_i\) extracts the positive angular coefficient for rotation
of the \(i\)-th normal circle.
\end{proposition}

\begin{proof}
\emph{The unmarked cylinder.}
Use the continuation data of Section~\ref{sec:cap-compact},
rotating the output. For example take a decreasing cutoff from
two to one for the coefficient of \(h\,dt\) and interpolate the
small perturbations from their rotated output values to the input
values. Use the same exterior correction
\(\varepsilon'\chi\zeta\) as for continuation. The far
perturbations are small uniformly in \(r\); the curvature bound
uses only derivatives in \(s,t\), not derivatives in \(r\).
The end structures interpolate through compatible structures, with
the contact constraint on the shell. One can use the graph
coordinates in the proof of Lemma~\ref{lem:equal-weight}:
compatibility is symmetry of the graph map and the prescribed
structures on the radial plane can be kept fixed there.
The no-escape estimate of Section~\ref{sec:cap-fredholm} applies.
The action of the rotated orbit is unchanged, so a solution satisfies
\[
  0\le E_{\rm geom}\le
       \mathcal A_2(x)-\mathcal A_1(y)+\epsilon
       \le w(y)-w(x)+3\epsilon .
\]
This proves the weight bound. Rotation adds a cylinder in \(X\)
to any change of the capping disc; thus the contact label also
persists.

After extending linearly on the common completion, this count
is continuation composed with the usual rotating cylinder. To see
this, insert a long neck between an ordinary continuation and
a rotating cylinder at the output slope, with the intermediate
ends unrotated. Compare to the given count by interpolating on
the compact cores and then stretching. On the end of the completion
one interpolates decreasing slope profiles with the same limits,
with contact-type structures. The usual radial estimate follows
as in Section~\ref{sec:cap-fredholm}, since a slope constant in
\(s\) is also allowed. Exactness excludes bubbling. In dimensions
zero and one, regularity and gluing follow by the patch variations
and the cylindrical inverse of Proposition~\ref{prop:cap-charts},
with the parameter on the rotating piece as described below.
The ends of this homotopy are the two counts and differential
breaks. No intervening nonconstant cylinder can occur in a
rigid split configuration: each such level costs a further
break. A rigid continuation has index zero, so commuting the
rotation parameter past it gives no sign. This proves the
assertion about the ordinary operator, independently of any
filtration on this auxiliary homotopy. The same argument placing
continuation on the other side gives continuation compatibility;
cf.\ \cite[Section~2.2.3]{Abouzaid}.

\emph{The family of caps.}
Put the mark at \(z=0\) and the negative end at infinity, so that
\(z=\exp(-2\pi(s+it))\) up to a positive constant. At the first
endpoint precompose the entire \(H_2\) cap, including its data
and perturbations, by \(z\mapsto e^{2\pi i r}z\). Its negative
end has exactly the prescribed rotation \(t-r\). At the other
endpoint use the preceding rotating continuation followed, towards
the mark, by the \emph{same} \(H_1\) cap as in the product proof.
Glue with positive real neck parameter and the fixed input
coordinate. In the compact part of the homotopy interpolate
between the first endpoint and a finite gluing, keeping the
rotated output end, \(K=0,\ J=J_0\) near the mark and the
curvature bound \eqref{eq:cap-energy-error}. This uses the
subclosed cutoffs of Section~\ref{sec:cap-compact} and the tame
graph interpolation above. The marked coordinate can be kept
fixed on a smaller disc; translating a cap along the neck only
rescales this coordinate by a positive constant. The circle
family is periodic: the small end perturbations themselves
are interpolated, not the rotation \(r\) as a real number.

We specify the parameter in the analytic arguments. The neck
interval is in the base as before. In contrast, the angle is
a \emph{vertical} variable. Regularity of the rotating cylinder
means surjectivity with the angular derivative adjoined, not
surjectivity separately at every angle. In particular its rigid
solutions have fixed-angle index \(-1\). On a small arc about
\(r_0\), pull the data back by a change of source variable
\(t\mapsto t+(r-r_0)\) on the far output end, cut off to the
identity before the marked region or the input neck. Pull back
the source complex structure as well. In these coordinates
the asymptotic operator and orbit are fixed and angular
derivatives of the equation are supported on a bounded core.
These are local descriptions only; reparametrization identifies
the solution spaces on overlaps. One need not differentiate
translation of an arbitrary Sobolev trace. The extra column
of the linearization belongs to that core. Include it once,
on the rotating component, in the component inverses with
kernel coordinates of Proposition~\ref{prop:cap-charts}. On any
detached output cylinders translate the entire infinite
coordinate by the same angle. The cutoff on the rotating piece
is fixed relative to its core, independently of neck length. The
cutoff inverse then has the same error estimate: the cutoffs
are one on the support of the extra column, and the operators
on the necks are unchanged. The local angle descriptions
preserve the determinant identification: a change of lift acts
by reparametrization on the fixed-parameter determinant and
by the identity on the angle quotient. Equivalently one can
trivialize the moving asymptotic orbit in exponential charts
along the smooth family \(x(t-r)\), and use the rotated cap
to identify the output lines.

The patch argument of Section~\ref{sec:cap-fredholm}, now also
localizing the variations in angle, gives regular unmarked
families, by the same induction on the action differences.
For the marked families use the perturbation balls of
Proposition~\ref{prop:cap-charts}. At the initial endpoint,
when a finite factor after rotation is prescribed, retain its
coordinates on a common refinement before rotation as well.
Such refinements exist locally over the circle: substitution
multiplies coefficient \(j\) by \(e^{2\pi i jr}\), and only
finitely many coefficients occur in each finite presentation.
More explicitly, on the unrotated product chart retain the
finitely many tail coordinates used by the \'etale presentation
of the other chart and its map to the other finite factor.
After adjoining the \'etale lift this finite refinement is smooth
over the other factor, by the section argument of
Proposition~\ref{prop:cap-charts} over the parameter. Restrict
from the complex multiplier to the circle. Make the ordinary
cap regular on these refinements, using a finite cover as in
that proposition, and rotate these same perturbations.
This is one simultaneous choice, not a change of an already
fixed map. Include the rotating family in the finite list
at zero perturbation in Proposition~\ref{prop:cap-charts}.
For every required direction at a rotated endpoint take
its inverse translate on the unrotated terminal cap. It
suffices at the chosen point and on a neighbourhood by
openness, so finitely many suffice. Include their span
already on that cap, and extend these same directions into
all families using it, with independent copies on different
arms. Shrink the common balls only after these choices.
The terminal \(H_2\) map is thus the very \(T_{2,p}\) used
for continuation and products. At the split endpoint the angle is on the cylinder and the terminal
cap carries the original perturbations. Further perturbations
away from the endpoints and unused even factors work exactly
as there. Compactness in Proposition~\ref{prop:cap-compact} is
uniform over the circle, since one can pass to a limiting angle
and use fixed coordinates on the translated ends. Thus there
are only the output breaks and the same one-neck tiles and
walls as before. In particular no face is added at a loss of
contact at the mark.

\emph{The odd transfer.}
Use the complexes \eqref{eq:cap-twisted} and \eqref{eq:cap-face}
without changing their shifts. Write \(\rho'_x\) for the
relative dimension including the angle before mandatory breaks.
Put \(r_x=\rho'_x-\ell-1\), and use the orientation
\begin{equation}\label{eq:marker-cap-sign}
   \epsilon(r_x)\,
        (\text{fixed-angle determinant})\otimes T_rS^1
                  \qquad\text{before the base chain}.
\end{equation}
The determinant here includes the perturbation ball; the formula
uses the determinant exact sequence even when the fixed-angle
operator is not onto. Since the relative dimension has increased
by one, Lemma~\ref{lem:cap-purity} now reads
\(e_\sigma^{-1}\mathcal A_S[1]\simeq\mathcal Q_\sigma\).
Indeed \(r_x=m_{xy}+1+r_y\) on an output break and the
angle stays last, so \eqref{eq:cap-boundary-sign} is unchanged.
The boundary of a base chain gets one extra minus sign, exactly
the shift \([1]\). The corrections for refinements and cylinder
prefixes are still even; use the ordinary shifts of that lemma
with one added before periodization. This gives a degree \(-1\)
transfer, commuting with closed inclusions in the shifted
complexes. The two endpoints agree on cohomology by the same
interval argument as in Proposition~\ref{prop:cap-ray}.

At the first endpoint the underlying family is the product of
the original compactified cap with the circle. Its evaluation is
\((r,u)\mapsto r_{e^{2\pi i r}}e_x(u)\), with \(r_\lambda\)
denoting source substitution. To spell out its transfer,
write \(A(r,\gamma)=(r,r_{e^{2\pi i r}}\gamma)\) and let
\(\pi\) forget the circle. One first takes
\[
 \alpha\longmapsto
     \pi_* A^!\bigl([S^1]\times\alpha\bigr)
        =\Delta^L\alpha
\]
on normalized coefficients and then applies \(T_{2,p}\).
Here \(A^!\) is pullback by the isomorphism, equivalently
pushforward by its inverse. The formula means the parameter
adjunction of \cite[Sections~5 and~12]{LM}, not a claim that
the circle acts on a single finite factor. Indeed, inverse
image along the rotated evaluation factors through \(A\)
over the parameter. On a common finite chart the vertical
orientation for the remaining ordinary evaluation precedes
the circle chain, as in \eqref{eq:marker-cap-sign}.
Proper trace forgetting that compact parameter commutes
with this ordinary evaluation. More precisely, for each
mandatory face use the Cartesian square of
\(\id_{S^1}\times e_\sigma\) over \(e_\sigma\), with vertical
projections forgetting the circle. The trace comparison is
proper base change for this square, with the relative
orientation of Lemma~\ref{lem:cap-purity}; on product boxes
it is the augmentation of circle chains, with the same
vertical orientation on both sides. We use the natural
base-change morphism over the whole circle, not arbitrarily
chosen identifications on individual arcs. The same holds for all mandatory
face projections and prefix products. Thus the product
description commutes with the finite break resolution and
descends under the smooth refinements just described. Under
\(\omega_{S^1}\simeq\Q[1]\) the oriented circle chain has
coefficient \(\epsilon(1)=1\). Tracing after the action
extracts the positive angular coefficient with the circle
first, precisely the sign of \cite[Section~12]{LM}.
This identifies the first endpoint including the sign.

\emph{The split endpoint.}
We give the signs for the whole cut resolution, since counting
only a smooth incidence representative would not suffice.
Let \(p^R_{x;y}\) denote coherent chains on the compactified
rotating cylinders. If their actual dimension is \(d\), use
the parameter-first orientation above multiplied by
\(\chi(d;a_y)\) from \eqref{eq:aux-chi}.
Thus \(d\equiv a_x-a_y+1\pmod2\). The boundary rule is
\begin{equation}\label{eq:marker-boundary}
 (-1)^{a_x}\partial p^R_{x;y}
   =-\sum_t c_{xt}\times p^R_{t;y}
    -\sum_t p^R_{x;t}\times c_{ty}.
\end{equation}
For an output break move the parameter past the detached
parametrized cylinder, giving \((-1)^{m_{xt}+1}\); for an
input break the sign is \((-1)^{d'+1}\) as before, with
\(d'=\dim P^R_{x;t}\) including the angle. In both cases the
ratio of the parent \(\chi\) to the child multipliers is
\((-1)^{a_t+1}\) by \eqref{eq:orientation-epsilon}. This
gives \eqref{eq:marker-boundary} and the usual induction on
dimension gives the chains. In particular the rigid count
anticommutes with the differential.

The map on singleton entries of \eqref{eq:cap-twisted} is
\[
        b\longmapsto
             \left(\sum_y p^R_{x;y}\times b_y\right)_x .
\]
The boundary rule makes it a map of degree \(-1\).
For a tile \(P^R_{x;y}\times K_y\), the integer in
\eqref{eq:marker-cap-sign} is \(r_x=d-1+r_y\).
Moving the last angle past the ordinary cap and the fixed-angle
cylinder gives precisely
\[
  (-1)^{r_y+d-1}\epsilon(d-1+r_y)
       =\chi(d;a_y)\epsilon(r_y).
\]
Thus the formula has the required geometric orientation
on every open tile. In the one-arm version of
\eqref{eq:cut-complex}, for output string \(\tau\) ending at
\(t\), and input string \(\gamma=(y_0,\ldots,y_k)\), replace
\eqref{eq:cut-terms} by
\[
  (-1)^k c_{\tau_0\tau_1}\times\cdots\times c_{\tau_{r-1}t}
                 \times p^R_{t;y_0}\times b_\gamma ,
                  \qquad r=\#\tau-1 .
\]
For the vertical boundary of \(b_\gamma\) the cylinder
dimension contributes the extra one required for an odd
map. The factor \((-1)^k\) reverses the sign of each input
deletion, both for a noninitial cut and for the initial
cut paired with the second sum in \eqref{eq:marker-boundary}.
Output insertions are unchanged. The signs depend on all
cuts, not on the subset made mandatory, so the formulas
commute with the diagram arrows. In the ordinary lift of the
shift comparison in Proposition~\ref{prop:cap-pants} use
\(d-1\) for the index of the unmarked operation, accounting
separately for the shift \([1]\). The correction is even and
additive under prefixing as before. The same closed-cover
argument now identifies this map with the transfer on the
entire split fibre. Augmentation and proper projection discard
all positive-dimensional cylinder chains. The result is
\(R_{12}T_{1,p}\), with no further sign since \(\chi(0;a_y)=1\).
The ordinary one-neck identity gives the other equality in
\eqref{eq:marker}.

Finally, retaining outputs of weight \(p\) throughout forces
every level and the last cap to have full weight, by the energy
bounds. The evaluation misses the preceding closed stage and
the proper spaces already used compute the maps on the layer,
as in Proposition~\ref{prop:cap-ray}. The leading coefficient
of order \(v_i\) rotates through \(v_i\) turns, giving the
stated logarithmic operator by \cite[Section~12]{LM}.
\end{proof}

\begin{remark}[Signs at the two ends of the multiplicative group]
For \(X=\C^\times\), write \(x(z)=az^w+\cdots\) and orient
\(\eta_w\) by the positive angle of \(a\). The normal coordinate
is \(\xi=x\) at zero and \(\xi=x^{-1}\) at infinity.
In either normal the contact is \(m=|w|\); the normal leading
coefficient is \(a\) or \(a^{-1}\). Thus the logarithmic answer
on \(\eta_w\) is \(w e_w\), not \(|w| e_w\).

Here is a direct check on the rotating cylinder for the data of
Appendix~\ref{app:direct-pss}. Use a Morse function \(f\) with
one minimum \(q_-\) and one maximum \(q_+\) on the normal ray
circle. Work first at fixed slope with the same Hamiltonian
on both ends, on the completion, taking the split structure
near the winding circle. In its neighbourhood put
\[
  \xi=r_* \exp(2\pi(P+i(q-mt))),\qquad q\in\mathbb R/\Z ,
\]
where \(r_*\) is the orbit radius. In this frame the Hamiltonian
is a radial function \(G(P)\) with a nondegenerate minimum
at zero, plus
\[
 \tau\big((1-\beta(s)) f(q-mr)+\beta(s)f(q)\big)
\]
for a fixed increasing cutoff from zero to one. This is
exactly \(t-r\) on the output, not \(t+r\). The metric in
these coordinates is a positive scalar \(g(P)\) times the
flat metric. A trajectory from the maximum to the minimum
has energy \(O(\tau)\), uniformly in \(r\). All its loops stay
arbitrarily close to the given orbit circle as \(\tau\to0\):
otherwise translation to a departing loop and local compactness
give a zero-energy orbit of the same winding outside that circle.
The no-escape estimate confines the cylinders, and this winding
has just the one unperturbed orbit circle.

In fact the solutions in this frame are independent of \(t\).
Apply the differentiated equation to \(W=\partial_t(P,q)\),
of mean zero since \(q\) has zero winding. Its operator differs
by a zeroth-order term of norm \(o(1)\) from
\[
 \partial_s+\mathrm i\partial_t+
      \operatorname{diag}(G''(0)/g(0),0).
\]
On every nonzero Fourier mode \(k\) the last two terms are
a self-adjoint matrix of determinant \(-(2\pi k)^2\); their
spectra have a common gap about zero. Fourier transform in
\(s\) therefore bounds \(\|W\|_2\) by a constant times the
norm of the displayed operator on \(W\). The end decay
justifies the estimate and gives \(W=0\) by absorption. The
radial equation then forces \(P=0\). At the negative end the
phase must start at \(q_-+mr\), and at the positive end it
must finish at \(q_+\). Across the fixed transition interval
its value at exit is \(q_-+mr+O_{C^1}(\tau)\) by the scalar
flow equation. There are exactly \(m\) transverse matches, all
of positive derivative for small \(\tau\).

For the orientation, use the orbit bases in which the two
diagonal incidence caps have positive count, with the positive
phase as normal to the maximum incidence. Glue the
\emph{unconstrained} maximum cap to a matching cylinder.
The phase equation on a finite glued cap at fixed angle is
invertible: on the negative end the minimum allows no decaying
homogeneous phase variation, and the final phase is free.
The same is true along interpolation to the ordinary minimum
cap, so the total kernel is oriented by increasing \(r\)
with the parameter-first convention. At the maximum cap core
its phase derivative has the positive sign of the matching
derivative, since the intervening scalar flow has positive
linearization. This is precisely the positive generator of
the unconstrained maximum cap by the incidence orientation.
Radial and nonzero modes introduce no relative sign: they
stay invertible in this comparison, by the radial equation
and the spectral gap on the cylinder, and by the diagonal cap
calculation of Appendix~\ref{app:direct-pss} on the cap.
Equivalently one may deform the perturbation to zero on those
blocks only; the cylinder there is constant continuation.
The ordered gluing rule thus assigns \(+1\) to each match.
One may regularize the remaining data by small perturbations:
the rigid matches are regular and no broken limit is possible
in this count (the maximum has largest action and the minimum
smallest in the winding sector). Hence native rotation gives
\(+m\) on the normal angle at both ends. In particular it sends
\(\eta_1\) to \(e_1\) and \(\eta_{-1}\) to \(-e_{-1}\).
\end{remark}

\begin{proof}[Proof of Theorems~\ref{thm:all-affine} and~\ref{thm:pages}]
Compose \(T_{1,p}\) with passage to the direct limit in slope
and denote the result by \(f_p:D^L_p\to D^S_p\), in the notation
of Subsection~\ref{sec:exhaustion}. Proposition~\ref{prop:cap-ray}
gives a map of localization sequences. Its maps on successive
quotient cohomologies are the fixed isomorphisms of
Lemma~\ref{lem:equal-weight}. Starting with \(D^L_{-1}=D^S_{-1}=0\),
exactness proves inductively that all the \(f_p\), \(p\leq N\),
are isomorphisms. They commute with the stage maps and symbols.

\emph{The labels on the comparison.}
For a unary cap, truncation at its negative end and the short
annulus to the limiting orbit give a capping disc with the
orientation of Proposition~\ref{prop:label}. Its intersections
are precisely those of the marked germ. This applies directly
to the retained principal cap on a limiting face; changing
the capping disc changes its vector by an element of \(\GG\).
Any additional cylinder preserves the orbit label. Thus every
face in the construction
of \(T_{1,p}\) evaluates into the part with the label of its
output. In particular \(f_p\) respects \(G_D\) on the entire
stage.

\emph{The signed first-page product.}
We verify the product on \emph{all} layer classes; the product
on stage cohomology alone would not give this assertion.
For \(p+q\le N\) use the collision family
\(\mathcal Z_{p,q}\) and its open complement
\[
  \mathcal V=\mathcal Z_{p,q}\setminus
          \bigl(\mathcal Z_{p-1,q}\cup\mathcal Z_{p,q-1}\bigr)
\]
with a negative bound denoting the empty family. At the separated
end this is the product of the two exact layers; at collision its
reduction is the reduced exact layer of weight \(p+q\). By
\cite[Lemma~11.7, Steps~1--2]{LM}, specialization on this
complement is the first-page product. In particular one removes the
actual closed union with its full intersection, not just the family
where both bounds are lowered.

Retain only outputs of weight \(p+q\) in the family transfer.
Every remaining prefix preserves weight, and its last evaluation
misses the lower union by the energy bound. Thus the original
proper spaces for those outputs already map into \(\mathcal V\).
As in Proposition~\ref{prop:cap-ray}, this is a transfer on the
open layer without restricting a nonproper family of cycles.
At the split end both inputs have their full weights \(p,q\):
the output cannot exceed the sum of input weights, and neither
input can exceed its bound. Hence the same orientation and
cut construction of Proposition~\ref{prop:cap-pants} applies
directly to the two layer transfers. The interval identity on
\(\mathcal V\), and the one-neck identity on the output layer,
now equate the continued symbol of the loop product with the
Floer product of the two symbols in the target \(H_2\).

Here we compute the filtered operation itself. In the
fixed-domain prescription of \cite[(2.105), (2.112)--(2.114)]{GP}
take both inputs at step \(2m-1\) and the target at step \(2m\).
These choices are cofinal for pairs of inputs. On the common
rounded domain take the Hamiltonians denoted by \(G\) there
to be \(H_1\) for the inputs and \(H_2\) for the target,
with exactly the data of Proposition~\ref{prop:cap-pants}.
The target slope equals the sum of input slopes. No incoming
continuation is needed: the data are identical, and constant
continuation counts only stationary cylinders in index zero
by regularity and translation. The unmarked counts are the
ordinary fixed-domain operations. By the no-escape argument
of Section~\ref{sec:cap-fredholm}, changing the exterior
extension beyond the common shell to the linear one on the
cylindrical completion leaves all solutions and linearizations
unchanged.

Continue the output by \(c_{2b}\) to the next first member.
The identity \(c_{2b}c_{12}P_1=P_b\) identifies the symbols
there. As \(P_1\) is onto on the covered layers, the binary
calculation above therefore gives the same product on all
symbols after passage from one such pair to the next,
including classes that do not lift to closed stage classes.
This uses the chosen binary count, not a deduction of its
value from unary continuation.

One can also compute any fixed finite page this way.
On the cofinal subsystem of first members, continuation on
a fixed finite set of weights is an isomorphism on the first
page sufficiently far out, by Lemma~\ref{lem:equal-weight}.
The same holds on page \(s\)
by induction, enlarging the finite set to include the sources
and targets of the preceding differentials. Filtered direct
limits are exact. The filtered chain map consisting of the
fixed-domain product followed by \(c_{2b}\) therefore induces
the product on these stabilized terms, recursively from the
first page by taking cohomology. In particular this computation
does not require a separate sign choice on higher telescope
homotopies.

\emph{Rotation on the pages.}
Use the same cofinal pairs. The filtered map \(c_{2b}R_{12}\)
has degree \(-1\); it anticommutes with the differentials.
On the first page its composition with \(P_1\) is
\(P_b\Delta^L\), by Proposition~\ref{prop:marker} on
layers and \(c_{2b}P_2=P_b\). This computes the native
operation on stabilized terms. Indeed on a fixed finite
set of weights the first-member continuations identify
the first pages sufficiently far out. The displayed
calculation makes the rotation independent of the member
under these identifications. The same holds on any fixed
finite page by the preceding induction: the map there
is obtained by taking cohomology of the preceding one.
On the first page it agrees with the loop rotation, which
is a map of localization sequences with the degree shift
by \cite[Section~12]{LM}; hence the same is true on all
subquotients. This argument uses the actual rotating
cylinder and requires no equality of arbitrary choices
of chain homotopies on a telescope.

\emph{The spectral sequences.}
For either theory abbreviate the stage groups by \(D_p\), taking
\(D_p=0\) for \(p<0\), and write
\[
  D_{p-1}\longrightarrow D_p\xrightarrow{s_p} E_1(p)
             \xrightarrow{\delta_p}D_{p-1}[1]
\]
for the localization sequence. At page \(s\geq1\) the terms
are the subquotients \(Z_s(p)/B_s(p)\) of the first page, where
\[
 \begin{aligned}
 Z_s(p)&=\delta_p^{-1}\bigl(\im(D_{p-s}[1]\to D_{p-1}[1])\bigr),\\
 B_s(p)&=s_p\ker(D_p\longrightarrow D_{p+s-1}).
 \end{aligned}
\]
Indeed a representative in weight \(p\) survives as an \(s\)-cycle
if its differential can be moved into weight at most \(p-s\) by
changing the representative in lower weight. Earlier boundaries
are symbols of cocycles already exact by weight \(p+s-1\).
The symbol of a lift of \(\delta_p\) to \(D_{p-s}[1]\) gives
\(d_s\) modulo those earlier boundaries in the target.

Take \(N\geq p+s-1\). The comparison of localization sequences
through \(N\) identifies these subquotients and their differentials.
The map on each subquotient is induced by the fixed map on the
first page, so is independent of \(N\). At each new page it is
the map induced on cohomology, as one sees by choosing a common
bound for all terms of the incoming and outgoing differentials. This proves uniqueness and, by
multiplicativity on the first page, multiplicativity everywhere.
In the limit the subquotient is
\(\im s_p/s_p\ker(D_p\to\varinjlim_q D_q)\), precisely the
symbol quotient in Lemma~\ref{lem:bounded-to-full}.

\emph{Products.}
Write \(c\) for continuation from \(H_1\) to \(H_2\) and \(\star\)
for the corresponding pair-of-pants operation. For
\(a\in D^L_p,\ b\in D^L_q,\ p+q\leq N\), let \(a\cdot b\in D^L_{p+q}\)
be their fusion product. We claim
\[
 \begin{aligned}
    c\,T_{1,p+q}(a\cdot b)
       &= T_{2,p+q}(a\cdot b)\\
       &= T_{1,p}(a)\star T_{1,q}(b).
 \end{aligned}
\]
The first equality is the one-neck homotopy of
Propositions~\ref{prop:cap-ray} and~\ref{prop:cap-pants}.
For the second, apply Proposition~\ref{prop:cap-ray} to the
collision with bounds \(p,q\). The specialization at zero is
exactly \(a\cdot b\) by \cite[Definition~10.4 and
Proposition~10.5]{LM}. At the separated end deform the exterior
data and stretch the two necks. Proposition~\ref{prop:cap-pants}
identifies the resulting map with the right hand side. Unused
perturbation parameters do not affect either equality.

In \(\SH^*(X;\Q)\) continuation gives the same class and the
fixed-domain pair of pants computes its product
\cite[Section~2.3, (2.98)--(2.105)]{GP}. Hence the \(f_p\)
satisfy the product hypothesis of Lemma~\ref{lem:bounded-to-full}.
\emph{Rotation on the abutment.}
For each \(p\le N\), Proposition~\ref{prop:marker} gives
\[
  \Delta^{S}[T_{1,p}a]=[R_{12}T_{1,p}a]
                      =[T_{1,p}\Delta^L a]
                         \qquad(a\in D^L_p),
\]
where the brackets denote passage to ordinary symplectic
cohomology. In particular its native operator preserves
\(F_p\) since \(f_p\) is onto. Its associated graded operator
is the one computed above, by the formula for the symbol
quotient and the same identity on successive layers.
Apply the operator version of Lemma~\ref{lem:bounded-to-full}.
As \(N\) was arbitrary it gives the filtered unital BV
isomorphism preserving contact labels and inducing precisely
the prescribed associated graded comparison.
\end{proof}

\section{Finite generation and stabilization}\label{sec:finite-generation}

The argument has two steps. The first is geometric and takes
place on a single loop stage. The second uses the module argument
of \cite[Section~7.1]{DR} on both spectral sequences. For the
fundamental-class construction in the log Calabi--Yau case see
\cite[Section~15.2]{LM}. A lift to a stage may die in the limit.

\begin{lemma}[Constants on a contact stratum]\label{lem:ray}
On the loop side the class \(1t^v\) at weight \(P=w(v)\) belongs
to the image of \(s_P:D_P^L\to E_1(P)\), in both gradings. Here the other summands of weight \(P\) have coefficient zero.
\end{lemma}

\begin{proof}
Let \(U\) denote the exact contact-\(v\) locus. In the stage of
weight at most \(P\), \(U\) is open on the reduction, being an
open-and-closed part of the top layer. The constant on it is the
orientation class in the normalized Borel--Moore description.
We check that taking the fundamental class of its closure gives a
global lift with the required normalization.

Use the finite-factor charts of \cite[Sections~3.3--3.6,
Propositions~3.17, 3.21, 3.22]{LM}, retaining the preceding stage
and the finitely many top strata. On the finite type factor \(Y\)
the open piece corresponding to \(U\) is smooth on the reduction.
Split it by local complex dimension as \(\coprod_d U_d\) and let
\(i_d:Z_d\hookrightarrow Y\) be the reduced closure of \(U_d\).
Each nonempty \(Z_d\) has pure dimension \(d\). Use ordinary
dualizing complexes for a moment and form
\[
             K_Y=\bigoplus_d (i_d)_*\omega_{Z_d}[-2d].
\]
The dimension bound for Borel--Moore homology gives
\(\mathcal H^j(K_Y)=0\) for \(j<0\). The sum of the fundamental
classes of the \(Z_d\), with coefficient one on each irreducible
component, lies in \(H^0(Y,K_Y)\). It restricts to \(1\) on \(U\)
and to zero on every other top stratum.

We spell out descent, since local lifts of arbitrary periodic
cohomology classes would not suffice. For a smooth comparison
\(f:Y'\to Y\) of relative dimension \(e\), working on
open-and-closed pieces if necessary, the closure corresponding to
\(U_d\) pulls back to the closure in dimension \(d+e\).
Indeed smooth maps are open and their base changes to reduced
complex varieties are reduced. The first property gives density
of the pulled-back open set and the second gives the reduced
structure. Smooth purity identifies
\[
 f^{-1}\bigl((i_d)_*\omega_{Z_d}[-2d]\bigr)
   \simeq (i'_{d+e})_*\omega_{Z'_{d+e}}[-2(d+e)] .
\]
This identification carries the fundamental class to the
fundamental class, as can be checked on the dense smooth open
sets. The identifications compose by transitivity of complex
orientations. On overlaps one takes the common smooth refinements
of \cite[Lemma~3.15]{LM}. Closure and proper trace are compatible
with their Cartesian squares. Thus the same descent of normalized
dualizing complexes as in \cite[Proposition~3.17]{LM} gives an
ordinary complex \(K\) on the stage, with these local descriptions.
It is connective. Consequently
\(H^0(K)=\Gamma(\mathcal H^0(K))\), where \(H^0(K)\) denotes
hypercohomology on the stage. The compatible sections just
constructed therefore give a global class.

For the volume grading, the normalization index \(\delta_Y\) of
\cite[Proposition~3.14]{LM} is locally constant and satisfies
\[
                2\delta_Y=2d+\mu_\Omega(v)
                   \quad\text{on }U_d ,
\]
hence also on \(Z_d\). Proper trace gives the map
\(K_Y\to\omega_Y[-2\delta_Y][\mu_\Omega(v)]\).
Without a volume form first map \(K\) to its two-periodization,
then take the closed traces using the even-shift identifications
in the periodization of \(\omega_Y\).
In both cases smooth base change for the same closed embeddings
identifies these maps under the preceding comparisons, hence they
descend. The global class maps to a stage class of degree
\(\mu_\Omega(v)\), respectively of even parity. Its restriction
is the required constant in the indicated summand and zero in
all other summands of weight \(P\). A representative closed in
its own stage has no outgoing differential on any page.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
Write \(z_i=1t^{e_i}\) for the constant class of contact \(e_i\).
On the loop side it lifts at weight \(k_i\) by Lemma~\ref{lem:ray}.
On the Floer side the unary map \(f_{k_i}\) of
Section~\ref{sec:finite-caps} carries such a lift to one with the
prescribed symbol. This step uses only the one-mark comparison
and its identification on the layers.

Put \(R=\Q[Z_1,\ldots,Z_r]\), with \(Z_i\) of weight \(k_i\)
and of the cohomological degree of \(z_i\). On either spectral
sequence let \(Z_i\) act by multiplication by the descendant of
\(z_i\), possibly zero. Since these classes are even and have no
outgoing differential, the Leibniz rule makes all differentials
\(R\)-linear. When \(v_i>0\), multiplication by \(z_i\) copies the
coefficient at \(v\) identically to that at \(v+e_i\), by
\eqref{eq:cup}. Thus the finitely many summands with all entries
zero or one generate \(E_1\) as an \(R\)-module.

Write each page as a subquotient \(U_s/V_s\) of \(E_1\), starting with
\(U_1=E_1,\ V_1=0\) and taking inverse images of kernels and images.
Then
\[
 V_s\subseteq V_{s+1}\subseteq U_{s+1}\subseteq U_s,\qquad
 V_{s+1}/V_s=\im d_s .
\]
The ascending chain of \(R\)-submodules \(V_s\) stabilizes by
Noetherianity. This applies to the direct sum over all weights and
degrees, giving a single bound. In particular \(\gr_F H\) is a
finite \(R\)-module.

Choose homogeneous lifts \(t_i\in F_{k_i}H\) of the stable symbols
of \(z_i\), with zero lift for a zero symbol. Choose lifts
\(b_j\in F_{p_j}H\) of finitely many homogeneous module generators
of the stable page. Express the weight-\(p\) symbol of a class
using these generators and subtract the corresponding products
in \(H\). Repeating in smaller weights gives
\[
 F_pH=\sum_{\sum_i k_i\alpha_i+p_j\leq p}
                       \Q\,t^\alpha b_j .
\]
Consequently \(H\) is finite over \(\Q[t_1,\ldots,t_r]\), and
the \(b_js^{p_j}\) generate the Rees algebra as a module over
\(\Q[s,t_1s^{k_1},\ldots,t_rs^{k_r}]\). These even subalgebras
are finitely generated.

In parity the algebra generated by the \(t_i\) is concentrated in
degree zero, so both parity pieces are finite over this finitely
generated algebra. In the integer grading let \(g_i\) be the degree assigned to \(t_i\).
For fixed \(c\) the solutions of \(\sum_i g_i\alpha_i=c\) in
\(\N^r\) have finitely many coordinatewise minima by Dickson's
lemma. Indeed every infinite sequence in \(\N^r\) has an infinite
nondecreasing subsequence, by extraction in one coordinate at a
time. Subtracting a minimum leaves a degree-zero vector.
The same reasoning for the nonzero degree-zero vectors gives
finite generation of their monoid by induction on the sum of
the entries. Thus the degree-zero part of \(\Q[t_1,\ldots,t_r]\)
is finitely generated and each homogeneous component is finite
over that part. Applying this to the finitely many shifts by \(\deg b_j\)
proves both assertions for \(H\).
\end{proof}

\section{How much of a normalized comparison is unique?}
\label{sec:normalized}

Fix a connected smooth projective \(M\) of dimension \(n>0\),
with \(A,D\) as in Section~\ref{sec:log}. In this section assume
\(\Div_M(\Omega)=-D\) and that some \(n\) components of \(D\)
meet. Work in the integer grading and put
\[
 L=\LH^*_\Omega(X;\Q),\qquad R=L^0,\qquad
 T^j=\operatorname{tors}_R L^j .
\]
Theorem~A of \cite{ILM} makes \(R\otimes_\Q\C\) a domain,
so \(R\) is a domain as well.
We call an algebra comparison normalized if its associated graded
is the \emph{entire} limit identification of
Theorem~\ref{thm:pages}. This fixes all the symbols, not just
those of the primitive degree-zero classes.

\begin{theorem}[Normalized rigidity]\label{thm:normalized-rigidity}
Two normalized filtered graded rational algebra isomorphisms
from \(L\) to \(\SH^*_\Omega(X;\Q)\) induce the same map on
\(R\), and the same map modulo torsion over \(R\) in every
degree. They agree in degrees zero and one. They agree in all
degrees if \(\Spec(R\otimes_\Q\C)\) is smooth or if \(n\le2\).
They need not be assumed to preserve a Hodge structure or
the BV operator.
\end{theorem}

\begin{proof}
\emph{Working along ridges.}
The Rees ring \(S=\operatorname{Rees}_F R\), with parameter
\(s\), is Noetherian and its modules
\(M^j=\operatorname{Rees}_F L^j\) are finite by the proof of
Corollary~\ref{cor:finite}; the classes \(t_i\) there now have
degree zero. All these modules are \(s\)-torsion-free. Use
contact weight as their Rees grading, giving \(s\) weight one.
The central ring \(S/sS\) is the degree-zero face ring of
\eqref{eq:log}, by \cite[Theorem~1.5]{LM}. Its coordinate
planes are labelled by the individual zero-dimensional strata.
It is enough below to use the ridges of these planes.

Let \(\tau\) be such a ridge, with index set \(I\) of size
\(n-1\) and with its connected stratum component specified.
Its closure \(C\) is a smooth projective curve. Adjunction gives
\(K_C+(C\setminus C^\circ)\sim0\). As the complement is
nonempty, \(C\) is a projective line with two marked points.
The punctured normal bundles over \(C^\circ\simeq\C^\times\)
are trivial, so the open corner has the cohomology of an
\(n\)-torus. Its restrictions to the two endpoint tori are
isomorphisms: in algebraic trivializations each normal
angle changes by an integral multiple of the base angle,
and the base angle becomes the last normal angle with one
of the two signs. Thus the transitions on exterior frames
are constant. For \(n=1\) this argument uses \(C=M\)
and the empty ridge.

Invert the degree-zero symbol \(h_\tau\) of the contact
\(\one_I\) on this component, taking \(h_\tau=1\) for the
empty ridge. By \eqref{eq:cup} the localized first page
is the exterior algebra on this frame, in contact weight zero,
over
\[
          B_\tau=\Q[z_i^{\pm1}:i\in I][x,y]/(xy).
\]
Here \(x,y\) are the two transverse coordinates, one for
each top point; multiply by the ridge monomial to obtain
the corresponding full top label. They are separate even
when the same additional divisor meets both ends.
Indeed repeated multiplication by \(h_\tau\) restricts to
the ridge and its two cofaces, discards all other labels
and permits arbitrary negative powers along \(I\).
The ridge and corner terms in degree \(j\) are pure of
Hodge type \((j,j)\). Multiplication by \(h_\tau\) has type
\((0,0)\), and \(h_\tau\) is permanent. Thus after localization
all the differentials vanish: they raise degree by one and
are morphisms of mixed Hodge structures by
\cite[Theorem~1.2]{DR}. One can take this argument in direct
limits, or test each source class at a finite stage of
multiplication by \(h_\tau\). Localization commutes with
taking kernels and images, and the pages stabilize.
Consequently \(M^j/sM^j\) on this chart is free over
\(B_\tau\), in the indicated exterior frame.

\emph{The functions.}
Compose one comparison with the inverse of the other to
obtain a filtered automorphism of \(L\). The induced Rees
automorphism \(\Phi\) fixes \(s\) and is the identity
modulo \(s\). Lift \(h_\tau\) homogeneously to \(H_\tau\in S\).
We prove by induction on \(a\ge1\) that
\[
      (\Phi-1)S\ \subseteq\ s^a S[1/H_\tau]
                       \qquad\text{for every }\tau.
\]
At step \(a\), divide by \(s^a\) and reduce modulo \(s\).
Multiplicativity gives a derivation on \(S/sS\) valued in
\(B_\tau\), of weight \(-a\); the quadratic error vanishes.
It extends uniquely as a derivation to \(B_\tau\), and these
extensions agree on overlaps by uniqueness of the division
and localization. We are not assuming that \(\Phi\) itself
preserves the open \(H_\tau\ne0\).

On \(xy=0\) a derivation \(\delta\) satisfies
\(y\delta x+x\delta y=0\), hence \(\delta x\in(x)\) and
\(\delta y\in(y)\), by reduction modulo \(x\) and \(y\),
respectively. On a top torus write it in logarithmic
coordinates. Each coefficient \(\delta z/z\) extends over
the generic point of every coordinate hyperplane: use the
corresponding ridge chart and the divisibility just proved
for its transverse coordinate. The coefficient is a Laurent
polynomial, hence a polynomial, and has negative weight.
All coordinate weights are positive, so it is zero.
The two tori are dense in the reduced ridge chart, proving
the induction step. At a prime generic on a central plane
in one such chart, Krull intersection now gives
\((\Phi-1)S=0\) after localization. Since \(S\) is a domain,
\(\Phi\) fixes \(S\).

\emph{The modules.}
Now \(\Phi-1\) on each \(M^j\) is \(S\)-linear. Repeat the
division argument. The symbol on a ridge chart is a
\(B_\tau\)-linear endomorphism of weight \(-a\). On a top
torus its matrix in the exterior frame extends across every
coordinate hyperplane, since the changes of frame from the
corresponding free ridge modules are constant. All entries
therefore vanish by the same weight argument. Freeness and
reducedness give vanishing on the whole ridge chart.
Krull intersection on the finite module gives vanishing at
the chosen prime and hence over the fraction field of \(S\).
After inverting \(s\) we have the original maps tensored with
\(\Q[s^{\pm1}]\). Extension from \(\operatorname{Frac}R\)
to \((\operatorname{Frac}R)(s)\) is faithful, so the difference
on \(L^j\) takes values in \(T^j\).

Finally \(T^1=0\) by \cite[Theorem~1.5]{DR}. In the smooth
mirror case \cite[Theorem~1.8]{LM} gives torsion-freeness in
all degrees after complexification. For \(n=2\), the contact
page has no degrees outside \(0,1,2\): \(X\) is affine and
the positive terms are tori as above. All positive-contact
terms in degree two are pure of weight four. By strictness
and \cite[Theorem~1.5]{DR}, the torsion in degree two, of
weight two, is therefore contained in \(F_0\). The same
theorem gives
\(L^2_\C=R_\C u_\Omega\oplus T^2_\C\), where \(u_\Omega\)
is an arc class and thus also in \(F_0\).
The automorphism fixes \(F_0\) and \(R\), proving equality
on \(L^2\). For \(n=1\) the contact page has only degrees
zero and one.
\end{proof}

\begin{corollary}[Rigidity of the leading rotation]
\label{cor:normalized-rotation}
Let two filtered degree \(-1\) BV operators on \(L\)
have the same action on the contact associated graded.
Their difference takes values in torsion. They coincide
when \(n\le2\) or when the affine mirror is smooth.
\end{corollary}

\begin{proof}
Let \(D\) be their difference, lifted homogeneously to the
Rees algebra, commuting with \(s\). It kills functions, since
there are no negative degrees. It is of order at most two,
in the sense that all triple graded commutators with
multiplication vanish. This property persists on localization
in even functions: one extends the first commutators, of
order at most one, by the quotient rule, and uses
\([D,b^{-1}]=-b^{-1}[D,b]b^{-1}\) for each invertible
even denominator. Equivalently, on fractions \(m/b\) the
formula is
\[
 D(m/b)=b^{-1}D(m)-b^{-2}[D,b](m)+
                        b^{-3}[[D,b],b](m).
\]
It is unchanged upon replacing \((m,b)\) by \((cm,cb)\)
by expansion, since the second commutators are multiplication
operators; this also handles equality after clearing a
further denominator. Thus the operator extends on all
ridge opens and still commutes with \(s\).

Initially it is divisible there by \(s\). As in the proof
above, if divisible by \(s^a\), divide and take its symbol.
This is an operator of order at most two and weight \(-a\)
on the exterior algebra over \(B_\tau\), still killing
functions. For a degree-one frame element \(u\) and function
\(f\), the difference \(D_0(uf)-D_0(u)f\) for this symbol
\(D_0\) is a derivation in \(f\), by the order-two identity.
Its logarithmic coefficients vanish on every top torus by
the same ridge divisibility and constant transitions as
above. Likewise \(D_0(u)\) and all exterior coefficients
of \(D_0(uv)\) for pairs of frame elements vanish by negative
weight. These values determine the operator: the defect
from the graded Leibniz rule is a biderivation and has just
been computed on generators. Freeness gives vanishing on
every ridge patch, hence divisibility by \(s^{a+1}\).
Krull intersection again proves the torsion assertion.
In dimension at most two every nonzero target has degree
zero or one, which is torsion-free; the smooth case is clear.
\end{proof}

This last argument assumes equality of principal operators.
It does not replace the geometric comparison of the two
rotations in Proposition~\ref{prop:marker}.

\section{Enumerative applications to symplectic cohomology}
\label{sec:floer-applications}

We use the comparison of Theorem~\ref{thm:all-affine} for the
fixed polarized pair. Our aim is to make explicit what the
ordinary pair-of-pants product remembers: the augmented
theta multiplication, its polarized Rees family, and, for
Fano \(M\), the regularized period. The theta lifts used
here are the images of the loop classes. We do not identify
them with independently constructed Floer lifts on the basis
of their leading symbols alone.

\subsection{Augmentation and polarization}

Assume that \((M,D)\) is positive log Calabi--Yau with
maximal boundary. Choose the coefficient monoid \(Q\) as in
\cite[Theorem~E]{ILM}: a finitely generated saturated sharp
monoid of numerical curve classes containing the effective
classes, with \(A\cdot\beta>0\) off zero and finite slices of
bounded \(A\)-degree. For a contact label \(p\) let \(w(p)\)
denote its contact weight. If \(\vartheta_p^{\mathrm{GS}}\)
are the Gross--Siebert theta functions, write their product
as \(\sum_{r,\beta}N_{p,q}^{r,\beta}q^\beta
\vartheta_r^{\mathrm{GS}}\). These are finite sums, not
formal series to be evaluated at \(1\).

\begin{proof}[Proof of Corollary~\ref{cor:floer-enumerative}]
By \cite[Theorem~E(ii)--(iii)]{ILM}, augmentation
\(q^\beta\mapsto1\) gives the loop algebra with the indicated
basis. Theorem~\ref{thm:all-affine} carries its products to
\[
 b_p\star b_q
    =\sum_r\Bigl(\sum_\beta N_{p,q}^{r,\beta}\Bigr)b_r .
\]
The basis lifts in \cite[Theorem~1.6]{LM} give a free
\(\Q[s]\)-basis \(s^{w(p)}b_p\) of the contact Rees algebra.
Send \(\vartheta_p^{\mathrm{GS}}\) after the base change to
\(s^{w(p)}b_p\). For every nonzero structure constant,
balancing gives
\[
                   w(p)+w(q)-w(r)=A\cdot\beta
\]
by \cite[equation~(18)]{ILM}. Thus the map of free bases
respects the product term by term, and it sends the unit
to the unit. At \(s=0\) this is the boundary face algebra;
at \(s=1\) it is the ordinary degree-zero symplectic ring.
\end{proof}

In particular the ordinary coefficient of \(b_r\) is a sum
over numerical curve classes. If the boundary intersection
map \(\beta\mapsto(D_i\cdot\beta)_i\) is injective on
\(Q^{\mathrm{gp}}\), balancing in each boundary component
permits at most one class for a fixed triple \((p,q,r)\).
Otherwise the sum need not determine the individual
coefficients. The curve-class-valued algebra in
\cite[Theorem~E]{ILM} supplies an enumerative lift, not an
identification with a Floer complex carrying those variables.

\subsection{The Fano period}

Suppose \(M\) is smooth Fano and \(D\) is a reduced SNC
anticanonical divisor of maximal boundary. Put
\(W=\sum_i b_{e_i}\). For a class \(\beta\) of anticanonical
degree \(d\ge2\), write
\[
 n_\beta=\int_{[\overline{\mathcal M}_{0,1}(M,\beta)]^{\mathrm{vir}}}
                         \psi^{d-2}\mathrm{ev}^{*}[\mathrm{pt}].
\]
When using numerical classes, sum over the classes mapping
to the indicated numerical class.

\begin{proof}[Period assertion of Corollary~\ref{cor:floer-descendants}]
In Johnston's period theorem
\cite[Theorem~1.1, Definition~5.2 and Section~5]{JohnstonPeriod},
the identity compactification is allowed here: \((M,D)\)
is already SNC and is itself a log Calabi--Yau pair
of the required kind. The potential uses one primitive
theta function for each boundary component, with coefficient
one. In its \(d\)-th power the coefficient of the unit
in class \(\beta\) is \(d!n_\beta\) for
\(-K_M\cdot\beta=d\); balancing forces this degree for
any nonzero unit coefficient. Thus the descendant identity
in Corollary~\ref{cor:floer-descendants}, summed over the ordered
primitive inputs, gives
\[
     \epsilon(W^d)=d!\sum_{-K_M\cdot\beta=d} n_\beta
                       \qquad(d\ge2).
\]
The degree-zero term is \(1\) and the degree-one term is \(0\),
since \(W\) is a sum of nonzero theta labels. This is the
regularized quantum period. The argument uses the unit
coefficients only, so it does not require nondegeneracy of
the two-input pairing.
\end{proof}

\subsection{A de Rham computation on the Floer side}

\begin{example}[Smooth plane cubic]\label{ex:floer-cubic}
Let \(E\subset\PP^2\) be a smooth cubic, choose \(A=E\)
and \(\Div(\Omega)=-E\), and set \(V=H^1(E;\Q)\).
By \cite[Theorem~9.1]{DR} and Theorem~\ref{thm:all-affine},
\(\SH^*_\Omega(\PP^2\setminus E;\Q)\) is free over \(\Q[z]\)
on \(1,a(V),b(V(-1)),\Q c\), in degrees \(0,1,2,3\)
and initial contact weights \(0,1,0,1\), respectively.
Here \(z\) is a lift of the constant contact-one symbol and
multiplication by \(z\) raises contact weight by one.
In the orientations of \cite[Theorem~9.1]{DR}, the only
nonzero products between positive-degree coefficient
spaces, up to graded commutativity, are
\[
              a(u)b(v)=\left(\int_E u\smile v\right)c.
\]
The BV operator satisfies
\(\Delta(g(z)b(v))=g'(z)a(v)\) for \(g\in\Q[z]\) and vanishes
on the other free summands. Thus \(E_1\)-degeneration here
does not imply that the BV operator vanishes.
\end{example}

\appendix
\section{The incidence matrix of the equal-weight map}\label{app:direct-pss}

Two contact vectors can have the same weight.  Even after distinguishing
the vectors, it is not immediate that the incidence count from a
Morse complex to a Floer complex has full rank.  We give a direct
verification of the finite-level isomorphism of
\cite[(3.57), Theorem~4.30]{GP} for the data used here. We keep
the original symplectic weights and exhibit one regular cap in
each diagonal problem.  We use only the ordinary analytic and
orientation arguments in Sections~\ref{sec:cap-compact},
\ref{sec:cap-fredholm} and~\ref{sec:finite-caps}, not the
invertibility assertion of Lemma~\ref{lem:equal-weight}.

\providecommand{\R}{\mathbb R}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\Hess}{\operatorname{Hess}}
\providecommand{\Crit}{\operatorname{Crit}}
\providecommand{\dist}{\operatorname{dist}}
\providecommand{\AAc}{\mathcal A}

\subsection{Statement and strategy}
In this appendix $H=H_1$ is the first Hamiltonian of
Section~\ref{sec:cap-compact}. The second, used for the product,
does not enter this argument.

Let $X=M\setminus\bigcup_i D_i$ be as in Section~\ref{sec:cap-compact}, with
$[\omega]=\sum_i k_i[D_i]$ and $k_i$ positive integers.  Put
$w(v)=\sum_i k_i v_i$ and $I=I(v)=\supp(v)$ for a nonnegative vector.
Write $S_I$ for the bundle of positive normal rays to $D_I^\circ$
in the $I$ directions; $S_\varnothing=X$.  The PSS incidence problem
has negative end $x$, a single mark of multiplicity $v$, and
enhanced evaluation on the stable manifold of a critical point $c$
on $S_I$.  In cylindrical coordinates the mark is at $s=+\infty$
and its local coordinate is $z=\exp(-2\pi(s+it))$.  Thus the orbit
turns clockwise and its phase at $t=0$ corresponds to the positive
real ray at the mark.

\begin{theorem}[Finite logarithmic PSS]\label{app-pss:main}
Fix a slope $\lambda=N_\lambda+1/3$, with $N_\lambda$ a positive integer. With the
roundings sufficiently small and the perturbations chosen below, for
each $w\le N_\lambda$ the signed one-mark incidence map
\[
  \bigoplus_{w(v)=w} H^*(S_{I(v)};\Q)t^v
       \longrightarrow HF^*(H)_w
\]
is an isomorphism.  Here the right side is the cohomology of the
weight-$w$ subquotient, not the image of the stage in the abutment.
Use the usual even layer shifts when a volume form is given, and
parity otherwise. More precisely, for a sufficiently small
regularization of the split data with fixed $H$, the incidence
matrix in orientation-line bases is triangular in
Morse values within each winding vector and has diagonal entries
$\pm1$ over $\Z$.  This last assertion concerns only ordinary smooth
incidence problems, not any integral enhancement of the singular
transfer of Section~\ref{sec:cap-transfer}.
\end{theorem}

We construct one orbit $x_d$ for each Morse critical point $d$.
First we work with a split target structure, not necessarily contact
type on the outer shell.  An integral area estimate permits this for
the equal-weight problem.  At the reference data, any cap counted
from $c$ to $x_d$ has the same vector at both ends and satisfies
\[
                               f(d)\ge f(c).
\]
For $c=d$ a short smooth transition kills all nonconstant Fourier
modes of the unwrapped fibre solution. A translated linearized
argument gives the same conclusion for the Morse perturbation.
The remaining radial cap is unique and regular. Thus the diagonal
integer count is $\pm1$. Finally we return to regular contact-type
data by continuation.

\subsection{The end model}

\subsubsection*{Tubes and a fixed compatible structure}
Use the tubes of Lemma~\ref{lem:tame-snc}, with
$\rho_i=r_i^2$, angular coordinate $\varphi_i$ of period $2\pi$,
and connection $\alpha_i$.  At a multiple intersection the formulas
are
\[
 \omega=\pi^*\omega_{D_I}+\tfrac12\sum_{i\in I}d(\rho_i\alpha_i),
 \qquad
 \theta(\partial_{\varphi_i})=\rho_i/2-k_i/(2\pi).
\]
The remaining terms of the primitive, after subtracting
$\sum_{i\in I}(\rho_i/2-k_i/(2\pi))\alpha_i$, are basic: their
vertical contractions and those of their differential vanish.
In particular all normal rotations preserve the primitive.

Choose once and for all an $\omega$-compatible $J_*$ preserving
the horizontal and vertical splittings in the tubes and standard
in the vertical complex coordinates.  For clarity, first construct
a metric which in the tube of each intersection has the Euclidean
metrics on the fibres and the lift of a base metric on the horizontal
part. Proceed in decreasing order of depth: on the already prescribed
overlaps the compatible connections give precisely this description
with the remaining fibre metrics incorporated into the base metric.
Extend the base metric by a partition of unity relative to smaller
overlaps. Extend to the rest of $M$ and take the polar decomposition
with $\omega$. The desired splittings are orthogonal for both forms.
The horizontal complex structure may depend on the radii, but it
is uniformly tamed by the base form on smaller tubes, and the
construction is invariant under the normal rotations.

\subsubsection*{Rounded Hamiltonian}
Set $s_i=1-\pi\rho_i/k_i$.  Use the rounded coordinate $R$ of Section~\ref{sec:cap-compact},
given by
\[
      \sum_i q(2(1-s_i/R))=\varepsilon_3 .
\]
Here $2a=\varepsilon_2^2$ is the actual cutoff endpoint: $q(u)=0$
exactly for $u\ge 2a$ on the nonnegative axis, as specified just
before \cite[(2.32)]{GP}. The number $\varepsilon_1^2/2$ in
Section~\ref{sec:cap-compact} is an upper bound for $a$.
As $a$ tends to zero, take the level so small that throughout its
active part $q'<0$, $q''>0$ and $s_i/R=1-a+o(a)$.  This is
possible for the cutoffs of \cite[(2.32)]{GP}.  Take a smooth convex
$h=h(R)$ vanishing for $R\le1-\nu$, equal to $\lambda(R-1)$
for $R\ge1+\nu$, with $h''>0$ in between and $\nu=o(a)$.
For instance smooth the positive part by a symmetric compactly
supported mollifier positive in the interior of its support.
Use $h$ also for its extension to $M$.

The angular velocities in the bending region are
$2\partial_{\rho_i}h=-2\pi h'R_i/k_i$ with
$R_i=\partial R/\partial s_i$.  Thus the nonzero turns of an orbit
in $X$ are clockwise integers $v_i$. As in Section~\ref{sec:cap-compact},
$\sum s_iR_i=R$, $R_i\ge0$. In the linear exterior $\sum R_i=1+O(a)$,
so there is no such orbit there for small $a$, and in the bend
$w(v)\le N_\lambda$.  An orbit contained in the divisor has integral turns
in its nonvanishing active coordinates, of total weight at most $N_\lambda$.

\begin{lemma}\label{app-pss:orbit}
For every $v\ne0$ of weight at most $N_\lambda$ with $D_I^\circ\ne\varnothing$,
the orbit family $F_v$ has fixed radii $\rho_i^*$, $i\in I$, and
is the restriction of $S_I$ obtained by cutting off corners of
$D_I^\circ$. On its interior, after undoing the turns, the Hamiltonian
\[
                     G=h+\pi\sum_{i\in I}v_i\rho_i
\]
has a strict nondegenerate minimum in the radial directions and
is constant along the other directions. The weight-zero family $F_0$
is the closed inner region on which $h=0$.
\end{lemma}
\begin{proof}
Write $y_i=s_i/R$. On the active face the equations
$h' R_i=k_i v_i$ prescribe the ratios of
$-q'(2(1-y_i))$.  To obtain the $y_i$, set these quantities equal
to $b k_i v_i$ and increase $b$ from zero. Each corresponding
$q(2(1-y_i))$ increases strictly until the desired sum is reached.
Indeed once the first individual value reaches $\varepsilon_3$ the
sum is already at least $\varepsilon_3$.  Then Euler's identity gives
$h'=\sum_i k_i v_i y_i$, strictly between zero and $\lambda$,
determining $R$. The inactive inequalities are
$s_j/R\le1-a$.  They cut off precisely the indicated corners;
for the finite set of vectors the cuts miss fixed compact cores
when $a$ is small.

On the active coordinates the level has positive second fundamental
form, as the defining function has a positive diagonal Hessian.
Equivalently, on the tangent kernel of $dR$, the Hessian of $R$
is a positive multiple of that quadratic form, by implicit
differentiation. The radial vector spans the nullspace of
$\Hess R$ by homogeneity. Hence $h''\,dR^2+h'\Hess R$ is positive
definite there, as is its transform under the affine change from
$s_i$ to $\rho_i$. The critical equations for $G$ are exactly the
turn equations.
\end{proof}

\subsubsection*{The perturbation}
Use the compact corner obtained by adjoining normal rays in the
missing directions, as in \cite[Section~3.2]{GP}. On its interior
$S_I$ choose a Morse function $f_v$ with distinct critical values,
equal near the missing faces to a sum of cut-off functions
$-\log r_j$, $j\notin I$. We first perturb on the compact core.
Take a compact sublevel $K_v$ above all critical values by at least
two, containing also the full phase saturation of the region where
the function depends on the phases. Elsewhere it is independent of
the phases, so this sublevel is itself saturated under the normal
torus action.

To obtain smooth functions on the compact corner, replace each
logarithmic profile sufficiently far out by a smooth strictly
decreasing function of $r_j$ up to $r_j=0$, agreeing with the
original profile before the replacement region. This is possible
by extending the negative derivative to a negative constant near
zero and integrating. Take the change so far out that the whole
region remains above the defining level of $K_v$. Continue to denote these functions by
$f_v$. Their derivatives in every sufficiently small positive
$\rho_j$ are strictly negative. Choose metrics with orthogonal
product collars, standard critical charts and Morse--Smale data
on the compact core.  The negative gradient points inward on
all sufficiently small truncations. In particular every forward
trajectory stays in a compact part of the interior, and the Morse
complex computes ordinary cohomology. Use the same convention for
$v=0$. Fix one such function and metric for each support $I$,
using them for every $v$ with that support at every slope.
Only the inward and Morse--Smale conditions are needed, not
radial invariance of the stable cells.

For $v\ne0$, radial distance to the active origin stays positive on
$F_v$ for a fixed rounding; the lifted phase functions below need
only be smooth there, not at a collapsed normal circle.
For a fixed small rounding choose pairwise disjoint isolating
neighbourhoods $U_v$ of $F_v$ in $X$. Lift $f_v$ to $U_v$ independently
of the active radii and use a cutoff $\psi_v$ equal to one on a
neighbourhood of $F_v$, supported in $U_v$, with $0\le\psi_v\le1$.
It can be taken to depend only on active radii over a neighbourhood
of $K_v$: over this compact set all inactive divisors are bounded
away, and the active radii are fixed on $F_v$. For $v=0$ we take
$\psi_0=1$ over a neighbourhood of $K_0$.  Denote by $g_t^v$ the
rotation by $2\pi v_i t$ in each active coordinate and put
\[
  p_v(t,x)=\psi_v(x) f_v(g_t^v x),\qquad
  H=h+\tau\big(\sum_v p_v+p_D\big).
\]
Here the cutoffs are invariant under the active rotations. $p_D$
is supported in a small neighbourhood of $D$ disjoint from all $U_v$,
with divisor-preserving flow. Allow $p_D$ to depend on $\tau$,
with bounded smooth norms as $\tau\to0$. Choose the perturbation there as in
Section~\ref{sec:cap-compact}, so that the actual perturbation $\tau p_D$ is $O(\tau)$ in all required norms.
Thus one first fixes $\lambda$ and chooses $a$ sufficiently small
for this finite list of orbit families and the confinement argument
below. After fixing $a$ choose the short transition duration $b>0$
in the Fourier estimate; only then take $\tau>0$ sufficiently small.
The bounds on the perturbing functions need not be uniform in $a$.
The Hamiltonian end, including this one value of $\tau$, is common
to all vectors at the given slope.
The normal nonresonance argument there prevents any additional
orbits in $X$ near $D$.

\begin{lemma}\label{app-pss:crit}
For sufficiently small $\tau>0$ the orbits in $X$ are exactly
$x_d(t)=(g_t^v)^{-1}d$ at radii $\rho^*$ for
$d\in\Crit(f_v)$, and they are nondegenerate. Their actions are
\[
  \AAc_H(x_d)=A_v+\tau f_v(d),\qquad
       A_v=G(\rho^*)-w(v).
\]
For $v=0$ put $A_0=0$ and omit the normal variables.
\end{lemma}
\begin{proof}
Every possible new orbit limits to one of the compact unperturbed
families. Near $F_v$, undo the turns by $y(t)=g_t^v x(t)$; the
resulting Hamiltonian is $G+\tau f_v$. For a loop near a corner
of $F_v$, some inactive $j$ has small radius and
$\partial_{\rho_j} f_v<0$.  In that tube
\[
       \alpha_j(\dot y)=2\partial_{\rho_j}(h+\tau f_v)
                         \le -c\tau .
\]
Here and in this argument $c>0$ may depend on the fixed rounding.
The limiting loop is constant in the rotating frame. Its nearby
loops have zero $j$-th winding.  In a product chart including all
the small coordinates at the limiting point, the projected base
velocity is $O(\tau)$, since $G$ rotates only the small coordinates.
The connection term thus has integral $O(\tau^2)$ around a closed
loop, by subtracting the constant coefficient at the starting point.
This is a contradiction. For a boundary point of $F_0$ use any
active coordinate of its rounded level in this same argument.

In the interior no nonconstant one-periodic orbits can converge to
a constant point of $F_v$ in the rotating frame. Otherwise divide
their velocities by their $L^2$ norms in a fixed chart. The
variational equation gives convergence along a subsequence to a
periodic solution of $\dot z=dX_G z$ at that point, of norm one
and mean zero. The matrix is nilpotent, mapping radial displacements
to angular ones, so every periodic solution is constant. The remaining
constant orbits are exactly the stated critical points by
Lemma~\ref{app-pss:orbit}. The Hessian is nonsingular, and the eigenvalues
of the infinitesimal Hamiltonian flow tend to zero by the same
nilpotence, proving nondegeneracy. Finally, undoing the turns changes
the action by $-w(v)$ by the vertical formula for $\theta$.
\end{proof}

\subsection{Control without a contact shell at equal weight}

We next compare data with different end structures but with the same
Hamiltonian $H$. Even without the contact condition use compatible
structures on the cylindrical ends. All structures, end variations
and interpolations preserve every divisor
tangent space, and all Hamiltonian vector fields are tangent on the
divisors. In a cap take $K=H_s\,dt$, with
$H_s=\gamma(s)h+O(\tau)$, $\gamma$ decreasing from one to zero.
Require that the integrated positive curvature error is $O(\tau)$,
also on unions of disjoint subregions. This holds for the cutoffs
below since the perturbations have bounded total variation in $s$.
The cap has the fixed $H$ on its negative end, is unperturbed at
the mark and has contact vector $v$.  Our action and energy
conventions are those of Section~\ref{sec:cap-compact}:
\[
    \AAc_H(x)=-\int_x\theta+\int H(t,x)\,dt,\qquad
    E_{\rm top}=\int(u^*\omega-d(u^*K)).
\]
For an orbit $x$ of weight $w=w(v)$,
\[
   E_{\rm top}=w+\AAc_H(x)=wa+o(a)+O_a(\tau),\qquad
   E_{\rm geom}\le E_{\rm top}+O_a(\tau).
\]
Indeed $\pi\rho_i^*=k_i(a+o(a))$ and $h(\rho^*)=o(a)$.
On a strip with both ends of weight $w$ the difference of the
actions is $o(a)+O_a(\tau)$; this includes variations of $J$
with no change of Hamiltonian.

\begin{lemma}\label{app-pss:nobreak}
For these equal-weight problems one may use smooth compatible end
structures without the contact condition. A sequence with
$\tau\to0$ cannot have a slice going down the negative cap end
converging smoothly to a divisorial orbit of $h$.  The analogous statement
holds for the strips. For small fixed $\tau$ no breaking through
a divisorial orbit can occur. No sphere bubbles occur.
\end{lemma}
\begin{proof}
Every nonconstant sphere has area at least one, by integrality and
tameness. Choose $a$, then $\tau$, so the total geometric energy
is smaller than one.  Consider a loop approaching a divisorial
periodic orbit $y$ on the constant Hamiltonian part of the end.
The same reasoning applies to a sequence of slices with unperturbed
limit $y$, provided $\gamma=1$ on those slices.  The part from
this slice to the mark has topological energy, modulo an integer,
\[
                   F_y+h(y)+o_\tau(1),
\]
where $F_y\ge0$ is the area of the normal fibre discs with boundary
$-y$. Indeed the slice is the negative boundary of that part,
so the clockwise turns of the nonvanishing coordinates give
positively oriented discs. A short annulus to a convergent loop
changes this formula by a quantity tending to zero. Two fillings
differ by an integral period. For a fixed $a$, perturbed divisorial
orbits converge along subsequences to such orbits as $\tau\to0$.
There are uniform bounds
\[
    0\le F_y\le N_\lambda a+o(a),\qquad h(y)=\lambda a+o(a).
\]
The first follows from the turn bound and the active radii,
and the second from $R=(1-a+o(a))^{-1}$ on $D$.
The energy of this part is between $-O_a(\tau)$ and
$wa+o(a)+O_a(\tau)$, since every omitted part is bounded
below by minus the curvature error.  Thus the integer must be
zero (first take all quantities below $1/4$ in absolute value),
and $\lambda>w$ gives a contradiction for the chosen small $a$. For a strip with positive end $x_e$ subtract also
$F_{x_e}+\int H(x_e)=wa+o(a)+O_a(\tau)$, using
the same normal discs.  Here the total available energy is
$o(a)+O_a(\tau)$, giving the same contradiction.

In a putative broken limit apply the calculation first on slices
of the original maps converging to the bad orbit.  In the absence
of such a break every principal component has an end in $X$.
Positivity on normal lines rules out new contacts on the strips.
For caps the prescribed orders are fixed on a small circle at the
mark; no other contact appears by the same positivity.  Finally
the integral action gaps exclude changes of weight in equal-weight
breakings.
\end{proof}

\subsubsection*{Distinguishing vectors of equal weight}

For the split reference data we also need the following stronger
observation. Choose fixed cutoffs $\chi_i(r_i)$ equal to one near
$D_i$ and supported in the tubes, independent of the rounding.
Set
\[
  \xi_i=-\chi_i\alpha_i/(2\pi),\qquad \eta_i=d\xi_i,\qquad
  B_i(y)=\int_y\xi_i
\]
for a loop $y$ in $X$. The forms $\eta_i$ extend smoothly across
the divisors and $\iota_{X_h}\eta_i=0$: on every active coordinate
the corresponding cutoff is one and other active rotations are
annihilated by compatibility of the connections.  Write $C\ge1$
for a common bound for their norms in the fixed metric
$g_*=\omega(\cdot,J_*\cdot)$.

\begin{lemma}[Angular gap]\label{app-pss:ang}
On the reference cap or strip with $J_*$, energy below $1/(8C)$
prevents a change in any of the integer winding labels. More
precisely, starting at an orbit $x_d$ of vector $v$, every slice
has $|B_i-v_i|<3/4$ if $\tau$ is small enough.
\end{lemma}
\begin{proof}
For fixed $h$ there is $c>0$ such that
\[
 \dist(B_i(y),\Z)\ge1/4,\quad 0\le b\le1
        \quad\Longrightarrow\quad
      \|\dot y-bX_h(y)\|_{L^2}\ge c .
\]
Otherwise a sequence of loops has bounded $W^{1,2}$ norm and a
uniformly convergent subsequence. The differential equation with
error tending to zero gives strong $W^{1,2}$ convergence to a
periodic orbit of some $b X_h$.  If the limiting orbit avoids
$D_i$ the integral tends to an integer, since there is a turn
only where $\chi_i=1$. If it lies in $D_i$, use a product chart
over its fixed base point including the other active directions.
The integral of $-d\varphi_i/(2\pi)$ on every approximating loop
is an integer and the remaining base integral tends to zero.
Both cases contradict the assumed gap.

Decrease $\tau$ so that the perturbing vector field has $L^2$
norm below $c/2$ on every circle. Write $e(s)=\int|\partial_su|^2
dt$. On the gap the equation gives $\sqrt{e(s)}\ge c/2$ and
\[
 \left|\frac{d}{ds}B_i(u(s,\cdot))\right|
   =\left|\int\eta_i(\partial_su,\partial_tu)\,dt\right|
   \le C\sqrt{e(s)}\big(\sqrt{e(s)}+c/2\big)\le 2Ce(s).
\]
Crossing $[k+1/4,k+3/4]$ therefore costs at least $1/(4C)$.
At the negative end $B_i=v_i$, which proves the assertion.
At a mark of multiplicity $v_i'$ the limiting integral is $v_i'$
by the clockwise coordinate convention. Thus the endpoints must
have the same vector.
\end{proof}

\subsection{Triangularity}\label{app-pss:triangulation}

Fix $v$ and a small $b>0$. Use $J_*$, and on the cap choose
\[
 H_s=\gamma_b(s)h+
    \tau\chi(s)p_v+
    \tau\chi_\tau(s)\big(\sum_{v'\ne v} p_{v'}+p_D\big).
\]
Here $\gamma_b$ decreases from one to zero on $[0,b]$,
$\chi$ does so on $[-2,-1]$ and $\chi_\tau$ on
$[-1/\tau,1-1/\tau]$. The last cutoff makes the data
rotation-invariant on the part of the target used below, without
altering the fixed end.  In each compactness argument with
$\tau\to0$, $b$ is fixed.  We choose $b$ small only for the
regularity calculation and specify the order of choices below.

\subsubsection*{The negative end}
Consider caps $u_n$ with end $x_d$ and $\tau_n\to0$.
The input at the mark can for now be unconstrained except for
its contact vector $v$.  The energy and all local coefficients
are bounded, with no bubbling, so there is smooth local
convergence along a subsequence to an unperturbed cap $u_0$,
initially without a specified limit at its negative end.

\begin{lemma}\label{app-pss:plateau}
For any $s_n\to-\infty$, a subsequence of the translates
$u_n(s_n+\cdot,\cdot)$ converges on compact sets to an
$s$-independent orbit in $F_v$. The energy before $s_n$ tends
to zero. Every such limiting orbit, written as a point $y$ in
the rotating frame, satisfies $f_v(y)\le f_v(d)$.
\end{lemma}
\begin{proof}
A translated limit is a finite-energy Floer cylinder for $h$.
At either end every sequence of translates tending to that end
has a subsequence converging locally to an $s$-independent orbit:
the energy of each fixed subcylinder tends to zero and there
are uniform local elliptic estimates.  By a diagonal subsequence
these are also limits of slices of the original caps tending to
their negative ends. Lemma~\ref{app-pss:nobreak} excludes divisorial
orbits; Lemma~\ref{app-pss:ang} makes the other limits belong to $F_v$.
A translated cylinder cannot be contained in a divisor and has
no intersection with one, by positivity and convergence from
within $X$. The action of both limiting sequences is $A_v$.
Exactness on $X$ now gives zero energy. The energy of $u_n$
before $s_n$ tends to zero by the same action calculation, with
an $O_a(\tau_n)$ curvature error.  The unshifted limit also
avoids all divisors away from the mark by applying the translated
assertion along a diagonal sequence on its negative end and then
positivity. On a small circle around the mark, the normal winding
numbers of this limit equal the prescribed ones. This proves
preservation of the exact orders and of the leading coefficients
under local smooth convergence.

It remains to exclude drift to a higher Morse value along an
arbitrarily long end. Write $y(s,t)=g_t^v u_n(s,t)$ and
$\bar f(s)=\int f_v(y(s,t))\,dt$, using the lift from $S_I$.
All the slices for $s\le s_n$ are uniformly close to $F_v$ in
the rotating frame, by applying the first assertion to any
contrary sequence of slices.  On this part the cutoff of $p_v$
is one, other perturbations vanish, and the equation is the
autonomous one for $G+\tau_n f_v$.  Let
$E(s)=\int_{-\infty}^s e(r)\,dr$. The action identity gives
\[
 E(s)=G(\rho^*)-\int G(y)\,dt+
       \int_y\theta + \tau_n(f_v(d)-\bar f(s)).
\]
For $v=0$ the terms involving $G$ are zero in the interior.

On the band $f_v(d)+\sigma/2\le\bar f\le f_v(d)+\sigma$,
where $0<\sigma<1$, the nearby orbits lie over the fixed compact
core, so all inactive coordinates are away from their cuts.
Here $G\ge G(\rho^*)$ and
\begin{equation}\label{app-pss:speed}
 \|\partial_t y\|_2\le C_a\big(\sqrt{e(s)}+\tau_n\big),
 \qquad
 \left|\int_y\theta\right|\le C_a\big(e(s)+\tau_n^2\big).
\end{equation}
For the first inequality note that $X_G$ rotates the normal
variables without changing their radii, giving the same estimate
first for $\partial_t\rho$. The angular velocities of $X_G$ are
functions of $\rho$ alone, with bounded derivatives for fixed
rounding. Their averages are $O_a(\sqrt e+\tau_n)$ by integrating
the angle equations in a fixed chart: the nearby rotating-frame
loops have zero winding. Their oscillations are bounded by the
same estimate for $\partial_t\rho$. This proves the first inequality
for all coordinates. For the second, subtract the constant term of
the primitive in each chart and use the square of the loop length.

It follows on this band that
\[
             E(s)+\tfrac14\sigma\tau_n\le C_a e(s),
       \qquad |\bar f'(s)|\le C_a\sqrt{e(s)}
\]
for large $n$. On any crossing of the band the variation is thus
at most
\[
     C_a'\int\frac{E'(s)}{\sqrt{E(s)+\sigma\tau_n/4}}\,ds
                 \le 2C_a'\sqrt{E(s_n)+\sigma\tau_n/4}
                       \ \longrightarrow\ 0 .
\]
This precludes the first crossing from $\bar f(-\infty)=f_v(d)$.
As $\sigma$ may be taken arbitrarily small the asserted inequality
follows.
\end{proof}

\begin{lemma}\label{app-pss:limit}
The negative end of $u_0$ converges to a single orbit $y_*$ over
the compact core with $f_v(y_*)\le f_v(d)$.
\end{lemma}
\begin{proof}
All subsequential limits of slices at that end satisfy the preceding
lemma, by a diagonal subsequence. In particular $u_0$ avoids the
divisors there and hence off the mark by positivity. On a sufficiently
negative tail the estimate \eqref{app-pss:speed} applies with $\tau=0$.
Consequently $E(s)\le C_a E'(s)$ by the action identity with
initial action $A_v$. Integrating as in the preceding proof shows
$\int_{-\infty}^{s_0}\sqrt{e(s)}\,ds<\infty$ (the zero-energy
part contributes nothing).  This gives convergence in the $L^2$
metric of loops, and the local compactness already proved upgrades
it to smooth convergence.
\end{proof}

\subsubsection*{Where the limiting cap goes}
Here the rounding can be made uniformly small for all $b$; only
the previous convergence with $\tau\to0$ was for fixed $b$.

\begin{lemma}\label{app-pss:confine}
For all small $a$, every unperturbed cap obtained above lies in a
product tube over the compact interior of $D_I^\circ$. Its projection
to $D_I$ is constant and its enhanced evaluation is the point $y_*$
of Lemma~\ref{app-pss:limit}, with its phases unchanged.
\end{lemma}
\begin{proof}
Suppose $a$ tends to zero and include the negative limiting orbit
in the image of each cap. These compact connected sets have a
Hausdorff convergent subsequence with connected limit $L$. The
negative orbits converge after passage to a subsequence to a single
point $p$ of the fixed compact core in $D_I^\circ$, viewed in
$M$; for $I=\varnothing$ this means $p\in X$.

If $L\ne\{p\}$ choose $q\in L\setminus\{p\}$ of minimum depth,
that is, lying on the fewest components of $D$. Let $J$ be the
set of these components. Choose a product chart about $q$ with
closure avoiding $p$ and all the other divisors. Use the fixed tubes and take the
forbidden normal boundary strictly inside this chart. By minimality
the part of $L$ in this chart lies in the zero section $D_J$.
Thus over a smaller closed base ball the images cannot meet
a fixed small normal boundary for large indices, since that
boundary is compact and disjoint from $L$. They also cannot have
a negative asymptote here. Their projections to $D_J$ pass through
a still smaller ball, with boundary only over the outer base sphere.
For $J=\varnothing$ this projection is the identity. If $D_J$
is zero-dimensional then $q$ would be an isolated point of $L$,
which is impossible.

In this region $X_h$ is vertical once $a$ is small. Therefore for
the projection $u'$ the equation and the fixed compatible structure
give
\[
  u'^*\omega_{D_J}\ge c|du'|^2\,ds\,dt,\qquad
  \int u'^*\omega_{D_J}\le C E_{\rm geom}(u_0),
\]
with uniform constants in that chart. The projected horizontal
complex structure need not be independent of the vertical variable.
For completeness, a surface satisfying the first inequality and
passing through a point inside the smaller ball has area bounded
below independently of the surface. In a coordinate ball centred
there let $A(r)$ be its symplectic area over the radius-$r$ ball,
and $L(r)$ the length with multiplicity of the image of the
preimage boundary. There is no domain boundary over this ball.
For regular $r$, Stokes and the local primitive give $A(r)\le C L(r)^2$
by subtracting constant terms separately on the boundary loops.
Coarea gives $A'(r)\ge cL(r)$ since the norm of the derivative
of the radial function is at most $|du'|$. There is positive
area at every small radius: the component through the point must
leave the ball, since it is relatively compact and cannot have
a boundary elsewhere. Thus $(\sqrt A)'\ge c'>0$ almost everywhere;
monotonicity integrates this inequality. The available radius has
a uniform positive lower bound. This contradicts energy tending
to zero.

We have proved $L=\{p\}$. In particular, uniformly for the caps in
question and sufficiently small $a$, their images lie in a product
chart with base in a coordinate ball away from all inactive divisors.
The projection to $D_I$ satisfies the same area inequality and
has zero total area: its mark is removable and the limiting orbit
projects to a point, so Stokes for a base primitive gives zero.
It is constant.

In a fixed fibre write the rotated coordinates as
$e^{\ell_i+\mathrm i q_i}=e^{2\pi\mathrm i v_i t}u_i(s,t)$
using the normal complex coordinate. They are nonzero for finite
$s$. Each $q_i$ has a periodic real lift since the winding at the
negative end has been removed. The vertical structure is standard
and the Hamiltonian is angular, so
\[
                         \partial_s q_i=-\partial_t\ell_i .
\]
The mean phase is constant. At the two ends these phases converge
to the phase of $y_*$ and that of the leading normal coefficient
on the prescribed ray. This proves equality of the enhanced
evaluations. For $v=0$ the projection argument already proves
constancy.
\end{proof}

\begin{proposition}[Triangularity]\label{app-pss:tri}
With $a$ sufficiently small, and then $b$ fixed and $\tau$
sufficiently small, a reference cap with end $x_d$ and incidence in
$W^s(c)$ has $f_v(d)\ge f_v(c)$. For $d=c$ the unperturbed limit
has enhanced evaluation $d$. Moreover the whole images of these
diagonal caps lie in the interior tubes over a neighbourhood of
$K_v$, and their sufficiently negative parts $s\le-1/\tau+1$
are in the neighbourhood of $F_v$ where the other perturbations
vanish.
\end{proposition}
\begin{proof}
The limit evaluation in Lemma~\ref{app-pss:confine} satisfies
$f_v(y_*)\le f_v(d)$, whereas the stable manifold and its closure
give $f_v(y_*)\ge f_v(c)$. The evaluation converges by smooth
convergence at the mark and preservation of its exact orders.
If equality holds with $d=c$, $y_*$ must be the critical point $d$:
at a noncritical point a finite forward gradient flow would strictly
lower the value, contradicting the same inequality on the closure.
For the image assertion, points at bounded $s$ or near the mark
are controlled by smooth local convergence on the capped domain
and Lemma~\ref{app-pss:confine}; any other contrary sequence has
$s_n\to-\infty$ and is controlled by Lemma~\ref{app-pss:plateau}. The same
lemma gives the last assertion. All choices can be made for the
finite set of critical points and vectors at once.
\end{proof}

\smallskip\noindent\emph{Choice of perturbation over the interior.}
In the proof below we use the whole circle of normal rotations
$g_t^v$ wherever the diagonal caps lie. In the compact interior
over $K_v$ the relevant tube may be taken to contain all normal
phases. Over this compact set, for $s\le -1/\tau+1$ the caps
are near $F_v$, with the active radii close to $\rho^*$.
The other cutoff terms are absent on an invariant neighbourhood
of these portions: the radii of two different families supported
on $I$ are different, and additional active indices cannot occur
over this compact core. Families with a missing active index are
excluded by their incompatible radial inequalities and disjointness
of the compact orbit sets. One can first take the rotation-saturated
neighbourhood of the compact part of $F_v$ and then shrink the
supports of all the other perturbations.  For later $s$ the other
terms are zero by their common cutoff.  Thus along every diagonal
cap and its rotations the formula is simply
$\gamma_b h+\tau\chi p_v$.

\subsection{Eliminating oscillation on a short interval}

\subsubsection*{A Fourier estimate}
Write $y_m(s)$ for the coefficient of $e^{2\pi\mathrm i mt}$
in a complex vector-valued loop $y(s,t)$.  The following observation
is the reason for using the particular smooth cutoff above.

\begin{lemma}\label{app-pss:fourier}
Suppose the smooth function $w$ has zero mean in $t$ and
\[
  \partial_s w+\mathrm i\partial_t w=F,\qquad
  \|F(s,\cdot)\|_2\le C_a\|w(s,\cdot)\|_2,\qquad 0\le s\le b .
\]
If $w_m(b)=0$ for $m>0$ and
\[
     \sum_{m<0}|m|\,|w_m(0)|^2
             \ \le\ \sum_{m>0}m\,|w_m(0)|^2 ,
\]
then $w=0$ for sufficiently small $b$, depending only on $C_a$.
\end{lemma}
\begin{proof}
For $m>0$, integrate $w_m'-2\pi m w_m=F_m$ backwards from $b$.
Cauchy--Schwarz gives
\[
      m |w_m(s)|^2\le (4\pi)^{-1}
                  \int_s^b |F_m(\sigma)|^2\,d\sigma.
\]
For $m<0$ integrate forwards from zero to get
\[
    |m|\,|w_m(s)|^2 \le 2|m|\,|w_m(0)|^2+
             (2\pi)^{-1}\int_0^s |F_m(\sigma)|^2\,d\sigma.
\]
Sum, using the hypothesis at zero and the first estimate there.
In particular
\[
   \sup_s\|w(s,\cdot)\|_2^2\le
       2\int_0^b\|F(s,\cdot)\|_2^2 ds
       \le 2b C_a^2\sup_s\|w(s,\cdot)\|_2^2 .
\]
\end{proof}

\subsubsection*{The unperturbed diagonal cap}
By Lemma~\ref{app-pss:confine} a limit of diagonal caps as $\tau\to0$
lies in one fibre and has limiting orbit $d$ in the rotating frame.
We work in complex Cartesian coordinates in that fibre and write
\[
       K=\pi\sum_{i\in I}v_i|y_i|^2,\qquad
       G_s=\gamma_b(s) h+K,\qquad
       \vartheta=\tfrac12\sum_i |y_i|^2\,d\arg y_i .
\]
Here $K$ denotes a function, not a perturbation one-form.
The Euclidean equation for $y=g_t^v u$ is
\begin{equation}\label{app-pss:vertical}
        \partial_s y+\mathrm i\partial_t y=-\nabla G_s(y).
\end{equation}
Over the chosen compact base, $G=h+K\ge G(\rho^*)$ on a whole
small polydisc in the fibre, not just close to the orbit.
Indeed $h$ is convex as a function of $\rho$ on that box.
In the region where $h'>0$, the level Hessian calculation in
Lemma~\ref{app-pss:orbit} gives a positive semidefinite Hessian also
with inactive directions, since all nonzero terms have $q''>0$.
Elsewhere $h$ is zero, with smooth matching.  The inactive base
coordinates stay outside all cuts throughout the box.
The normal polydisc here can be fixed in advance over the compact
core, and confinement gives containment in it by decreasing $a$.

The energy on $(-\infty,0]$ in the rotating frame therefore satisfies
\[
    0\le E_- =
    G(\rho^*)-\int_0^1 G(y(0,t))\,dt+\int_{y(0)}\vartheta
                \le\int_{y(0)}\vartheta
                =\pi\sum_m m\,|y_m(0)|^2 .
\]
At $s\ge b$ the original $u_i$ is holomorphic with a zero of
order $v_i$ at the mark. Thus $y_i=e^{2\pi\mathrm i v_i t}u_i$
has no positive Fourier modes there. On $[0,b]$ take
$w=y-\int_0^1y\,dt$. Subtracting the mean in \eqref{app-pss:vertical}
gives precisely the estimate of Lemma~\ref{app-pss:fourier}, since
$\nabla G_s$ is uniformly Lipschitz on the box for fixed $a$,
independently of $b$. Indeed the mean-zero projection is a
contraction and annihilates the value of the gradient at the mean.
The lemma gives $w=0$ on $[0,b]$ for sufficiently small $b$.
Then $E_-=0$, and on $[b,\infty)$ the holomorphic expansion has
only its leading term. Hence the cap is constant in $t$ in
the rotating frame. For $v=0$ constancy already followed from
Lemma~\ref{app-pss:confine}.

It follows that the unperturbed diagonal limit is the radial
solution $y^*(s)$, equal to $d$ at radii $\rho^*$ for $s\le0$.
Solve the smooth radial initial value problem through $[0,b]$.
For small $b$ the radii stay positive and in the active tube,
and for $s\ge b$ the radii $r_i$ are positive constants times
$e^{-2\pi v_i s}$. This also constructs the solution without
taking a limit.

\subsubsection*{Bounded Jacobi fields}
Use the norm on tangent vectors $\eta$ over the compact interior
tube given by
\[
 |\eta|_{\log}^2=|d\pi_I\eta|^2+
    \sum_{i\in I}\big(|d\log r_i(\eta)|^2+|\alpha_i(\eta)|^2\big) .
\]
For $I=\varnothing$ this is a fixed ordinary norm. In any fixed
local frame it is uniformly equivalent to the norm in base,
log-radius and angle coordinates, including when a radius tends
to zero.

\begin{lemma}\label{app-pss:jacobi}
For sufficiently small $b>0$, a Jacobi field along $y^*$ which
is bounded in the above norm on the whole cylinder and has zero
mean in the rotating coordinates vanishes.
\end{lemma}
\begin{proof}
Trivialize at the base point with zero connection coefficients
there. The horizontal equation is
$\partial_sY+J_B(s)\partial_t Y=0$; its complex structure is
uniformly tamed by the base form. The vertical field is a function
of the radii alone, and $J_*$ acts by the same standard matrix
on vertical coordinates throughout the chart. Thus derivatives of
$J_*$ acting on the vertical velocity vanish, and the linearizations
do not couple in this frame.

The horizontal nonzero modes vanish by the area identity on the
base tangent space. Here are details accounting for both infinite
ends. Consider one real sine-cosine pair at a time; the coefficients
depend only on $s$. The matrices tend at either end to constant
matrices, whose exponents on a pair of frequency $m\ne0$ are
$\pm 2\pi|m|$. A bounded solution tends to zero at either end:
otherwise translates converge on compact intervals to a nonzero
bounded solution on the whole line for the constant limiting matrix,
which is impossible. The boundary integrals of a linear primitive
of the base form therefore tend to zero. Tameness forces the
mode to vanish.

In vertical Cartesian coordinates the equation for the variation is
\[
           \partial_s\eta+\mathrm i\partial_t\eta
                        =-(\Hess_{\R} G_s)(y^*)\eta .
\]
Vanishing of the mean is equivalent in Cartesian and in log
coordinates since the reference solution is independent of $t$.
For $s\le0$ the Cartesian Hessian at $d$ is positive semidefinite,
positive in the radial directions and zero on angular directions.
On a nonzero real Fourier pair the constant-coefficient evolution
has no zero exponent: its generator is self-adjoint over the reals
and a stationary mode would solve the linearized Hamiltonian
equation with nilpotent matrix at the critical orbit. Such a
periodic solution must be constant. Consequently a bounded
nonzero mode decays at the negative end. The linear energy
identity there gives, for the pair,
\[
 0\le E_-^{\rm lin}
   =\int_{\eta(0)}\vartheta
      -\tfrac12\int_0^1 \Hess_{\R}G(d)[\eta(0,t),\eta(0,t)]\,dt
   \le \int_{\eta(0)}\vartheta.
\]
At the positive end $e^{2\pi v_i s}\eta_i$ is bounded and satisfies
the ordinary holomorphic equation, so $\eta_i$ has no positive
modes. On $[0,b]$ the real Hessian is bounded independently of
$b$ for fixed $a$. Apply Lemma~\ref{app-pss:fourier} to each real pair
(the real Hessian can couple opposite frequencies). Each pair
vanishes on the transition, hence everywhere by the linear
ordinary differential equation. This proves the lemma.
\end{proof}

\subsection{Uniqueness after the Morse perturbation}

\begin{lemma}\label{app-pss:translate}
For fixed sufficiently small $a$, then fixed sufficiently small
$b>0$, all diagonal reference caps for sufficiently small $\tau>0$
are independent of $t$ in the rotating frame. Moreover the
linearization at the radial solution has no nonzero Fourier
modes in its kernel.
\end{lemma}
\begin{proof}
Suppose $\tau_n\to0$ contradicts either conclusion. For the
first, write $\eta_n=\partial_t y_n$. In the interior tube the
rotating-frame equation is autonomous in $t$, with Hamiltonian
\[
           G_s+\tau_n\chi(s)\psi_v f_v .
\]
This holds on an open neighbourhood of the graphs by the last
paragraph of Section~\ref{app-pss:triangulation}. Thus $\eta_n$ solves the linearized
equation. For the second conclusion, project a putative kernel
element to the nonzero modes along the radial solution; these
again solve the linearized equation since that solution is
independent of $t$. The radial solution just constructed solves
the perturbed equation too: until $s=-1$ it stays over the
critical point and $\psi_v=1$, and the perturbation vanishes
after that. We only need the equation for the projected fields,
not a transversality assertion on nonsymmetric curves.

In both cases the nonzero field has a finite positive supremum
in the log norm. At the negative end this follows from ordinary
asymptotics for the nondegenerate orbit for each fixed $\tau_n$.
At the mark use the exact-order expansions in a smooth normal frame
\[
  u_i(z)=a_i z^{v_i}+O(|z|^{v_i+1}),\qquad a_i\ne0 .
\]
Their derivatives have the corresponding Taylor bounds. For
variations along the radial solution the linearized normal equation
at the mark is holomorphic in the chosen frame, with the first
$v_i$ coefficients zero. Thus dividing the variation by the
nonzero normal coordinate gives a bounded function. The positive
end assertion follows also for $\partial_t y_n$ by undoing the
turns in the displayed expansion.

Normalize the fields by their suprema and translate a point
where their norm is at least $1/2$ to a bounded $s$-level. We
explain the three possible limits.

\begin{enumerate}
\item For bounded translations the caps converge on compact
subcylinders to $y^*$ by the preceding section, after taking
a subsequence.

\item For translations towards $-\infty$, Lemma~\ref{app-pss:plateau}
gives convergence on compact subcylinders to a constant point
of $F_v$ in the rotating frame, over the compact interior.
It need not be the point $d$.

\item For translations towards $+\infty$ the expansions at the
mark are uniform, with nonzero limiting leading coefficients,
by the local smooth convergence on the capped domain. In a base
chart use log radii increased by $2\pi v_i s$ and the unwrapped
phases. In these coordinates the limiting equation on translated
compact cylinders has constant complex structure and no Hamiltonian
term. Indeed $G_s=K$ in this region; its gradient is exactly the
constant log drift removed above. The matrix of $J_*$ in log
coordinates extends smoothly in the base and the squared radii
down to zero: the horizontal lifts use the connection one-forms,
and each vertical block is standard. The corrected coordinates
converge with their derivatives to constants. Thus the linearized
coefficients converge as well.
\end{enumerate}

In each case use a fixed local base chart about the limiting
point. On every fixed-length translated cylinder the loops
are close to an angle-independent point in the rotating frame,
so the phases admit periodic lifts. For $\partial_t y_n$ all
components in these coordinates have zero mean by periodicity.
For fields along the radial solution, these coordinate changes
are linear on tangent vectors with coefficients independent
of $t$, so the mean is likewise zero. The log norm is uniformly
equivalent to the coordinate norm on the chart. Interior linear
elliptic estimates and a diagonal subsequence now give a nonzero
bounded zero-mean Jacobi field on the entire limiting cylinder.
No choice of one chart along a possibly long drifting end was
made.

In the first case this contradicts Lemma~\ref{app-pss:jacobi}. In the
second case the limiting operator is the constant orbit operator
for $G$, so every nonzero real Fourier pair has only nonzero real
exponents, exactly as at the negative end of that lemma. In the
third case the ordinary constant complex structure gives the same
conclusion. Neither constant system has any nonzero bounded
zero-mean solution on the whole line.
\end{proof}

\subsubsection*{The remaining ordinary differential equation}
For a solution independent of $t$, the equation is negative
gradient flow for $G_s+\tau\chi(s)\psi_v f_v$.
Radial directions are orthogonal to the base and phase
directions.  The unperturbed Hamiltonian and $\psi_v$ are
radial wherever the diagonal solution lies. Hence
\[
       \frac{d}{ds} f_v(y(s))
                     =-\tau\chi(s)\psi_v\,|\nabla f_v|^2\le0.
\]
At the negative end the value is $f_v(d)$; at the mark the
stable condition requires at least that value.  Equality implies
that all phase and base coordinates are constant and equal to
$d$, including where the coefficient vanishes. Near $\rho^*$
and for $s<0$, the radial equation is the negative gradient of
$G$ since $\psi_v=1$ there. Its only trajectory coming from
the strict radial minimum at $-\infty$ is constant; uniqueness
then gives the same radii up to zero. The remaining initial value
problem is precisely that for $y^*$. Thus this solution is unique.
When $v=0$ it is the constant solution.

\subsubsection*{Regularity and sign}
The constrained Fredholm index is zero. In the rotating frame
the asymptotic infinitesimal Hamiltonian path has generator
$J_*\Hess(G+\tau f_v)$ in metric notation. The only crossing
with the identity for $0\le t\le1$ occurs at zero by
Lemma~\ref{app-pss:crit} and smallness of the eigenvalues. The
half-signature of the Hessian is $n-\ind(d)$,
$n=\dim_\C M$. Undoing the frame rotation subtracts
$2\sum_i v_i$ from this Conley--Zehnder index.
Thus the negative cap index in the fibre filling is
$\ind(d)+2\sum_i v_i$, by the cap normalization of Section~\ref{sec:cap-fredholm}.
The normal jets impose $2\sum_i v_i$ real constraints and the
stable incidence $\ind(d)$. This uses the actual filling of
the radial cap and requires no global trivialization of the
canonical bundle.

Only the zero mode of the kernel remains by Lemma~\ref{app-pss:translate}.
Its radial variations vanish by positive definiteness at the
negative end and uniqueness. Its base and phase variations at
the mark belong to the negative subspace of $\Hess f_v(d)$
for the induced metric, since up to $s=-1$ their equation
along the stationary solution is negative gradient flow
multiplied by $\tau\chi(s)$, and afterwards they are constant.
The stable tangent in the Morse incidence problem is positive
for the same quadratic form. Their intersection is zero even
if the two metrics differ. This proves regularity. A single
regular point in the oriented problem contributes $+1$ or $-1$.

\subsubsection*{Persistence of triangularity}
At the reference data a break at equal weight cannot change a
winding vector by Lemma~\ref{app-pss:ang}. A nonconstant output strip
from $x_d$ to an intermediate $x_e$ has
\[
          0<E=\AAc_H(x_d)-\AAc_H(x_e)
                   =\tau(f_v(d)-f_v(e)).
\]
An incidence on the frontier of $W^s(c)$ has a critical value
strictly higher than $f_v(c)$. Indeed its negative gradient
trajectory stays in a compact interior truncation by inwardness
and limits to a critical point $c'$: its limit set is connected and
consists of critical
points. The closure of $W^s(c)$ is forward invariant and its
values are at least $f_v(c)$. Distinct critical values prove
the assertion unless the limit is $c$, in which case the point
already belongs to $W^s(c)$. Either type of break for a diagonal
count contradicts Proposition~\ref{app-pss:tri} on the remaining cap.
The same argument excludes broken limits of forbidden entries
$f_v(d)<f_v(c)$ and entries with different vectors.

Consequently the diagonal problems are compact without breaking,
and forbidden problems stay empty under sufficiently small regular
variations with fixed Hamiltonian end, by Lemma~\ref{app-pss:nobreak}.
The implicit function theorem at the unique regular diagonal
point and the same compactness preserve the single point. This
does not require a regularity claim for any of the other reference
problems.

\subsection{Returning to the given map}
\begin{proof}[Conclusion of the proof of Theorem~\ref{app-pss:main}]
Hold $H$ fixed. First choose a common regular time-dependent
end structure close to $J_*$ for all the strips, by the
localized trajectory argument in Section~\ref{sec:finite-caps}.
For the reference incidence problems we may now use small
Hamiltonian variations on free patches in $X$ away from the
ends and the mark, by the jet argument of that section.
Take these variations in the $dt$ component on fixed compact
source patches, with integrated absolute curvature change at
most $\tau$ and as small as needed for persistence of the
diagonal. The regularized incidence matrix is block
diagonal by $v$ and triangular with entries $\pm1$ on each
diagonal. In particular it is invertible on the finite free
integral orientation modules, hence also over $\Q$. The usual
signed boundary calculation of Section~\ref{sec:finite-caps} is valid by
Lemma~\ref{app-pss:nobreak}, giving a chain map for the ordinary Morse
and Floer differentials.

To change to the prescribed regular contact-type end structure,
keep $H$ fixed. Use continuation with $K=H\,dt$ and interpolate
compatible structures in $s$. For any nonstationary continuation,
$\partial_su$ is nonzero somewhere in the interpolation interval:
otherwise its restriction is a fixed orbit, hence so is the
whole solution by unique continuation. Source-dependent variations
of the structure there suffice as in Section~\ref{sec:finite-caps}.
The continuation on the weight subquotient
is triangular in the action and has identity diagonal: an
equal-action solution has zero energy and must be the same
orbit throughout.  The linearized operator at that solution has
no kernel. Indeed the linearized energy identity, or the second
variation of the action identity with fixed zero asymptotic
variations, gives
$\int|\partial_s\xi|^2\,ds\,dt=0$ in a frame along the common
orbit, so $\xi=0$.  Its index is zero by deformation to the
constant continuation.  Thus this continuation is an isomorphism.
The comparison with the cap uses the same fixed-end homotopy
and stretching as in Section~\ref{sec:finite-caps}, now with just $H$
along the continuation cylinder. Use this same continuation for
every vector and interpolate the individual cap cutoffs to the
common prescribed endpoint $K=\gamma(s)H\,dt$, with the regular
structures just established in Section~\ref{sec:finite-caps}.
The leading Hamiltonian term is a decreasing cutoff of $h$;
all other curvature contributions have total positive part
$O_a(\tau)$, with no error per length of cylinder.  The
estimates of Lemma~\ref{app-pss:nobreak} apply unchanged. Consequently
the only boundary terms are the endpoints and the usual strip
and Morse breaks. The induced map is the continued incidence map.

We have thus proved the claimed rational isomorphism for the
same signed logarithmic cap, without an assertion about a different
abstract isomorphism of the two vector spaces. The argument
applies on the two-periodic complexes. With a volume form the
indices have the usual integer refinement, and the same degree-zero
quasi-isomorphism gives the graded isomorphism.
\end{proof}

\end{document}